\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,microtype}
\DeclareMicrotypeSet{articletext}{encoding={T1,OT1},family={rm*,sf*},series={md*},size={normalsize,small,large}}
\UseMicrotypeSet[expansion]{articletext}
\usepackage[hmargin=1.16in,top=1.08in,bottom=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Daliang Zhao},pdftitle={Infinitely many Bianchi II transitions in inhomogeneous T2-symmetric vacuum spacetimes},pdfsubject={Oscillatory singularities of the Einstein vacuum equations},pdfkeywords={Bianchi II, Kasner transitions, torus symmetry, vacuum spacetimes}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dd}{\mathrm d}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\tr}{\operatorname{tr}}
\title[Infinitely many Bianchi II transitions]{Infinitely many Bianchi II transitions in inhomogeneous $\T^2$-symmetric vacuum spacetimes}
\author{Daliang Zhao}
\date{}
\subjclass[2020]{Primary 83C75; Secondary 37C29, 83C20}
\keywords{Einstein vacuum equations, spacelike singularities, Kasner metrics, Bianchi II transitions, heteroclinic cycles}
\begin{document}
\raggedbottom
\begin{abstract}
We construct smooth vacuum data on the three-torus with $T^2$ symmetry and nonzero twist. In their maximal globally hyperbolic development, one timelike geodesic undergoes infinitely many Bianchi II curvature transitions in finite proper time. Two distinct unordered Kasner triples alternate. At the transitions in either direction, rescaling the four-metric by the remaining proper time gives smooth convergence on compact sets to the corresponding vacuum Bianchi II metric. The count of the two families up to remaining proper time $T$ grows as $2\log\log(T_{\rm ref}/T)/\log(3+2\sqrt2)$ for fixed $T_{\rm ref}>0$. Throughout both families of transition intervals, the real and imaginary parts of the quadratic and cubic traces of the self-dual Weyl tensor have differential rank two at every point of every areal slice. The torus generators span the entire local Killing algebra. At finitely many exceptional quotient angles, other timelike geodesics have recurrent transition limits given by Lim's first-order transient spike solutions. The spike limits are locally spatially inhomogeneous. A quartic Weyl invariant diverges uniformly on a sequence of complete Cauchy slices. The construction uses an equivariant dual wave map and a single trajectory following a heteroclinic cycle of the reduced vacuum equations.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
A Kasner metric \cite{Kasner} in proper time $t>0$ has the form
\[
 -\dd t^2+\sum_{i=1}^3 t^{2p_i}(\dd x^i)^2,
 \qquad \sum_{i=1}^3p_i=\sum_{i=1}^3p_i^2=1.
\]
In the description of a spacelike vacuum singularity proposed by Belinskii, Khalatnikov and Lifshitz, a Kasner regime can end when spatial curvature becomes comparable to the terms governing the time evolution \cite{BKL,BKL82}. Taub's vacuum Bianchi II solution \cite{Taub} describes the change between the incoming and outgoing Kasner regimes. Its spatial group is the three-dimensional Heisenberg group. In a left-invariant coframe only one of the three spatial one-forms has nonzero exterior derivative. If the Kasner exponent associated with that one-form is $p_1<0$ on the incoming side, the BKL transition law \cite{BKL} gives the outgoing exponents
\begin{equation}\label{bkl-law}
 \left(\frac{-p_1}{1+2p_1},\
       \frac{p_2+2p_1}{1+2p_1},\
       \frac{p_3+2p_1}{1+2p_1}\right).
\end{equation}

In Gowdy symmetry, Warren Li \cite[Theorem~2.2]{Li} proved a nonlinear bounce law along timelike curves for a class of spatially inhomogeneous vacuum data. His Conjecture~1.4 \cite[\S1.4]{Li} asks for $T^2$-symmetric vacuum initial data exhibiting infinitely many BKL bounces. Yi-kun Li \cite{YKLi} studies infinitely many transitions in a radial family on the three-torus. We select data in this family whose limiting Kasner sequence has period two. Along one timelike geodesic in the resulting development, the transitions carry one unordered Kasner triple to a second and then back to the first. We detect spatial inhomogeneity throughout the transition intervals by differentiating scalar invariants of the original four-dimensional Weyl tensor in time and in the direction transverse to the symmetry orbits. A normal derivative of a circle length locates both types of transition along every causal curve whose limiting quotient angle avoids a finite set.

\subsection{Statement of the theorem}
We use signature $(-,+,+,+)$. Normalize the two circle generators to have period $2\pi$ and denote by $R$ the square root of the determinant of their Gram matrix. The area of a symmetry orbit is $(2\pi)^2 R$. The two twist constants of the action vanish together precisely when the planes orthogonal to the symmetry orbits are integrable. A region is \emph{locally spatially homogeneous} if local isometries act transitively on spacelike hypersurfaces there. Choose either local spacetime orientation. It defines the self-dual Weyl endomorphism on complex self-dual two-forms. We use the real and imaginary parts of the traces of its square and cube. Orientation reversal complex conjugates these traces and preserves the real differential rank. Every local Killing flow preserves the chosen orientation and its curvature contractions. Under local spatial homogeneity their differentials must therefore annihilate a common three-dimensional tangent space.

For an event $p$ and a length $L>0$, we consider the pointed spacetime with metric $L^{-2}g$ and base point $p$. Pointed smooth convergence means that on an exhaustion of the limiting spacetime by compact coordinate domains there are embeddings taking the limiting base point to the chosen events, and that the pulled-back metrics converge with all derivatives on each compact domain. A marking by a timelike geodesic also specifies its unit tangent for the rescaled metric at the base point. Convergence of the marked tangents implies convergence of the geodesics on compact subintervals by the geodesic equation.
The choice of base point matters in taking spacetime limits \cite{Geroch}. For a related use of pointed rescalings near crushing singularities, see Lott \cite{Lott20} and \cite[\S2.2]{Lott}. Here we construct the embeddings explicitly in areal coordinates and use the remaining proper time to set the scale for the geodesic limits.

Our embeddings identify the areal slices. At an event $p$ the centered logarithmic areal time is $s=-\log(R/R(p))$, increasing toward the singularity. We call the two ends of a transition incoming and outgoing in this time direction. On an areal slice with metric $h$ and second fundamental form $\mathsf K$ of nonzero trace, the generalized Kasner exponents are the unordered eigenvalues of $h^{-1}\mathsf K/(\tr_h\mathsf K)$, as in \cite[p.~2352]{Rendall97}.

\begin{theorem}\label{thm}
There are smooth $\T^2$-symmetric vacuum Cauchy data on $\T^3$ with nonzero twist whose maximal globally hyperbolic development contains a timelike geodesic $\gamma$ with the following properties.
\begin{enumerate}
\item The past end of $\gamma$ has finite proper time, and $R$ tends to zero there. There are successive events $p_j,\widehat p_j,p_{j+1}$ on $\gamma$ approaching this end. At $p_j$, rescaling the metric by the inverse square of the remaining proper time gives marked smooth convergence on compact sets to a nonflat vacuum Bianchi II metric with its orthogonal timelike geodesic. At $\widehat p_j$ the same normalization gives a second such limit.
\item There are two distinct unordered Kasner triples. The first limiting metric carries the first triple to the second by \eqref{bkl-law}, and the second limiting metric carries the second triple back to the first by the same law. About all sufficiently late events in their combined order there are pairwise disjoint intervals in logarithmic areal time whose half-widths tend to infinity. The generalized Kasner exponents on $\gamma$ at their endpoints converge to the corresponding incoming and outgoing triples. The ratio of remaining proper times at consecutive events in the combined order tends to zero. Fix a late remaining proper time $T_{\rm ref}$. As $T\downarrow0$, the number of these events with remaining proper time in $[T,T_{\rm ref}]$ is
\[
 \frac{2}{\log(3+2\sqrt2)}\log\log(T_{\rm ref}/T)+O(1).
\]
\item Throughout each sufficiently late interval in part~(2), the four real components of the two self-dual Weyl traces have differential rank two at every point of every areal slice. In particular no point in any of these transition regions has a spatially homogeneous neighborhood. On each connected open subset of the constructed areal region the two torus generators span the full Lie algebra of Killing fields.
\item In the constructed areal region there is a finite set of quotient angles with the following property. Every causal curve along which $R$ tends to zero and the quotient angle tends to a point outside this set passes through two alternating sequences of transition events. A length determined by scalar contractions of the Weyl tensor gives smooth convergence to fixed constant multiples of the two metrics in part~(1). The marking for these curves is the past unit normal to the areal slices at the event.
\end{enumerate}
\end{theorem}

The two triples in the theorem are unordered, so a change of spatial frame cannot account for their difference. The rank assertion holds at the endpoints as well as in the interior of each interval. The theorem is an existence result for a restricted family of initial data. For the same data we also describe an interval of observers with infinitely many transitions whose centers can be located using only four-dimensional curvature along each observer.

In the construction, $\theta$ is the coordinate of period $2\pi$ on the quotient circle, and the positive integer $n$ specifies the angular frequency of the equivariant wave map. The finite set in Theorem~\ref{thm}(4) consists of the $2n$ angles $\alpha$ satisfying $\sin(n\alpha)=0$. Write $\tau=-\log R$ and denote the intrinsic Ricci tensor of an areal slice by $\Ric(h)$. We use the squared norm induced by $h$. A first-order transient spike is the explicit Gowdy vacuum solution of Lim \cite{LimSpike,LAGP} with spike parameter greater than one. We give its metric and its Kasner spectra below.

\begin{theorem}\label{thm:spikes}
For the same Cauchy data as in Theorem~\ref{thm}, the following hold.
\begin{enumerate}
\item At each exceptional quotient angle there is a timelike geodesic orthogonal to the areal slices, with constant quotient angle and finite past proper time. Along this geodesic there is an infinite sequence of events such that rescaling by the remaining proper time gives marked smooth convergence on compact sets to a constant multiple of a first-order transient spike. The parameter is $2\sqrt2+1$ or $2\sqrt2-1$, according to the angle. No neighborhood of the center is locally spatially homogeneous in the limit or at any sufficiently late event in the original spacetime. Along the distinguished geodesic of the limit, the unordered Kasner triples at its two ends agree and differ from the spectrum at the center.
\item A scalar polynomial in the four-dimensional curvature tends uniformly to infinity along a sequence of complete areal slices. The past areal region is the entire chronological past of the initial slice in the maximal globally hyperbolic development. No past-directed timelike curve exits this development in a $C^2$ Lorentzian extension.
\item Along every past-inextendible causal curve in this region, parametrized by $\tau$,
\[
 \int_{\tau_{\rm a}}^\infty\frac{|\Ric(h)|_h^2}{(\tr_h\mathsf K)^4}\,\dd\tau=\infty
\]
for every starting value $\tau_{\rm a}$ on the curve.
\end{enumerate}
\end{theorem}

Along the geodesic in Theorem~\ref{thm}, the original metric has independent curvature differentials throughout the transition intervals. The pointed Bianchi II limits are spatially homogeneous. At the spike centers in Theorem~\ref{thm:spikes}, independent curvature differentials persist in the limit. The spikes occur on different geodesics and are counted separately from the changes between distinct Kasner triples in Theorem~\ref{thm}.

\subsection{Previous work and construction}
In the spatially homogeneous problem, Ringstr\"om \cite{RingIX} proved convergence to the Mixmaster attractor for generic vacuum Bianchi IX solutions. Prescribing which connections a trajectory follows is a different question. B\'eguin \cite{Beguin} and Liebscher, H\"arterich, Webster and Georgi \cite{LHWG} constructed orbits approaching aperiodic and periodic Kasner chains, respectively. Reiterer and Trubowitz \cite{RT} used quantitative transfer maps to control oscillations in Bianchi VIII and IX.

For inhomogeneous cosmologies, Uggla, van Elst, Wainwright and Ellis \cite{UEWE} formulated the local dynamics near a singularity in a Hubble-normalized state space.
Berger, Isenberg and Weaver obtained numerical and asymptotic evidence for successive curvature and twist transitions in $\T^2$-symmetric vacuum spacetimes \cite{BIW}. Berger and Moncrief constructed inhomogeneous vacuum examples with one circle symmetry by applying a solution-generating transformation to a spatially homogeneous Mixmaster solution \cite{BM}. 

Rendall and Weaver \cite{RW} constructed Gowdy solutions with spikes by composing transformations of the orbit fields. Lim obtained explicit spike solutions in Gowdy symmetry \cite{LimSpike} and later in the non-orthogonally transitive $G_2$ case \cite{LimOT}. Heinzle, Uggla and Lim \cite{HUL} described sequences of BKL and spike transitions by concatenating exact solutions in a normalized state space. Lim, Andersson, Garfinkle and Pretorius observed recurrent transient spikes numerically in the Mixmaster regime \cite{LAGP}.

For the ordinary Gowdy wave map, imposing circular equivariance can produce a spatially homogeneous Bianchi VII$_0$ metric in unusual coordinates, as Rendall showed \cite[\S3]{Rendall}. Thus spatial variation of coefficients in a reduced system, by itself, does not certify inhomogeneity of the reconstructed metric.

Yi-kun Li \cite{YKLi} studies the same radial family, as the change of variables after Proposition~\ref{prop:reduction} shows. He proves that the signed radius vanishes infinitely often along every nontrivial radial motion \cite[Lemma~4]{YKLi} and gives statistical laws for the transitions for almost every choice of radial data \cite[Theorem~1]{YKLi}. He also obtains local Taub models and a dense open set on which two curvature differentials are independent. Our rank estimate holds at every point throughout the late transition intervals. The trajectory constructed below falls outside the sets $E_A$ of \cite[\S5.3]{YKLi}, as we explain at the end of Section~\ref{sec:cycle}. For this trajectory we obtain a count with bounded remainder for two alternating Kasner spectra and identify the smooth spacetime limits at both the ordinary and the exceptional angles.

We impose Moncrief's circular-loop ansatz \cite[Appendix~B]{C91} on the \emph{dual} fields of the Ernst formulation \cite[\S3]{C90}, keeping one twist constant nonzero. The periodicity condition for the original orbit metric can then be integrated explicitly. The radius of the target circle evolves by an ordinary differential equation. Three invariant boundary planes of its phase space carry connections between equilibria. Their endpoint maps admit a three-cycle. In finite sections about its equilibria the transverse coordinates contract and the inverse map along the equilibrium line contracts. Starting from a closed interval of center coordinates, we retain nested subintervals whose images cross the next section. A common point gives one positive trajectory following the cycle indefinitely. In logarithmic transverse coordinates the return has a summable error about an affine map with eigenvalues $3+2\sqrt2$ and $-1$. We determine the two limiting states at increasing crossings and choose initial data for which they coincide. The signed radius crosses zero twice per circuit. The two directions of passage give the two limiting metrics.

At each crossing the variation of the off-diagonal orbit metric on the transition scale gives a nonzero Heisenberg structure constant. We construct a timelike geodesic whose limiting angle avoids the zeros of this coefficient. Varying the center angle of the rescaling changes both the phase of the limiting solution and its length scale. A quadratic and a cubic Weyl trace distinguish the two variations throughout both families of transition intervals.

\section{Vacuum reduction and periodic reconstruction}\label{sec:dual}

\subsection{Areal equations and a dual potential}
Let $(R,\theta,x,y)$ be areal coordinates, with $\partial_x,\partial_y$ the torus generators. For spacetime volume form $\varepsilon$ and generators $X_1=\partial_x$, $X_2=\partial_y$, we normalize the twist constants as
$\varepsilon_{abcd}X_1^aX_2^b\nabla^c X_1^d$ and
$\varepsilon_{abcd}X_2^aX_1^b\nabla^c X_2^d$. We prescribe the pair $(0,K)$ with $K>0$. We use the areal formulation of Berger, Chru\'sciel, Isenberg and Moncrief \cite{BCIM} with the coordinate choice of Isenberg and Weaver \cite[eqs.~(1)--(12)]{IW}. We write $U,Q$ for the orbit fields, $G,H$ for the connection coefficients, and $\nu,\alpha$ for the quotient coefficients, with $\alpha>0$. The four-metric is
\begin{equation}\label{metric}
\begin{aligned}
 g={}&e^{2(\nu-U)}(-\alpha\,\dd R^2+\dd\theta^2)\\
     &+e^{2U}\bigl(\dd x+Q\,\dd y+(G+QH)\dd\theta\bigr)^2
        +R^2e^{-2U}(\dd y+H\,\dd\theta)^2 .
\end{aligned}
\end{equation}
Put $\phi=2U$, $\beta=\nu+\tfrac12\log\alpha$, and $M=\alpha^{-1/2}$. Subscripts $R,\theta$ denote coordinate derivatives. For a scalar $f$ define
\[
 \mathcal L f=\partial_R(RM f_R)-\partial_\theta(RM^{-1} f_\theta).
\]
The two orbit equations of \cite[eqs.~(9), (10)]{IW}, with $Q$ denoting their $A$, can be written
\begin{align}
 \mathcal L\phi&=\frac{M e^{2\phi}}{R}(Q_R^2-\alpha Q_\theta^2),
                  \label{original-phi}\\
 \partial_R\!\left(\frac{M e^{2\phi}}{R}Q_R\right)
 &=\partial_\theta\!\left(\frac{ e^{2\phi}}{RM}Q_\theta\right).
                  \label{original-Q}
\end{align}
Indeed, dividing $\mathcal L f$ by $RM$ gives the principal part $f_{RR}-\alpha f_{\theta\theta}$ and the first-order terms
$(R^{-1}-\alpha_R/(2\alpha))f_R-\alpha_\theta f_\theta/2$.
For \eqref{original-Q}, dividing by $M e^{2\phi}/R$ replaces $R^{-1}$ by $-R^{-1}$ and adds $2\phi_R Q_R-2\alpha\phi_\theta Q_\theta$. These are the two equations in areal coordinates.

We now specialize the Ernst reduction of Chru\'sciel \cite[\S3, eqs.~(3.7)--(3.12), (3.15)--(3.16)]{C90} to this gauge. His orbit variables are $u=U$ and $A=Q$, with $c_1=0$ and $c_2^2=K^2$. The target metric below is four times his metric (3.11) in the variable $\phi=2u$. The twist potential comes from reduction by the first Killing field, following Geroch \cite{Geroch71} and Moncrief \cite{Moncrief}. For its expression in $T^2$ variables see Berger \cite[\S4]{Berger}. We use the following sign convention.
By \eqref{original-Q} the one-form
$\frac{e^{2\phi}}{RM}Q_\theta\,\dd R+
\frac{M e^{2\phi}}{R}Q_R\,\dd\theta$ is closed. Denote a local primitive by $\omega$. The inverse relations are
\begin{equation}\label{dual}
 Q_\theta=RM e^{-2\phi}\omega_R,\qquad
 Q_R=RM^{-1}e^{-2\phi}\omega_\theta .
\end{equation}
In the twist-free gauge $K=0$, $M=1$, put $\tau=-\log R$. Then \eqref{dual} gives $\omega_\tau=-e^{2\phi}Q_\theta$ and $\omega_\theta=-e^{2(\phi+\tau)}Q_\tau$. Thus $(\phi+\tau,Q)\mapsto(-\phi,\omega)$ is the Gowdy-to-Ernst transformation of Rendall and Weaver \cite[eq.~(7)]{RW}. In the present problem $K>0$, and both factors of $M$ in \eqref{dual} matter.

A closed one-form on the cylinder can have nonzero period; periodicity will be verified in the construction below. Consider the map $\Phi=(\phi,\omega)$ with target metric $\dd\phi^2+e^{-2\phi}\dd\omega^2$. The symbol $\nabla$ applied to a vector along $\Phi$ denotes its pullback Levi-Civita connection. The orbit equations become the wave map equation with weight $R$,
\begin{equation}\label{wm}
 \nabla_R(RM\Phi_R)-\nabla_\theta(RM^{-1}\Phi_\theta)=0 .
\end{equation}
For its first component, $\Gamma^\phi_{\omega\omega}=e^{-2\phi}$. The right side of \eqref{original-phi} after substitution of \eqref{dual} is
$-RM e^{-2\phi}(\omega_R^2-\alpha\omega_\theta^2)$, as required. For the second component $\Gamma^\omega_{\phi\omega}=\Gamma^\omega_{\omega\phi}=-1$. Multiplication by $e^{-2\phi}$ puts that component in divergence form, which by \eqref{dual} is $\partial_R Q_\theta-\partial_\theta Q_R=0$. This proves the local equivalence in both directions.

The constraint and connection equations in \cite[eqs.~(6)--(8), (11), (12)]{IW} take the form
\begin{align}
 \beta_R&=\tfrac R4\bigl(|\Phi_R|^2+\alpha|\Phi_\theta|^2\bigr)
            -\tfrac{K^2e^{2\beta}}{4R^3},
 &\beta_\theta&=\tfrac R2\langle\Phi_R,\Phi_\theta\rangle,\label{constraints}\\
 (\log\alpha)_R&=-K^2 e^{2\beta}/R^3,
 & H_R&=K M e^{2\beta}/R^3,\qquad G_R=-QH_R. \label{aux}
\end{align}
Here all target norms and inner products use the metric in \eqref{wm}. In the momentum constraint the substitution is
$e^{2\phi}Q_R Q_\theta/R^2=e^{-2\phi}\omega_R\omega_\theta$.
In the time constraint it is
\[
 \frac{e^{2\phi}}{R^2}(Q_R^2+\alpha Q_\theta^2)
       =e^{-2\phi}(\omega_R^2+\alpha\omega_\theta^2).
\]
The lapse and connection equations are unchanged by the substitution.

\subsection{Circular equivariance in the dual variables}
Moncrief's circular-loop construction, recorded by Chru\'sciel \cite[Appendix~B, eqs.~(B.1.3)--(B.1.4)]{C91}, prescribes an angular variable of constant winding and lets the radius evolve along a target geodesic through its center. We apply this prescription to $(\omega,e^\phi)$. Chru\'sciel \cite[p.~111, footnote~6]{C90} credits P.~Mansfield for the explicit change between half-plane and polar coordinates.
Fix an integer $n\ge1$, put $\tau=-\log R$, and use a dot for $\partial_\tau$. Increasing $\tau$ is the past direction. For a signed real function $\rho(\tau)$ and $\psi=n\theta$ set
\begin{equation}\label{circle}
 D=\cosh\rho-\sinh\rho\cos\psi,\qquad
 e^\phi=D^{-1},\qquad \omega=\sinh\rho\sin\psi/D .
\end{equation}
In the upper half-plane $(\omega,e^\phi)$ these are polar coordinates centered at $(0,1)$, with the radial parameter continued through zero. For each finite $\rho$, $D\ge e^{-|\rho|}>0$. To compute the pullback of the target metric, differentiation gives
\begin{align*}
 D\phi_\rho&=-\sinh\rho+\cosh\rho\cos\psi,
 &D\phi_\psi&=-\sinh\rho\sin\psi,\\
 D^2\omega_\rho&=\sin\psi,
 &D^2\omega_\psi&=\sinh\rho(\cosh\rho\cos\psi-\sinh\rho).
\end{align*}
The two columns are orthogonal in the target metric. The identity
$(\cosh\rho\cos\psi-\sinh\rho)^2+\sin^2\psi=D^2$ gives their squared norms $1$ and $\sinh^2\rho$. Thus
\begin{equation}\label{polar-energy}
 |\Phi_R|^2=\rho_R^2,\qquad
 |\Phi_\theta|^2=n^2\sinh^2\rho,\qquad
 \langle\Phi_R,\Phi_\theta\rangle=0 .
\end{equation}
In particular $\beta$ is independent of $\theta$. We choose $\alpha$ constant on the initial circle; \eqref{aux} then preserves its independence of $\theta$.

Define the radial velocity $a$, the coordinate speed of light $c$ on the quotient in logarithmic time, and the normalized twist variable $z$ by
\[
 a=\dot\rho,\qquad c=R\sqrt{\alpha}=R/M,\qquad z=K e^\beta/R .
\]
The following reduction determines both the dynamics and the periodic identifications of the spacetime to be constructed.

\begin{proposition}\label{prop:reduction}
For the fields \eqref{circle} and spatially constant $\alpha,\beta$, the vacuum equations reduce to $\dot\rho=a$ and
\begin{align}
 \dot a&=-n^2c^2\sinh\rho\cosh\rho+\tfrac12 z^2a,
 &\dot c/c&=-1+\tfrac12z^2, \label{radial}\\
 \dot z/z&=1+\tfrac14(z^2-a^2-n^2c^2\sinh^2\rho). \label{twist}
\end{align}
Every solution on a time interval with $c,z>0$ gives a smooth periodic vacuum metric \eqref{metric} there after fixing the additive constant of the spatial mean of $Q$ and initial periodic values of $G,H$.
\end{proposition}

\begin{proof}
For the polar target metric one has $\Gamma^\rho_{\psi\psi}=-\sinh\rho\cosh\rho$. Since $\psi=n\theta$, the radial component of \eqref{wm} reads
\[
 \partial_R(RM\rho_R)=-n^2 R M^{-1}\sinh\rho\cosh\rho .
\]
For $M\equiv1$ this is the circular-loop equation \cite[eq.~(37)]{Rendall}. The angular equation holds because $\psi_R=\rho_\theta=0$, $\psi_\theta=n$, and $M_\theta=0$. Multiplication of the radial equation by $R$, using $R\rho_R=-a$, yields
$\partial_\tau(Ma)=-n^2(R^2/M)\sinh\rho\cosh\rho$.
Equation \eqref{aux} gives $\dot M/M=-z^2/2$, proving \eqref{radial}. Substitution of \eqref{polar-energy} in \eqref{constraints} gives
$4\dot\beta=z^2-a^2-n^2c^2\sinh^2\rho$; taking the logarithmic derivative of $z$ gives \eqref{twist}. These identities continue through any zero of $\rho$ in the regular upper half-plane coordinates of \eqref{circle}. The identically zero radial solution satisfies the upper half-plane equations directly.

Conversely, recover $M=R/c$ and $e^\beta=Rz/K$. Equation \eqref{dual} gives $Q_\theta=-Ma\sin(n\theta)$ and
\[
 \dot Q=-nRc\big(\sinh\rho\cosh\rho\cos(n\theta)-\sinh^2\rho\big).
\]
The obstruction to periodic reconstruction is the period of $Q_\theta\,\dd\theta$, as in the Gowdy case \cite[eqs.~(27)--(30)]{Rendall}. Here the sine factor makes this period zero. Its periodic primitive with spatial mean $q(\tau)$ is
\begin{equation}\label{Q}
 Q=q+\frac{Ra}{nc}\cos(n\theta),\qquad \dot q=nRc\sinh^2\rho .
\end{equation}
Differentiating $Ma$ with the radial equation verifies the second expression for $\dot Q$ as well. The potentials $\phi,\omega$ are periodic by \eqref{circle}. For any initial periodic $G,H$, integration of \eqref{aux} in $R$ gives periodic connection coefficients because $Q$ is periodic. All vacuum equations now hold on the same product with spatial quotient $\T^3$.
\end{proof}

\noindent\emph{Comparison of the radial equations.}
In this comparison we use a subscript $\mathrm L$ for the notation of Yi-kun Li \cite[eqs.~(2.9)--(2.10) and (3.1)--(3.6)]{YKLi}. For one winding, take $P_{0,\mathrm L}=2\pi$, $\omega_{\mathrm L}=1$ and $(x_{\mathrm L},\xi^1_{\mathrm L},\xi^2_{\mathrm L})=(\theta,x,-y)$. The variables satisfy
\[
 T_{\mathrm L}=\tau,\quad s_{\mathrm L}=\rho,\quad
 Y_{\mathrm L}=e^\phi,\quad \chi_{\mathrm L}=\omega,\quad
 n_{\mathrm L}=M,\quad D_{\mathrm L}=z,\quad
 \dd\tau=M\,\dd\lambda_{\mathrm L}.
\]
In particular $p_{\mathrm L}=Ma$, $\varphi_{\mathrm L}=M^2z^2$ and $J_{\mathrm L}=R\sinh\rho$. The equation for $\partial_\tau(Ma)$ above becomes $\dd p_{\mathrm L}/\dd\lambda_{\mathrm L}=-R^2\sinh\rho\cosh\rho$. Reversing the second orbit coordinate gives $Q_{\mathrm L}=-Q$, $A^1_{\mathrm L}=G$ and $A^2_{\mathrm L}=-H$. With $q=-Q_{0,\mathrm L}-2H_{\mathrm L}$, the identity $\dd H_{\mathrm L}/\dd\lambda_{\mathrm L}=-J_{\mathrm L}^2/2$ gives precisely $\dot q=Rc\sinh^2\rho$ in \eqref{Q}. For $n$ windings the same local equations use $\omega_{\mathrm L}=n$ on a cell of length $2\pi/n$, with $q=-Q_{0,\mathrm L}-2H_{\mathrm L}/n$ and the periodic coefficients repeated around our circle. The connection coefficients then correspond as above for matching initial values.

In particular, the induced metric and second fundamental form may be read off on any one slice $R=R_0$ of the construction. If $h$ denotes the spatial part of \eqref{metric}, the future-directed unit normal is $e^{U-\beta}\partial_R$, since the shift in the $R$ direction is zero. With the convention $\mathsf K=-\tfrac12\mathcal L_{\mathrm{normal}}h$, the data are
\begin{equation}\label{cauchy-pair}
 \left.h\right|_{R=R_0},\qquad
 \left.-\tfrac12 e^{U-\beta}\partial_R h\right|_{R=R_0}.
\end{equation}
Appendix~\ref{app:finite-ricci} gives a direct calculation of all components of the four-dimensional Ricci tensor from the reconstructed metric. The Gauss and Codazzi equations \cite{ONeill} give the vacuum constraints on this pair because the reconstructed four-metric is Ricci flat. One may take $q=G=H=0$ initially; the generally nonconstant $\cos(n\theta)$ term in \eqref{Q} is then retained.

\section{An orbit with infinitely many crossings}\label{sec:cycle}

Set $u=nc e^\rho$ and $v=nc e^{-\rho}$. For $u,v>0$ we recover $c=\sqrt{uv}/n$ and $\rho=\tfrac12\log(u/v)$. The identities
\[
 nc\sinh\rho=(u-v)/2,\qquad nc\cosh\rho=(u+v)/2
\]
transform \eqref{radial}--\eqref{twist} into
\begin{align}
 \dot a&=-(u^2-v^2)/4+z^2a/2,&
 \dot z&=z\bigl(1+z^2/4-a^2/4-(u-v)^2/16\bigr), \label{poly}\\
 \dot u&=u(a-1+z^2/2),&
 \dot v&=v(-a-1+z^2/2).\notag
\end{align}
We regard this as a polynomial vector field on $\R^4$ in the coordinate order $(a,u,v,z)$. Each of $\dot u,\dot v,\dot z$ is its respective coordinate times a smooth function, so the corresponding coordinate hyperplanes and the region $u,v,z>0$ are invariant. The line of equilibria is denoted by $\mathsf e(\chi)=(\chi,0,0,0)$.
In the area-time system of \cite[eq.~(5.4)]{YKLi}, the variables denoted there by $(P,D,a,b_*)$ are precisely $(a,z,(u-v)/2,(u+v)/2)$ here. The sum and difference coordinates in \eqref{poly} make the invariant planes explicit.

\subsection{The connections on the boundary}
When precisely one of $u,v,z$ is nonzero, \eqref{poly} admits a first integral. On the $(a,u)$-plane, $\dot a=-u^2/4$ and $\dot u=u(a-1)$. Thus
\[
 \frac{\dd}{\dd\tau}\bigl(4(a-1)^2+u^2\bigr)
       =8(a-1)(-u^2/4)+2u^2(a-1)=0 .
\]
On the $(a,v)$-plane, $\dot a=v^2/4$ and $\dot v=-v(a+1)$ similarly give the integral $4(a+1)^2+v^2$. On the $(a,z)$-plane,
\[
 \frac{\dd}{\dd\tau}(z^2+a^2+4)
       =\frac{z^2}{2}(z^2+a^2+4),\qquad \dot a=\frac{z^2}{2}a .
\]
Consequently $(z^2+a^2+4)/a$ is constant wherever $a\ne0$ on that plane.

For each of the following arcs we take the nonzero coordinate to be positive. The $u$-arc starting at $\mathsf e(\chi)$ with $\chi>1$ has
$u^2=4(\chi-a)(a+\chi-2)$ and ends at $\mathsf e(2-\chi)$ since $a$ decreases. The $v$-arc starting at $\mathsf e(\chi)$ with $\chi<-1$ has
$v^2=4(\chi-a)(a+\chi+2)$ and ends at $\mathsf e(-2-\chi)$ since $a$ increases. On the $z$-arc starting at $\mathsf e(\chi)$ with $0<\chi<2$ the first integral gives
$z^2=(a-\chi)(4/\chi-a)$ and $a$ increases to $4/\chi$. Each open arc is bounded, the vector field is nonzero in its interior, and its closure adds only its two equilibria. Monotonicity of $a$ and uniqueness for the polynomial vector field therefore give an entire heteroclinic orbit on each arc.

Let $d=2(\sqrt2-1)$, $b=4/d=4+d$, and $k=2-b=-2\sqrt2$. We refer to an equilibrium $\mathsf e(\chi)$ by its coordinate $\chi$ in the following cycle:
\begin{equation}
 d\xrightarrow{\ z\ } b\xrightarrow{\ u\ } k\xrightarrow{\ v\ } d .
 \label{cycle}
\end{equation}
Indeed $0<d<2$, $b>1$, $k<-1$, and $-2-k=d$.

\subsection{An interior orbit following the cycle}

\begin{proposition}\label{prop:positive-cycle}
There exists an orbit of \eqref{poly} with $u,v,z>0$, defined for all
sufficiently large $\tau$, which follows the three connections in
\eqref{cycle} in the indicated order infinitely often and converges to their
union with the three equilibria. On fixed, sufficiently small incoming and
outgoing sections at each equilibrium, the successive intersection points
converge to the intersections with the corresponding connections.
\end{proposition}

\begin{proof}
We split the return into local passages and global excursions, as in the periodic Bianchi construction of Liebscher, H\"arterich, Webster and Georgi \cite[\S\S3--4]{LHWG}. Following Liebscher, Rendall and Tchapnda \cite[Conditions~3.2--3.3 and Theorem~3.4]{LRT}, we distinguish the incoming stable direction from the other stable direction. We prove existence here by tracking nested intervals on finite sections of \eqref{poly}. Time increases with $\tau$.

We first choose local coordinates that label each nearby connection by its
endpoint. This will allow us to compute the center derivative of the map
between two finite sections.

\smallskip\noindent\emph{Local coordinates at an equilibrium.}
Let $\chi_0$ be one of $d,b,k$. At $\mathsf e(\chi_0)$ the linearization of
\eqref{poly} has a zero eigenvalue on the equilibrium line and is diagonal
in the transverse directions. The diagonal entries in the order $(u,v,z)$
are $\chi_0-1$, $-\chi_0-1$ and $1-\chi_0^2/4$. Denote the outgoing,
incoming and remaining stable coordinates by $x_{\rm u},x_{\rm ss},x_{\rm s}$
and the corresponding eigenvalues by
$\mu_{\rm u},-\mu_{\rm ss},-\mu_{\rm s}$. The rates in Table~\ref{tab:spectrum} follow from
$1-d^2/4=d$, $b^2/4-1=b$ and $k^2=8$.
\begin{table}[htbp]
\caption{Transverse rates at the three equilibria in forward logarithmic time.}\label{tab:spectrum}
\centering
\begin{tabular}{ccccc}
\toprule
$\chi_0$ & $(x_{\rm u},x_{\rm ss},x_{\rm s})$ &
$\mu_{\rm u}$ & $\mu_{\rm ss}$ & $\mu_{\rm s}$\\
\midrule
$d$ & $(z,v,u)$ & $d$ & $1+d$ & $1-d$\\
$b$ & $(u,z,v)$ & $b-1$ & $b$ & $b+1$\\
$k$ & $(v,u,z)$ & $-k-1$ & $1-k$ & $1$\\
\bottomrule
\end{tabular}
\end{table}
Thus $\mu_{\rm ss}>\mu_{\rm u}>0$ at all three equilibria, and the
remaining rate $\mu_{\rm s}$ is positive. The strict inequalities persist
on sufficiently small intervals of the equilibrium line. At $d$ and $k$
one has $\mu_{\rm s}<\mu_{\rm u}$. We retain the two contraction rates separately in estimating a local passage.

For a coordinate $r\in\{u,v,z\}$ write $\kappa_r$ for the parameter of the
endpoint near $\chi_0$ of the connection on the $(a,r)$-plane. In terms of
the first integrals above these functions are
\[
\begin{aligned}
 \kappa_u(a,u)&=1+\operatorname{sgn}(\chi_0-1)\sqrt{(a-1)^2+u^2/4},\\
 \kappa_v(a,v)&=-1+\operatorname{sgn}(\chi_0+1)\sqrt{(a+1)^2+v^2/4},\\
 \kappa_z(a,z)+4/\kappa_z(a,z)&=a+(4+z^2)/a .
\end{aligned}
\]
In the last equation take the root near $\chi_0$. Since
$\chi_0\notin\{0,\pm1,\pm2\}$, the radicands are positive near the
equilibrium and the derivative $1-4/\chi_0^2$ in the implicit equation
is nonzero. Each $\kappa_r$ is consequently real analytic,
$\kappa_r(a,0)=a$, and $\partial_r\kappa_r(a,0)=0$.

It is useful to choose the center coordinate to be constant on the full
stable fiber. Write $\boldsymbol w=(x_{\rm ss},x_{\rm s})$. On the
invariant hyperplane $x_{\rm u}=0$, each entry of $\boldsymbol w$ obeys
$\dot w_i=w_i g_i(a,\boldsymbol w)$, where $g_i$ is polynomial and
$g_i(\chi_0,0)<0$. Also $|\dot a|\le C\|\boldsymbol w\|_\infty^2$ in a
bounded neighborhood by \eqref{poly}. These estimates give an analytic
endpoint function on that hyperplane. Indeed, complexify the polynomial
equations and choose a complex polydisc on which
$\operatorname{Re} g_i\le-\eta_0<0$ for both indices. For any forward time
$t$ during which the solution remains in the polydisc, integration gives
\[
 \|\boldsymbol w(t)\|_\infty\le e^{-\eta_0t}\|\boldsymbol w(0)\|_\infty,
 \qquad |a(t)-a(0)|\le \frac{C}{2\eta_0}\|\boldsymbol w(0)\|_\infty^2.
\]
On a smaller initial polydisc these bounds keep the solution strictly
inside the first for all $t\ge0$. Integrating the bound on $\dot a$ from
$t$ to infinity shows that the limit
\[
 A^s_{\chi_0}(a(0),\boldsymbol w(0))=\lim_{t\to\infty}a(t)
\]
exists locally uniformly. More precisely,
\[
 |A^s_{\chi_0}(a(0),\boldsymbol w(0))-a(t)|
 \le \frac{C}{2\eta_0}\, e^{-2\eta_0t}\|\boldsymbol w(0)\|_\infty^2.
\]
The finite-time flow is holomorphic in those values, so the limit is
holomorphic and its restriction to the real domain is real analytic.
The flow property makes $A^s_{\chi_0}$ constant on each stable orbit.
It equals $a+O(\|\boldsymbol w\|_\infty^2)$, and on either stable
coordinate plane it equals the corresponding $\kappa_r$ by the first
integral there.

Let $r_{\rm u}\in\{u,v,z\}$ denote the physical coordinate used as
$x_{\rm u}$ at this node. For a positive constant $\sigma_{\chi_0}$ introduce the
center coordinate
\begin{equation}\label{eq:stable-center}
 \zeta_{\chi_0}
 =\sigma_{\chi_0}\bigl(A^s_{\chi_0}(a,\boldsymbol w)
             +\kappa_{r_{\rm u}}(a,x_{\rm u})-a-\chi_0\bigr).
\end{equation}
Its $a$-derivative on the equilibrium line is $\sigma_{\chi_0}$ and its
first transverse derivatives there vanish. Together with the unchanged
three transverse coordinates it is thus an analytic chart with the same
diagonal linearization. On $x_{\rm u}=0$ its value is
$\sigma_{\chi_0}(A^s_{\chi_0}-\chi_0)$, so its level sets on this
hyperplane are the stable fibers. On $\boldsymbol w=0$ its value is
$\sigma_{\chi_0}(\kappa_{r_{\rm u}}-\chi_0)$, so it is constant on each
outgoing connection. In particular, on each of the three coordinate
planes the chart records the exact endpoint label
$\sigma_{\chi_0}(\kappa_r-\chi_0)$, even at a positive distance from the
equilibrium. Both reference connections are now coordinate axes and all
three transverse coordinate hyperplanes remain invariant. The center component of the vector field vanishes both on
$x_{\rm u}=0$ and on $\boldsymbol w=0$. Factoring out $x_{\rm u}$ and
applying the first-order Taylor formula in $\boldsymbol w$ therefore gives
$\dot\zeta_{\chi_0}=x_{\rm u}\sum_{i=1}^2 w_i b_i$ with analytic
coefficients $b_i$. This factorization controls the center displacement even when the passage takes arbitrarily long.
Compare the straightening of the invariant fibers and the resulting center equation in \cite[eqs.~(4.3) and~(4.6)]{LRT}.

\smallskip\noindent\emph{The maps between sections.}
Fix a sufficiently small $\varepsilon>0$. Use $x_{\rm ss}=\varepsilon$
as incoming section and $x_{\rm u}=\varepsilon$ as outgoing section at each
node. The section centers are their intersections with the reference
connections. Near each such intersection, the logarithmic derivative of
the fixed transverse coordinate has the nonzero sign of its eigenvalue,
so the intersection is transverse. The segment of a connection between
successive sections is a compact regular orbit segment of finite duration.
For instance, the outgoing section at $d$ and the incoming section at $b$
both prescribe $z=\varepsilon$, first on the increasing branch and then
on the decreasing branch. The implicit function theorem at the second
crossing yields a smooth hitting time for nearby initial states on the
first section. On each reference flight the active coordinate exceeds $\varepsilon$ between its increasing and decreasing crossings, by the three explicit connection formulas. Away from short neighborhoods of the endpoints, the excess has a positive minimum. Continuous dependence and transversality at the endpoints thus exclude an earlier return for nearby initial states. Applying the same argument to the reversed flow gives a
smooth inverse to the resulting map between sections.

Each of the three maps sends the section center to the next section center.
The two unused physical coordinates vanish on invariant hyperplanes in both
time directions. Thus their zero sets in the outgoing section map
\emph{onto} their respective zero sets in the next incoming section.
For example, on the edge $d\to b$ the unused coordinates $(v,u)$, in the
order $(x_{\rm ss},x_{\rm s})$ at $d$, have roles
$(x_{\rm s},x_{\rm u})$ at $b$. On $b\to k$ the pair is $(z,v)$, and on
$k\to d$ it is $(u,z)$, with the same interchange of roles.
Restricting each map and its inverse to smaller relatively compact
neighborhoods bounds their first and second derivatives. Taking the
maximum over the three edges gives a bound independent of the number
of repetitions of the cycle.

On the boundary line where both unused coordinates vanish, regard an
excursion as mapping the nearby endpoint $\chi$ at the source to its
other endpoint $f(\chi)$ at the target. The three functions $f$, in the
order of \eqref{cycle}, are $4/\chi$, $2-\chi$ and $-2-\chi$. If the
reference endpoints are $\chi_0$ and $\chi_1=f(\chi_0)$, the boundary
map in the two section charts is exactly
\[
 \zeta_{\chi_0}\longmapsto
 \sigma_{\chi_1}\left(
 f\bigl(\chi_0+\zeta_{\chi_0}/\sigma_{\chi_0}\bigr)-\chi_1\right).
\]
Indeed \eqref{eq:stable-center} records the endpoint on the entire arc
through either section. The absolute derivatives $|f'(\chi_0)|$ are
$4/d^2,1,1$. Set
\[
 \Lambda=(4/d^2)^{1/3}>1,\qquad
 \sigma_d=1,\qquad \sigma_b=\Lambda^{-2},\qquad \sigma_k=\Lambda^{-1}.
\]
Then $\sigma_{\chi_1}|f'(\chi_0)|/\sigma_{\chi_0}=\Lambda$ on every
edge. On smaller center intervals the derivative in absolute value is at
least $(1+\Lambda)/2$. The inverse of each boundary map has Lipschitz
constant at most $2/(1+\Lambda)<1$, and the forward maps are Lipschitz
on these intervals by smoothness. All the constants above may be fixed once for the three nodes and edges.

\smallskip\noindent\emph{A positive orbit by successive returns.}
We give a direct existence proof using the two sections just constructed.
On an incoming section write $p_{\rm in}=x_{\rm u}/\varepsilon$,
$q_{\rm in}=x_{\rm s}/\varepsilon$, $r=\max(p_{\rm in},q_{\rm in})$, and write $\zeta$ for its
center coordinate. On the outgoing section use the pair
$\boldsymbol w_{\rm out}=(x_{\rm ss},x_{\rm s})/\varepsilon$.
Let $g_i$ denote the exact boundary map from node $i$ to the next node,
as computed above. It fixes zero in the centered charts and
$|g_i'|\ge\lambda_{\rm c}=(1+\Lambda)/2>1$ on a sufficiently small interval.

We first estimate a passage starting with $0<p_{\rm in},q_{\rm in}\le1$.
At each node fix $\eta_{\rm sp}=1/100$, and set
\[
 m_{\rm u}=\mu_{\rm u}-\eta_{\rm sp},\quad \overline\mu_{\rm u}=\mu_{\rm u}+\eta_{\rm sp},\quad
 m_{\rm ss}=\mu_{\rm ss}-\eta_{\rm sp},\quad m_{\rm s}=\mu_{\rm s}-\eta_{\rm sp} .
\]
Table~\ref{tab:spectrum} gives $m_{\rm u},m_{\rm s}>0$ and, with
$\varkappa=1/8$, $m_{\rm ss}/\overline\mu_{\rm u}>1+\varkappa$ and $m_{\rm s}/\overline\mu_{\rm u}>\varkappa$
at all three nodes. By shrinking the node neighborhoods and the common
section height $\varepsilon$, the smooth multiplicative coefficients of
$x_{\rm u},x_{\rm ss},x_{\rm s}$ lie respectively in
$[m_{\rm u},\overline\mu_{\rm u}]$, $(-\infty,-m_{\rm ss}]$, and $(-\infty,-m_{\rm s}]$.
Choose $h_{\rm c}>0$ so that these bounds hold up to $|\zeta|\le 2h_{\rm c}$ and
$0\le x_{\rm u},x_{\rm ss},x_{\rm s}\le\varepsilon$, and so that the
outgoing boundary segments $|\zeta|\le2h_{\rm c}$ and neighborhoods of them
lie in the domains of the three smooth excursion maps. Shrink $h_{\rm c}$ also
to retain $|g_i'|\ge\lambda_{\rm c}$ there.

Write $t$ for the elapsed logarithmic time since entry. Until exit or
departure from the chosen box, $x_{\rm ss}(t)\le\varepsilon e^{-m_{\rm ss}t}$,
$x_{\rm s}(t)\le\varepsilon q_{\rm in} e^{-m_{\rm s}t}$ and
$x_{\rm u}(t)\le\min(\varepsilon,\varepsilon p_{\rm in} e^{\overline\mu_{\rm u}t})$.
Let $B$ bound the absolute values of both coefficients $b_i$ in
$\dot\zeta=x_{\rm u}(x_{\rm ss} b_1+x_{\rm s} b_2)$ on all three boxes.
Integrating the first product with $x_{\rm u}\le\varepsilon p_{\rm in} e^{\overline\mu_{\rm u}t}$
and the second with $x_{\rm u}\le\varepsilon$ yields
\[
 |\zeta(t)-\zeta(0)|\le C_0r,\qquad
 C_0=B\varepsilon^2\max_{\rm nodes}
 \left(\frac1{m_{\rm ss}-\overline\mu_{\rm u}}+\frac1{m_{\rm s}}\right).
\]
Thus $|\zeta(0)|\le h_{\rm c}$ and $C_0 r<h_{\rm c}$ keep the trajectory strictly inside
the center faces until it reaches $x_{\rm u}=\varepsilon$.
This exit takes finite time $\mathcal T$ because $x_{\rm u}(t)\ge\varepsilon p_{\rm in} e^{m_{\rm u}t}$.
Also $\mathcal T\ge \overline\mu_{\rm u}^{-1}\log(1/p_{\rm in})$. At exit the two transverse coordinates satisfy
\[
 \frac{x_{\rm ss}(\mathcal T)}{\varepsilon}\le p_{\rm in}^{m_{\rm ss}/\overline\mu_{\rm u}},
 \qquad
 \frac{x_{\rm s}(\mathcal T)}{\varepsilon}\le q_{\rm in} p_{\rm in}^{m_{\rm s}/\overline\mu_{\rm u}},
 \qquad \|\boldsymbol w_{\rm out}(\mathcal T)\|_\infty\le r^{1+\varkappa}.
\]

In the scaled transverse coordinates write the smooth excursion as
$G_i(\boldsymbol w_{\rm out},\zeta)$, taking values in the next incoming section, so that
$G_i(0,\zeta)=(0,0,g_i(\zeta))$. On sufficiently small closed tubes about
the three boundary segments, let $C_{\rm exc}\ge1$ bound the operator norms
$\|\partial_{\boldsymbol w_{\rm out}}G_i\|_{\infty\to\infty}$, and put
$C_{\rm cen}=\max_{i,|\zeta|\le2h_{\rm c}}|g_i'(\zeta)|$.
The mean value estimate for $G_i$ and the center drift bound give,
for one passage and excursion,
\begin{equation}\label{eq:positive-return-estimates}
 r'\le C_{\rm ret} r^{1+\varkappa},\qquad
 |\zeta'-g_i(\zeta)|\le C_{\rm ret} r,\qquad C_{\rm ret}=C_{\rm exc}+C_{\rm cen}C_0 .
\end{equation}
Here $r$ is small enough that the whole transverse line segment from
$0$ to $\boldsymbol w_{\rm out}(\mathcal T)$ stays in the tube. The physical transverse variables
stay strictly positive on every finite part of this map, since for each of
them $\dot x=xF$ gives $x(t)=x(0)\exp(\int_0^t F\,\dd t')$.
The maps used below are therefore continuous at every point of their
domains with $p_{\rm in},q_{\rm in}>0$.

Take $0<r_0<1$ small enough for the tube bounds, $C_0r_0<h_{\rm c}$,
$C_{\rm ret}r_0^{\varkappa}<1/2$, and $C_{\rm ret}r_0<(\lambda_{\rm c}-1)h_{\rm c}$. A return with
$r\le r_0$ then satisfies $r'\le r/2$.
If the initial centers are $-h_{\rm c}$ and $h_{\rm c}$, their respective images lie
strictly beyond opposite ends of $[-h_{\rm c},h_{\rm c}]$, even when the transverse
coordinates at the two ends differ. Indeed $g_i$ is monotone,
$g_i(0)=0$, and $|g_i(\pm h_{\rm c})|\ge\lambda_{\rm c} h_{\rm c}$.

On the incoming section at $k$ fix any $p_{\rm in},q_{\rm in}\in(0,r_0]$ and vary
the initial center over $I_0=[-h_{\rm c},h_{\rm c}]$. We inductively choose nested
closed parameter intervals $I_j$. For parameters in $I_j$ the first
$j$ returns exist, their centers stay in $[-h_{\rm c},h_{\rm c}]$, and the $j$th
centers at the two ends of $I_j$ are $-h_{\rm c}$ and $h_{\rm c}$ in either order.
The $(j+1)$st return is defined on the whole of $I_j$ by the local
and global bounds. Its center is continuous and lies beyond opposite
ends of $[-h_{\rm c},h_{\rm c}]$ at the endpoints. Orient $I_j$ so that this center
starts below $-h_{\rm c}$. Take its last hit of $-h_{\rm c}$, and then its first
subsequent hit of $h_{\rm c}$. The closed interval between these hits is
$I_{j+1}$, throughout which the new center stays in $[-h_{\rm c},h_{\rm c}]$.
The nested closed intervals lie in the compact interval $I_0$, so their intersection is nonempty. Every parameter in the intersection determines one positive
orbit with all the required returns.

For that orbit let $(r_j,\zeta_j)$ be the successive incoming values.
We have $r_j\le 2^{-j}r_0$. From \eqref{eq:positive-return-estimates}
and $|g_i(\zeta)|\ge\lambda_{\rm c}|\zeta|$,
\[
 |\zeta_j|\le \lambda_{\rm c}^{-m}h_{\rm c}+
 C_{\rm ret}\sum_{\ell=0}^{m-1}\lambda_{\rm c}^{-\ell-1}r_{j+\ell}
 \le \lambda_{\rm c}^{-m}h_{\rm c}+\frac{C_{\rm ret}r_j}{\lambda_{\rm c}-1}.
\]
Letting $m\to\infty$ proves $\zeta_j\to0$. The exit bounds give
convergence of the outgoing points as well. The excursions converge
to their reference segments by continuous dependence and transversality.
For a local passage of duration $\mathcal T$, the first and last $S$ units of
time approach the incoming and outgoing reference arcs, respectively,
for each fixed $S>0$, by continuous dependence in forward and backward
time. On $S\le t\le\mathcal T-S$,
\[
 x_{\rm ss}(t)\le\varepsilon e^{-m_{\rm ss}S},\quad
 x_{\rm s}(t)\le\varepsilon e^{-m_{\rm s}S},\quad
 x_{\rm u}(t)\le\varepsilon e^{-m_{\rm u}S},\quad
 |\zeta(t)|\le|\zeta_j|+C_0r_j .
\]
The bound for $x_{\rm u}$ follows by integrating its positive growth
rate from $t$ to exit. Taking $S$ large and then $j$ large shows that
the full passages approach the union of the arcs and the equilibria.
All these passages and excursions remain in a common compact set, where
continuation for the smooth polynomial vector field excludes finite-time
blow-up. Moreover their local passage times satisfy $\mathcal T_j\ge \overline\mu_{{\rm u},j}^{-1}\log(1/p_{{\rm in},j})$
with $p_{{\rm in},j}\le r_j\to0$ and only three possible values of $\overline\mu_{{\rm u},j}$.
The returns therefore occur at logarithmic times tending to infinity,
and the selected positive orbit exists throughout this tail.
\end{proof}

\subsection{Crossings of the target center}
For the recurrence of zeros without prescribing an itinerary and the induced approximate Kasner map, see \cite[Lemma~4 and Proposition~5]{YKLi}. We locate the zeros relative to the sections of our cycle.
Fix an orbit given by Proposition~\ref{prop:positive-cycle}. In a sufficiently small neighborhood of $\mathsf e(k)$ we have $a<k/2<0$. On successive entries into that neighborhood through the incoming section, $u=\varepsilon$ and $v\to0$. On the successive exits through the outgoing section, $v=\varepsilon$ and $u\to0$. These limits follow from convergence of the section points to the corresponding points of the reference connections. The continuous function $\rho=\tfrac12\log(u/v)$ goes from positive to negative in each sufficiently late local passage. Its derivative is $a<0$ throughout. There is consequently exactly one time $\tau_j$ with $\rho(\tau_j)=0$ in that passage. We first analyze these decreasing crossings.

Each accumulation point at these crossing times lies in the cycle, belongs to the closed neighborhood of $\mathsf e(k)$, and has $u=v$. The incoming $u$-arc has $u>0=v$ and the outgoing $v$-arc has $v>0=u$. The neighborhood is disjoint from the third connecting arc. The only possible accumulation point is therefore $\mathsf e(k)$, and compactness gives
\begin{equation}
 a(\tau_j)\longrightarrow k,\qquad c(\tau_j),z(\tau_j)\longrightarrow0,
 \qquad \rho(\tau_j)=0 . \label{cross}
\end{equation}
For every $S>0$, smooth dependence on the initial state in \eqref{poly} gives convergence of the translated solutions to $\mathsf e(k)$ on $[-S,S]$, with all time derivatives. In particular, the time from a crossing to the next exit from the node neighborhood tends to infinity, since the exit has $v=\varepsilon$. Thus $\tau_{j+1}-\tau_j\to\infty$.

The initial data giving these passages can be specified on any one regular slice of the selected orbit. At $R=R_0$ its positive state determines $\rho=\tfrac12\log(u/v)$, $\dot\rho=a$, $\sqrt\alpha=\sqrt{uv}/(nR_0)$ and $e^\beta=R_0z/K$. Equations \eqref{circle}, \eqref{Q} and \eqref{aux} then reconstruct the periodic vacuum data. In particular the same data determine every crossing in \eqref{cross}.

\begin{lemma}\label{lem:crossing-rate}
Number the successive incoming sections of the orbit constructed in
Proposition~\ref{prop:positive-cycle} by $m=0,1,\ldots$, starting at a
sufficiently late $k$-entry. The $j$th selected zero $\tau_j$ then
lies in the $k$-passage with $m=3j$, $j=0,1,\ldots$. Put
$\Lambda_{\rm r}=(9/8)^3$ and $\Delta_j=\tau_{j+1}-\tau_j$. There
are constants $A,B_1,C_1>0$ such that
\begin{equation}\label{eq:crossing-rate}
 \Delta_j\ge A\Lambda_{\rm r}^{\,j},\qquad
 |a(\tau_j)-k|+c(\tau_j)+z(\tau_j)
       \le C_1\exp(-B_1\Lambda_{\rm r}^{\,j}).
\end{equation}
More precisely, write $p_m,q_m,r_m$ for the incoming quantities in
the proof of Proposition~\ref{prop:positive-cycle}. At each $k$-passage,
with $p=p_{3j}=v_{\rm in}/\varepsilon$,
$q=q_{3j}=z_{\rm in}/\varepsilon$ and $r=r_{3j}=\max(p,q)$, one has
\[
 nc(\tau_j)\le\varepsilon p^{2/3},\qquad
 z(\tau_j)\le\varepsilon q p^{1/6},\qquad |a(\tau_j)-k|\le C_2r .
\]
The constants may be chosen uniformly for the selected orbits with the
same section boxes, section height $\varepsilon$ and upper bound $r_0$
from \eqref{eq:positive-return-estimates} and the choice following it.
\end{lemma}

\begin{proof}
Write $g=9/8$ and $C=C_{\rm ret}\ge1$. To distinguish the prescribed
upper bound for the initial transverse coordinates from their successive
values, denote this upper bound by $\bar r$. Since
$C\bar r^{1/8}<1/2$, the number $B=-\log(C^8\bar r)$ is positive.
The first estimate in \eqref{eq:positive-return-estimates} gives
$C^8r_{m+1}\le (C^8r_m)^g$. Iteration yields
\[
 r_m\le C^{-8}\exp(-B g^m).
\]
Between $\tau_j$ and $\tau_{j+1}$ lies the entire passage at $d$
with incoming index $3j+1$. Its duration is at least
$\log(1/p_{3j+1})/(d+\eta_{\rm sp})$. Since $p_m\le r_m$, this
proves the first bound in \eqref{eq:crossing-rate} with
$A=Bg/(d+\eta_{\rm sp})$.

At a $k$-entry one has $u=\varepsilon$ and $v=\varepsilon p$.
Let $t_*$ be the elapsed time from entry to the crossing $u=v$.
Within this box $a<0$, and
$\dot v/v=-a-1+z^2/2\le-k-1+\eta_{\rm sp}$
gives $|a|\le |k|+\eta_{\rm sp}$. Integration of
$\partial_\tau\log(u/v)=2a$ therefore gives
\[
 t_*\ge \frac{\log(1/p)}{2(|k|+\eta_{\rm sp})}.
\]
The stable rates give $u(\tau_j)\le\varepsilon e^{-m_{\rm ss}t_*}$
and $z(\tau_j)\le\varepsilon q e^{-m_{\rm s}t_*}$.
Here $m_{\rm ss}=1-k-\eta_{\rm sp}$ and $m_{\rm s}=1-\eta_{\rm sp}$.
With $\eta_{\rm sp}=1/100$ the ratios of these two rates to
$2(|k|+\eta_{\rm sp})$ exceed $2/3$ and $1/6$, respectively.
At the crossing $nc=u=v$, proving the two transverse bounds.

The inverse expansion estimate for the incoming centers in the proof of
Proposition~\ref{prop:positive-cycle} gives
$|\zeta_{3j}|\le Cr/(\lambda_{\rm c}-1)$, and the center drifts by at
most $C_0r$ during the passage. By \eqref{eq:stable-center},
$A^s_k(a,\boldsymbol w)-a=O(\|\boldsymbol w\|^2)$ and
$\kappa_v(a,v)-a=O(v^2)$ uniformly on the box. Consequently at the
crossing,
\[
 |a-k|\le \sigma_k^{-1}|\zeta_k|+C'(u^2+v^2+z^2)\le C_2 r .
\]
Together the three bounds give a defect at most a constant times
$r_{3j}^{\,2/3}$, proving the second estimate in
\eqref{eq:crossing-rate} with $B_1=2B/3$.
\end{proof}

\subsection{The return map in logarithmic coordinates}\label{sec:log-return}

Use the sections of Proposition~\ref{prop:positive-cycle} and number whole circuits by $j$, starting at an incoming section at $k$. At an incoming section put $\mathsf P_{\rm in}=\log(1/p_{\rm in})$, $\mathsf Q_{\rm in}=\log(1/q_{\rm in})$ and $\boldsymbol v=(\mathsf P_{\rm in},\mathsf Q_{\rm in})^{\mathsf T}$. Write $\boldsymbol v_{i,j}$ for this vector at node $i$ in circuit $j$, and set $\lambda=3+2\sqrt2$. Between successive decreasing zeros $\tau_j,\tau_{j+1}$ of $\rho$, denote the increasing zero by $\widehat\tau_j$ whenever it exists and is unique.

\begin{proposition}\label{prop:sharp-return}
For every orbit selected by Proposition~\ref{prop:positive-cycle} the increasing zero exists and is unique in every sufficiently late circuit. For some $D_{\rm t}>0$ depending on the orbit and the indexing,
\begin{equation}\label{eq:half-circuit-times}
 \widehat\tau_j-\tau_j=D_{\rm t}\lambda^j+O(1),\qquad
 \tau_{j+1}-\widehat\tau_j=D_{\rm t}\lambda^j+O(1).
\end{equation}
At the increasing zeros, the polynomial states of even and odd index each converge to an interior point of the $z$-connection. For all sufficiently small positive $p_{\rm in}=q_{\rm in}$ on the initial $k$-section, the two limiting points are distinct.
\end{proposition}

\begin{proof}
At node $i$ let $U_i,S_i,J_i$ denote the smooth polynomial coefficients of $\dot x_{\rm u}/x_{\rm u}$, $-\dot x_{\rm s}/x_{\rm s}$ and $-\dot x_{\rm ss}/x_{\rm ss}$. Their values at $\mathsf e(i)$ are $\mu_{\rm u},\mu_{\rm s},\mu_{\rm ss}$ in Table~\ref{tab:spectrum}. All three have positive upper and lower bounds on the box. Write $T_{\rm loc}$ for the local passage time, $\mathsf P=\mathsf P_{\rm in}$, $\mathsf Q=\mathsf Q_{\rm in}$, and mark the next incoming values by primes. Since $\int U_i\,\dd t=\mathsf P$, we have $T_{\rm loc}\asymp \mathsf P$. The remaining stable coordinate becomes the next unstable coordinate, and the incoming stable coordinate becomes the next remaining stable coordinate. Their logarithms change by bounded amounts during the finite flight between boxes. Integration gives common constants $0<m<M$ and $C>0$ such that
\[
 \mathsf Q+m\mathsf P-C\le \mathsf P'\le \mathsf Q+M\mathsf P+C,\qquad m\mathsf P-C\le \mathsf Q'\le M\mathsf P+C .
\]
Both $\mathsf P,\mathsf Q$ tend to infinity by Lemma~\ref{lem:crossing-rate}. The bounds first give $\mathsf Q'/\mathsf P'\le C_1$, and the same upper bound persists at every subsequent entry. One further application gives $\mathsf Q''/\mathsf P''\ge c_1>0$. Thus $\mathsf P\asymp \mathsf Q$ after two entries. For $\mathsf P=\mathsf Q$ initially and sufficiently large, the comparison holds from the first entry with common constants.

Fix a $C^1$ function $H_0$ on a node box with $H_0(\mathsf e(i))=0$. Denote by $I_i[H_0]$ the sum of its integrals over the incoming reference connection from section to equilibrium and the outgoing reference connection from equilibrium to section, both in forward flow time. The tails converge exponentially. On each reference half-orbit its nonzero transverse coordinate $x$ tends exponentially to zero and the endpoint formula gives $a-i=O(x^2)$. We claim
\begin{equation}\label{eq:half-orbit-integrals}
 \int_0^{T_{\rm loc}} H_0\,\dd t=I_i[H_0]+O(e^{-\delta_1\mathsf P})
\end{equation}
for some $\delta_1>0$. Set $r=\exp[-\min(\mathsf P,\mathsf Q)]$. The two endpoints of the local passage lie within $O(r)$ of their reference section points by the transverse estimates and the bound $|\zeta(t)|\le Cr$ on the selected orbit. Take $h=\delta_2\min(\mathsf P,\mathsf Q)$ with $\delta_2>0$ so small that $2h<T_{\rm loc}$ and $re^{Lh}\le\sqrt r$, where $L$ bounds the Lipschitz constants of the vector field near the boxes. On the first and last intervals of length $h$, forward and backward continuous dependence give an integral error of at most $Ch\sqrt r$. On the middle interval each transverse coordinate is $O(e^{-c_2h})$ by the entry and exit estimates. The center coordinate \eqref{eq:stable-center} gives $|a-i|\le C(r+x_{\rm u}^2+x_{\rm ss}^2+x_{\rm s}^2)$ there. Thus the middle interval contributes $O(\mathsf P(r+e^{-c_2h}))$, and the omitted reference tails contribute $O(e^{-c_3h})$. This proves \eqref{eq:half-orbit-integrals} since $\mathsf P\asymp \mathsf Q$.

On the reference flight between sections, denote by $E_{\rm s},E_{\rm ss}$ the integrals of the logarithmic growth coefficients of the two unused physical coordinates, labeled at departure. The coefficients extend smoothly to the invariant planes. Smooth dependence and transversality at arrival give an error $O(r)$ for each flight integral. Write $c_U=I_i[U_i-\mu_{\rm u}]$, $c_S=I_i[S_i-\mu_{\rm s}]$ and $c_J=I_i[J_i-\mu_{\rm ss}]$. Integrating $U_i$ gives $T_{\rm loc}=(\mathsf P-c_U)/\mu_{\rm u}+O(e^{-\delta_1\mathsf P})$. Integrating $S_i,J_i$ and then including the flight gives
\begin{align}
 \boldsymbol v'&=M_i\boldsymbol v+\boldsymbol b_i+O(e^{-\delta_3\mathsf P}),&
 M_i&=\begin{pmatrix}\mu_{\rm s}/\mu_{\rm u}&1\\
                       \mu_{\rm ss}/\mu_{\rm u}&0\end{pmatrix},\label{eq:affine-log-return}\\
 \boldsymbol b_i&=\begin{pmatrix}
 c_S-(\mu_{\rm s}/\mu_{\rm u})c_U-E_{\rm s}\\
 c_J-(\mu_{\rm ss}/\mu_{\rm u})c_U-E_{\rm ss}
 \end{pmatrix} .\notag
\end{align}
The constant vector depends only on the reference arcs and sections.
For simple heteroclinic cycles, the power laws of Krupa and Melbourne \cite[Corollary~4.2]{KM} lead to transition matrices in logarithmic coordinates \cite[\S4.2]{PA}. The matrices $M_i$ have the type~C form displayed there. Buchner \cite[\S\S2.2 and~3.5]{Buchner} uses logarithms to compose linearized passages in a Bianchi model. Here we also control motion along the line of equilibria. The affine terms and summable errors in \eqref{eq:affine-log-return} will determine the two limiting phases.

Put $x_0=1+\sqrt2$, so $\lambda=x_0^2$. The first columns of $M_k,M_d,M_b$ are respectively
\[
 \begin{pmatrix}1/(2x_0-3)\\(2x_0-1)/(2x_0-3)\end{pmatrix},\qquad
 \begin{pmatrix}x_0/2-1\\x_0/2+1\end{pmatrix},\qquad
 \begin{pmatrix}(2x_0+1)/(2x_0-1)\\2x_0/(2x_0-1)\end{pmatrix}.
\]
Using $x_0^2=2x_0+1$ gives $\tr(M_bM_dM_k)=2x_0$ and $\det(M_bM_dM_k)=-x_0^2$. Hence $M=M_bM_dM_k$ has eigenvalues $\lambda,-1$. Its expanding eigenvector is $\boldsymbol e=(1,1/2)^{\mathsf T}$. Explicitly,
\[
 M_k\boldsymbol e=D_d(1,2)^{\mathsf T},\qquad
 M_dM_k\boldsymbol e=D_b(1,1)^{\mathsf T},\qquad
 D_d=\frac{2x_0-1}{2(2x_0-3)},\quad D_b=\frac{x_0(2x_0-1)}4 .
\]
Set $\boldsymbol b=M_bM_d\boldsymbol b_k+M_b\boldsymbol b_d+\boldsymbol b_b$ and $\boldsymbol v_*=(I-M)^{-1}\boldsymbol b$. Subtracting $\boldsymbol v_*$ from the three-step recursion leaves a linear iteration with errors $\boldsymbol e_j$ satisfying $\sum_j\|\boldsymbol e_j\|<\infty$. Indeed, at entry $m$ the proof of Lemma~\ref{lem:crossing-rate} gives $\min(\mathsf P,\mathsf Q)\ge c_4(9/8)^m$. Projection onto the two eigenspaces gives a constant $A_{\rm t}>0$ and a vector $\boldsymbol v_-$ in the $-1$ eigenspace such that
\begin{equation}\label{eq:log-return-asymptotics}
 \boldsymbol v_{k,j}=A_{\rm t}\lambda^j\boldsymbol e+\boldsymbol v_*+
       (-1)^j\boldsymbol v_-+o(1).
\end{equation}
For the expanding component, divide its recursion by the corresponding power of $\lambda$ and sum. After restoring the factor $\lambda^j$, the error from the series tail is bounded by $C\sum_{m\ge j}\|\boldsymbol e_m\|$. For the other component multiply each iterate by $(-1)^j$ and sum the errors. Since the entries of $\boldsymbol v_{k,j}$ tend to $+\infty$ and the projection onto the $-1$ eigenspace is bounded, $A_{\rm t}>0$.

On the finite flight from $k$ to $d$, $\rho\to-\infty$ uniformly since $v$ stays positive on the reference segment and $u\to0$. On the flight from $b$ to $k$, $\rho\to+\infty$ uniformly. Between the $d$-entry and $b$-exit we have $a\ge d/2$ on every sufficiently late circuit by convergence to the cycle and the choice of small node boxes. Thus $\rho$ has exactly one increasing zero there. In the $k$-box it is strictly decreasing, with its unique zero already located.

At entry to $d$, $2\rho=-\mathsf Q_d$, where $\mathsf P_d,\mathsf Q_d$ denote the incoming logarithms on that circuit. Since $\mu_{\rm u}=d$ there, integration of $\dot\rho=a$ and \eqref{eq:half-orbit-integrals} for $a-d$ give at its exit
\[
 2\rho_{\rm out}=2\mathsf P_d-\mathsf Q_d+2I_d[a-d]-2c_U+o(1).
\]
Now $(2,-1)M_k=(-1,2)$, so $2\mathsf P_d-\mathsf Q_d=(-1,2)\boldsymbol v_{k,j}+(2,-1)\boldsymbol b_k+o(1)$. The row vector $\ell_{\rm n}=(-1,2)$ annihilates $\boldsymbol e$. Thus \eqref{eq:log-return-asymptotics} gives finite limits $\rho_{\rm even},\rho_{\rm odd}$ along the two parities. Write $a_z(s),z_z(s)$ for the reference $z$-connection centered at the $d$-exit. For each parity limit $\rho_\bullet$, the equation $\rho_\bullet+\int_0^s a_z(t)\,\dd t=0$ has a unique finite root since $d\le a_z\le b$. From the $d$-exit, the actual states converge on compact time intervals to this connection. The sign on each side of the model root therefore persists, and the actual zero converges to the root on the given parity. Both limiting states lie on the open arc, where $z_z>0$ and $a_z$ increases strictly.

For $\mathsf P=\mathsf Q=L_0$ large at the first $k$-entry, iteration of \eqref{eq:positive-return-estimates} gives $\min(\mathsf P_m,\mathsf Q_m)\ge (9/8)^m(L_0-8\log C_{\rm ret})$. The constants in the preceding estimates are common to all surviving initial centers. Hence $\sum_j\|\boldsymbol e_j\|=O(e^{-c_5 L_0})$. Since $\ell_{\rm n} M=-\ell_{\rm n}$, projection at $j=0$ gives $\ell_{\rm n}\boldsymbol v_-=\ell_{\rm n}(\boldsymbol v_{k,0}-\boldsymbol v_*)+O(e^{-c_5L_0})=L_0+O(1)$. The two limits of $2\rho_{\rm out}$ differ by $2L_0+O(1)$. For sufficiently large $L_0$, the roots and the corresponding interior states are therefore distinct. The distances to the endpoint equilibria here may depend on the initial data.

Finally $2\rho=\mathsf P_k$ at entry to $k$. The bounds used for \eqref{eq:half-orbit-integrals} also bound $\int|a-k|\,\dd t$ on the box, by the same Lipschitz estimate applied to $|a-k|$. Hence the decreasing zero occurs $\mathsf P_k/(2|k|)+O(1)$ after entry. The increasing zero lies a bounded time from the $d$-exit. Put $f_k=1/(2|k|)$. The coefficients of $A_{\rm t}\lambda^j$ in the first and second gaps, obtained from $T_{\rm loc}=\mathsf P/\mu_{\rm u}+O(1)$ and the three leading vectors, are respectively
\[
 \frac1{-k-1}-f_k+\frac{D_d}{d},
 \qquad \frac{D_b}{b-1}+\lambda f_k .
\]
Substitution of $d,b,k$ reduces both to $(6+5\sqrt2)/8$. The flights have bounded duration, proving \eqref{eq:half-circuit-times}.
\end{proof}

\begin{corollary}\label{cor:phase-product}
Let $a_{\rm e},a_{\rm o}$ be the limiting values of $a$ at the even and odd increasing zeros in Proposition~\ref{prop:sharp-return}. Then
\begin{equation}\label{eq:phase-product}
 \frac{a_{\rm e}-d}{b-a_{\rm e}}\frac{a_{\rm o}-d}{b-a_{\rm o}}
       =\left(\frac{d-k}{b-k}\right)^2 .
\end{equation}
\end{corollary}

\begin{proof}
Choose one transverse cut in the interior of each reference connection. At its successive actual crossings define the following scalars, using the same formulas for every circuit:
\[
 \begin{aligned}
 H_k&=\log(uv/z^2),&
 H_d&=\log(u/v)-2\log z,& H_b&=\log(u/v)+2\log z,\\
 I_z&=\log(u/v)+\log\frac{b-a}{a-d},&
 I_u&=H_b-\log(a-k),& I_v&=-H_k+\log(d-a).
 \end{aligned}
\]
Here $I_z,I_u,I_v$ are evaluated only at the respective cuts. All arguments of the logarithms are positive there on sufficiently late circuits. The derivatives of $H_k,H_d,H_b$ extend polynomially to the boundary by \eqref{poly}. Each derivative vanishes at its respective node. On the two adjacent reference connections their primitives, up to additive constants on each arc, are
\[
\begin{array}{c|cc}
 &\text{incoming arc}&\text{outgoing arc}\\ \hline
 \dot H_k & \log(b-a)&\log(d-a)\\
 \dot H_d & -\log(a-k)&-2\log(b-a)\\
 \dot H_b & 2\log(a-d)&\log(a-k)
\end{array}
\]
Indeed, with $B=(u-v)/2$, the three derivatives in this order are
$(a^2+B^2+z^2-8)/2$ and $2a\mp(2+(z^2-a^2-B^2)/2)$, with the minus sign at $d$. Substituting $u^2=4(b-a)(a-k)$, $v^2=4(d-a)(a-k)$ and $z^2=(a-d)(b-a)$ on their respective arcs, together with $\dot a$ from \eqref{poly}, gives each entry by differentiation.

At the $z$-cut, the first integral gives
$I_z=H_d+2\log(b-a)+o(1)=H_b-2\log(a-d)+o(1)$.
At the $u$-cut it gives $I_u=-H_k+\log(b-a)+\log4+o(1)$, and at the $v$-cut it gives $I_v=-H_d-\log(a-k)-\log4+o(1)$. These estimates use convergence to interior points where the active coordinate has a positive limit. Integrate the derivative at each intervening node using \eqref{eq:half-orbit-integrals}; any portions between a section and a cut are finite reference flights and contribute their reference integrals up to $o(1)$. Evaluating the primitives at the three nodes yields
\[
 \begin{aligned}
 I_u-I_z&=2\log(b-d)-\log(b-k)+o(1),\\
 I_v-I_u&=\log(d-k)-\log(b-k)-\log4+o(1),\\
 -I'_z-I_v&=\log(d-k)+\log4-2\log(b-d)+o(1),
 \end{aligned}
\]
where the prime denotes the next circuit. Their sum gives $I_z+I'_z\to 2\log((b-k)/(d-k))$. Finally, along the reference $z$-connection, $\dot a=a(a-d)(b-a)/2$ and $b-d=4$, so $\partial_s\log((a-d)/(b-a))=2a$. With $\dot\rho=a$ this makes $2\rho+\log((b-a)/(a-d))$ constant in the limiting motion from the cut to the zero. By Proposition~\ref{prop:sharp-return} the time displacement stays bounded on each parity. Passing to the two limits and setting $\rho=0$ proves \eqref{eq:phase-product}.
\end{proof}

\begin{proposition}\label{prop:prescribed-phase}
For every $\bar a\in(d,b)$ there are positive data on the initial $k$-section for which $a(\widehat\tau_{2j})\to\bar a$. The odd limit is then determined by \eqref{eq:phase-product}. In particular one can arrange convergence of the full sequence:
\[
 (a,u,v,z)(\widehat\tau_j)\longrightarrow
    (3/\sqrt2,0,0,\sqrt{7/2}).
\]
\end{proposition}

\begin{proof}
Put $\ell_{\rm n}=(-1,2)$ and $Z_j=\ell_{\rm n}\boldsymbol v_{k,j}$. At the $d$-exit in circuit $j$, the proof of Proposition~\ref{prop:sharp-return} gives $2\rho_{\rm out}=Z_j+C_{\rm out}+o(1)$, with $C_{\rm out}$ determined by the fixed sections and reference integrals. If $a_\varepsilon$ is the reference value of $a$ at that exit, put $C_z=C_{\rm out}+\log((b-a_\varepsilon)/(a_\varepsilon-d))$. The last calculation in Corollary~\ref{cor:phase-product} then gives $\log((b-a_{\rm e})/(a_{\rm e}-d))=\lim_j Z_{2j}+C_z$. It suffices to prescribe the limit $Z_*=\log((b-\bar a)/(\bar a-d))-C_z$.

Choose $H_1>0$ with $(\lambda_{\rm c}-1/2)H_1>C_{\rm ret}$, using the constants in \eqref{eq:positive-return-estimates}. At the initial $k$-section put $\mathsf P_{\rm in}=L_0$ and $\mathsf Q_{\rm in}=(L_0+t)/2$, where $Z_*-1\le t\le Z_*+1$. In particular $Z_0=t$. Choose $L_0$ sufficiently large, as specified below. For an even number $N$ of circuits let $m_*=3N$. Use independent parameters $h_i\in[-H_1,H_1]$ for $0\le i<m_*$ and set $h_{m_*}=0$. At entry $i$, keep the transverse coordinates $p_i,q_i$ from the preceding step, put $r_i=\max(p_i,q_i)$, and prescribe the center $\zeta_i=r_i h_i$. Apply the actual passage and flight once. Denote the resulting center by $\zeta'_i$ and keep its transverse coordinates for entry $i+1$. All these finite operations are continuous on the closed parameter box. Indeed $H_1 r_0<h_{\rm c}$ for large $L_0$, and each step gives $r_{i+1}\le r_i/2$ by \eqref{eq:positive-return-estimates}.

On this entire box \eqref{eq:affine-log-return} holds with common error constants. Its proof uses only an $O(r_i)$ bound on entry and exit center coordinates, the exponential bounds in the node box, and comparability of the two incoming logarithms. Here the first bound follows from $|\zeta_i|\le H_1r_i$ and the center drift in the local passage. The coarse logarithmic bounds give the comparison from the start since $\mathsf P_{\rm in}/\mathsf Q_{\rm in}\to2$ uniformly in $t$ as $L_0\to\infty$. Iterating the first inequality of \eqref{eq:positive-return-estimates} gives $\min(\mathsf P_i,\mathsf Q_i)\ge c_6 L_0(9/8)^i$, uniformly on the box for sufficiently large $L_0$. Thus at the successive $k$-entries, $\ell_{\rm n} M=-\ell_{\rm n}$ gives
\[
 Z_{j+1}=-Z_j+\ell_{\rm n}\boldsymbol b+\epsilon_j,\qquad
 |\epsilon_j|\le C_6\exp[-c_7 L_0(9/8)^{3j}].
\]
Choose $L_0$ so that the sum of these upper bounds is less than $1/2$, independently of $N$.

Impose the $m_*+1$ equations $r_{i+1}h_{i+1}-\zeta'_i=0$ for $0\le i<m_*$ and $Z_N-Z_*=0$. Each boundary center map $g_i$ is decreasing. On the face $h_i=H_1$ the corresponding residual is at least $(\lambda_{\rm c}H_1-C_{\rm ret}-H_1/2)r_i>0$, and on $h_i=-H_1$ it is negative. For the last residual, evenness of $N$ cancels the constant $\ell_{\rm n}\boldsymbol b$; thus $|Z_N-t|<1/2$, giving opposite strict signs at the two $t$-faces. These are the face conditions of the Poincar\'e--Miranda theorem \cite{Miranda,Kulpa}. To see directly why they give a common zero, subtract the residual vector from the parameter vector and project each coordinate onto its original closed interval. Brouwer's fixed-point theorem \cite{Brouwer} gives a fixed point. The strict signs exclude boundary coordinates at this fixed point, so all residuals vanish. The resulting finite chain is one actual orbit through the terminal section.

Let $N$ tend to infinity through even integers with this $L_0$ fixed. A subsequence of the initial pairs $(t,h_0)$ converges. Each fixed number of returns of its limit exists and agrees with the limit of the corresponding finite chains, by induction using positivity, continuity of the return maps and the closed bounds $|\zeta_i|\le H_1 r_i$. The passage times diverge as in Proposition~\ref{prop:positive-cycle}. On every finite chain ending with $Z_N=Z_*$ and $N\ge 2j$,
\[
 |Z_{2j}-Z_*|\le \sum_{\ell'=2j}^{\infty} C_6
       \exp[-c_7 L_0(9/8)^{3\ell'}].
\]
First pass to the convergent initial pairs for fixed $j$, then let $j\to\infty$. This gives the prescribed even limit. Finally the function $(a-d)/(b-a)$ increases strictly from zero to infinity. To make both limits equal, take its value to be $(d-k)/(b-k)$. Solving gives $\bar a=(2db-k(d+b))/(b+d-2k)=3/\sqrt2$. The first integral $z^2=(\bar a-d)(b-\bar a)$ gives $z=\sqrt{7/2}$ there.
\end{proof}

\noindent\emph{Comparison with the statistical return law.}
At a zero of $\rho$ put $h_0=1+(a^2+z^2)/4$. Since $J_{\mathrm L}=0$, we have $H_{\mathrm L}/M=h_0$ and $p_{\mathrm L}/M=a$ in the notation following Proposition~\ref{prop:reduction}. The reciprocal Kasner parameter of \cite[eq.~(3.10)]{YKLi} is therefore
\[
 r_{\mathrm L}=\frac{|a|}{h_0+\sqrt{h_0^2-a^2}} .
\]
For the orbit with coincident parity limits in Proposition~\ref{prop:prescribed-phase}, $h_0\to3$ at both kinds of zeros. Thus $r_{\mathrm L}\to1/\sqrt2$ at decreasing zeros and $r_{\mathrm L}\to\sqrt2-1$ at increasing zeros. At a decreasing zero the displayed function is smooth near $(a,z)=(k,0)$. By \eqref{eq:crossing-rate} its distance from $1/\sqrt2$ is $O(\exp(-c_*\Lambda_{\rm r}^{\,j}))$ for some $c_*>0$. On the other hand, \eqref{eq:half-circuit-times} gives $\log\tau_j=j\log\lambda+O(1)$. This violates the lower bound $c_0(\log\tau_j)^{-9}$ on that distance in the definition of $E_A$ in \cite[\S5.3]{YKLi} for every fixed $c_0>0$ and all large $j$. The count below follows directly from the return times of the selected orbit.

\section{A Cauchy surface and a marked timelike geodesic}\label{sec:observer}

\subsection{Initial data on the three-torus}\label{sec:initial-slice}

Here is one prescription for the data in Theorem~\ref{thm}. At the first $k$-entry fix a sufficiently small $\varepsilon$ as above and $p,q_s\in(0,r_0]$. Prescribe $(u,v,z)=(\varepsilon,\varepsilon p,\varepsilon q_s)$. Here $q_s$ is an incoming coordinate; we take the spatial mean of the orbit field $Q$ to be zero initially. Use $a$ as the parameter on the incoming center interval, which is possible since $\partial_a\zeta_k>0$. Denote the resulting compact interval by $J_0$. Let $J_m$ consist of all parameters in $J_0$ whose first $m$ successive returns have incoming centers in $[-h_{\rm c},h_{\rm c}]$. These sets are nonempty by the interval construction in Proposition~\ref{prop:positive-cycle}. On $J_{m-1}$ the next return exists and is continuous. Its admissible center interval is closed, so $J_m$ is compact by induction. They are nested. Thus the prescription
\[
 a_*=\lim_{m\to\infty}\min J_m
\]
defines their least common element. Indeed the minima increase and for each fixed $m$ all subsequent minima belong to the closed set $J_m$. This fixes one initial value without assuming uniqueness of the surviving parameter. Choosing $p=q_s$ sufficiently small gives the distinct limiting states of Proposition~\ref{prop:sharp-return}. The prescription for a given even limit selects the initial logarithms and the physical center simultaneously by Proposition~\ref{prop:prescribed-phase}. For that construction let $a_{\rm init}$ be the selected physical center. For the minimum construction put $a_{\rm init}=a_*$. The same slice formulas apply to both choices.

Fix the time origin at this section and take $R_0=K=n=1$. Then $c_0=\varepsilon\sqrt p$, $\rho_0=-\frac12\log p$ and $z_0=\varepsilon q_s$. On the torus with $2\pi$-periodic coordinates $\theta,x,y$, define
\[
 D_0=\cosh\rho_0-\sinh\rho_0\cos\theta,\quad
 Q_0=(a_{\rm init}/c_0)\cos\theta,\quad N_0=z_0\sqrt{D_0}.
\]
Use the three one-forms
\[
 \omega^1=(N_0/c_0)\dd\theta,\quad
 \omega^2=D_0^{-1/2}(\dd x+Q_0\dd y),\quad
 \omega^3=\sqrt{D_0}\,\dd y .
\]
The first fundamental form is $h=\sum_i(\omega^i)^2$. To specify the second, put
\[
 \begin{aligned}
 B_c&=c_0\sinh\rho_0,&
 d_c&=(\sinh\rho_0-\cosh\rho_0\cos\theta)/D_0,\\
 e_c&=\sin\theta/D_0,&
 h_{\rm sh}&=a_{\rm init}d_c/2,\qquad j_c=B_c d_c .
 \end{aligned}
\]
Set $s_c=h_{\rm sh}-(z_0^2+a_{\rm init}^2+B_c^2)/4$. In this coframe the components of the second fundamental form are
\begin{equation}\label{eq:explicit-initial-form}
 N_0\mathsf K=
 \begin{pmatrix}
 s_c&0&-z_0/2\\
 0&-h_{\rm sh}&j_c/2\\
 -z_0/2&j_c/2&-1+h_{\rm sh}
 \end{pmatrix}.
\end{equation}
Indeed the shift vanishes, and $N_0\mathsf K$ is one half of the derivative of the spatial metric with respect to $\tau$, expressed in the coframe at that instant. Equations \eqref{radial}--\eqref{twist}, \eqref{constraints} and \eqref{Q} give $\partial_\tau\log D=2h_{\rm sh}$, $Q_\tau/D_0=j_c$ and $\partial_\tau\log(N/c)=s_c$ there. The term $\partial_\tau H=-z_0^2/c_0$ in \eqref{aux} gives the $13$ entry, and $G_\tau=-QH_\tau$ gives the zero $12$ entry.

The constraints can also be checked on the slice itself. Use local arclength $\dd r_\perp=\omega^1$. If $\mathsf A$ is the orbit metric in the coordinates $(x,y)$, its determinant is one. Write $S=\mathsf A^{-1}\partial_{r_\perp}\mathsf A/2$ for its shape endomorphism. Differentiation of $\omega^2,\omega^3$ gives, in the orthonormal orbit frame,
\[
 N_0 S=\frac12
 \begin{pmatrix}-B_c e_c&-a_{\rm init} e_c\\-a_{\rm init} e_c&B_c e_c\end{pmatrix}.
\]
In the metric $\dd r_\perp^2+\mathsf A_{AB}\dd x^A\dd x^B$ the Christoffel symbols with a radial index are $\Gamma^r_{AB}=-(\mathsf A S)_{AB}$ and $\Gamma^A_{rB}=S^A{}_B$, where $r$ denotes $r_\perp$. Since $\tr S=0$ and the orbit metric is constant along each torus, contraction gives $\operatorname{Scal}(h)=-\tr(S^2)$. Therefore
\[
 N_0^2\operatorname{Scal}(h)=-\tfrac12(a_{\rm init}^2+B_c^2)e_c^2,\qquad
 N_0^2\bigl((\tr_h\mathsf K)^2-|\mathsf K|_h^2\bigr)
       =\tfrac12(a_{\rm init}^2+B_c^2)(1-d_c^2).
\]
The second identity follows by squaring \eqref{eq:explicit-initial-form}. The relation $d_c^2+e_c^2=1$ proves the Hamiltonian constraint. The orbit components of the momentum constraint reduce to $\partial_r\mathsf K^r{}_A=0$, since all coefficients are orbit invariant and the volume density in these coordinates is one. Indeed $\mathsf K^r{}_x=0$ and $\mathsf K^r{}_y=-z_0\sqrt{D_0}/(2N_0)=-1/2$. The radial component reduces to
$\partial_r(1/N_0)-\tr(S\mathsf K_{\rm orb})=0$ by the same Christoffel symbols and $\tr_h\mathsf K=(s_c-1)/N_0$. Here $\mathsf K_{\rm orb}$ is the orbit block with one index raised. Direct differentiation gives $\partial_rN_0=B_c e_c/2$; multiplying the two displayed matrices gives $N_0^2\tr(S\mathsf K_{\rm orb})=-B_c e_c/2$. This proves the remaining constraint.

\subsection{The development of the data}
For general $n\ge1$ and $K>0$ the same reconstruction applies. Fix one positive orbit obtained in Section~\ref{sec:cycle}. Fix one regular time on it and choose the constants of integration in \eqref{Q} and \eqref{aux} by taking $q=G=H=0$ on this slice. This now fixes the pair \eqref{cauchy-pair}. The metric exists for every later logarithmic time and extends across the chosen slice to a short interval of earlier logarithmic times by local existence for \eqref{poly}.

To see that the entire resulting cylinder is a development of that one slice, restrict first to a compact interval of $R>0$. On it the positive lapse $e^{\beta-U}$ is bounded, and the spatial metric has a uniform positive lower eigenvalue relative to any fixed smooth metric on $\T^3$. A causal curve parametrized by $R$ therefore has bounded spatial speed there. If its $R$-range had an endpoint in the interior of the time interval of existence, the spatial curve would have a limit on the compact torus and the causal curve would admit an extension. Since $\dd R$ is timelike, every inextendible causal curve intersects each intermediate $R$-slice exactly once. Each such slice is Cauchy. By the maximal development theorem of Choquet-Bruhat and Geroch \cite{CBG}, in the form stated by Sbierski \cite[Theorem~2.8]{Sbierski}, this cylinder embeds isometrically, with its initial slice, into the maximal globally hyperbolic development of \eqref{cauchy-pair}. The isometric embedding is defined on the whole cylinder, so every crossing belongs to the development of the same Cauchy data.

\subsection{A uniform optical estimate}
Compactness of the orbit in the variables \eqref{poly} controls $z$, but the estimate needed for light cones is an estimate for its integral on \emph{arbitrary} late intervals.
\begin{lemma}\label{lem:optical}
Fix an initial time $\tau_{\rm a}$ in the positive orbit. For every $\epsilon>0$ there exists $C_\epsilon$ such that
\begin{equation}\label{avg}
 \int_\tau^{\tau+\Delta}z(\tau')^2\,\dd\tau'\le C_\epsilon+\epsilon \Delta
 \qquad(\tau\ge \tau_{\rm a},\ \Delta\ge0).
\end{equation}
Consequently there is a constant $C$ independent of $\tau$ and $\Delta$ such that
\begin{equation}\label{light}
 c(\tau+\Delta)\le C e^{-\Delta/2}c(\tau),\qquad
 \int_\tau^\infty c(\tau')\,\dd\tau'\le2C c(\tau).
\end{equation}
\end{lemma}

\begin{proof}
We use the Krylov--Bogoliubov averaging argument \cite{KB} on intervals whose left endpoints may vary. The key point here is that an invariant probability measure on the limiting cycle gives no mass to its open connections.
Denote the positive trajectory in the variables $(a,u,v,z)$ by $\mathsf x(\tau)$ and the compact cycle \eqref{cycle} by $\mathcal C_0$. If \eqref{avg} fails for a given $\epsilon$, there are intervals $[\tau_i^{\rm a},\tau_i^{\rm a}+\Delta_i]$ with $\int_{\tau_i^{\rm a}}^{\tau_i^{\rm a}+\Delta_i}(z^2-\epsilon)\,\dd\tau'\to+\infty$. Boundedness of $z$ forces $\Delta_i\to\infty$. The probability measures
\[
 \frac1{\Delta_i}\int_{\tau_i^{\rm a}}^{\tau_i^{\rm a}+\Delta_i}\delta_{\mathsf x(\tau')}\,\dd\tau'
\]
are supported in a common compact set. Any weak limit is supported on $\mathcal C_0$: the time spent outside a given neighborhood of the cycle is bounded by an initial time interval of fixed length. The restriction of the flow to the cycle is complete. For each fixed forward translation by $b_0>0$, the difference of the averages of a continuous bounded function and its time translate is at most $2b_0$ times its supremum norm divided by $\Delta_i$. Hence the limiting measure is invariant on the cycle.

Each open connecting orbit admits a flow-time coordinate with range $\R$. All integer translates of a half-open finite interval by its length are disjoint and have the same measure by invariance. Finiteness gives them all measure zero; their union covers the connection. The invariant probability is therefore supported on the three equilibria, where $z=0$. Its integral of $z^2$ is zero, contradicting the lower bound $\epsilon$ on the averages. This proves \eqref{avg}. Finally \eqref{radial} gives
$\log(c(\tau+\Delta)/c(\tau))=-\Delta+\tfrac12\int_\tau^{\tau+\Delta}z^2\,\dd\tau'$.
Choosing $\epsilon=1$ and integrating the resulting exponential bound proves \eqref{light}.
\end{proof}

\subsection{Construction of the geodesic}
In the metric \eqref{metric}, curves with zero conserved momenta in the two torus directions are horizontal for the projection to $(\tau,\theta)$. The quotient metric is
\begin{equation}\label{quotient}
 N^2(-\dd\tau^2+c^{-2}\dd\theta^2),\qquad
 N(\tau,\theta)=R e^\beta\sqrt{D(\tau,\theta)}.
\end{equation}
The horizontal lifting property of a semi-Riemannian submersion \cite{ONeill} is particularly simple here. A horizontal tangent annihilates $\dd y+H\dd\theta$ and $\dd x+Q\dd y+(G+QH)\dd\theta$. Conversely, vanishing of both momenta implies these identities since the orbit Gram matrix is positive definite. Substitution into the spacetime geodesic Lagrangian removes the two fiber squares. Their first derivatives with respect to the base coordinates and velocities also vanish on a horizontal tangent. Thus a horizontal lift of a quotient geodesic is a spacetime geodesic.

Fix $\theta_*=\pi/(2n)$. We may take any compact interval $I\subset(0,\pi/n)$ containing $\theta_*$ in its interior, enlarging $I$ within $(0,\pi/n)$ when a further compact subinterval is prescribed. This choice will give a nonzero spatial structure coefficient in the limit metric. The lapse has the following uniform bound:
\begin{equation}\label{lapse}
 N(\tau+\Delta,\theta')\le C e^{-\Delta/2}N(\tau,\theta)
 \qquad(\tau\ge \tau_{\rm a},\ \Delta\ge0,\ \theta,\theta'\in I).
\end{equation}
For its proof write
$2D=e^\rho(1-\cos(n\theta))+e^{-\rho}(1+\cos(n\theta))$.
Both angular factors are bounded above and away from zero on $I$. Hence $D$ is comparable to $e^{|\rho|}$ with constants independent of time, and $|\partial_\theta\log D|$ is bounded on $I$. Also
$D^2-D_\rho^2=\sin^2(n\theta)$, so $|\partial_\rho\log D|\le1$. At a fixed angle these bounds and \eqref{constraints} give
\[
 \partial_\tau\log N\le-1+\tfrac14(z^2-a^2)+\tfrac12|a|
 =-\tfrac34-\tfrac14(|a|-1)^2+\tfrac14 z^2 .
\]
Integrate this estimate using \eqref{avg} with $\epsilon=1$, then use comparability of $D$ at different angles on $I$. This gives \eqref{lapse}.

\begin{lemma}\label{lem:observer}
Let $J$ be a compact subarc of $(0,\pi/n)$. There exist a common time
$\tau_{\rm a}$ and horizontal timelike geodesics $\gamma_\vartheta$, defined for
$\tau\ge \tau_{\rm a}$ and all $\vartheta$ in a neighborhood of $J$, whose quotient
angles $\theta(\tau,\vartheta)$ tend to $\vartheta$. These angles depend
$C^1$ on $\vartheta$. Uniformly for $\vartheta\in J$, with
$w=c^{-1}\partial_\tau\theta$, one has
\begin{align}
 \frac{|w|}{\sqrt{1-w^2}}&\le Cc(\tau),\label{geo}\\
 |\theta(\tau,\vartheta)-\vartheta|
       +|\partial_\vartheta\theta(\tau,\vartheta)-1|
       &\le Cc(\tau)^2.\label{eq:observer-angle}
\end{align}
For all sufficiently large $\tau$, the map
$\vartheta\mapsto\theta(\tau,\vartheta)$ is strictly increasing on $J$.
Each geodesic has finite past proper length.
\end{lemma}

\begin{proof}
For a more general parametrization by limiting position and momentum in this radial family see \cite[Proposition~10]{YKLi}. Here we solve the zero-momentum problem directly, with estimates on derivatives in the limiting angle.
Choose the closed arc $I\subset(0,\pi/n)$ used in \eqref{lapse} with
$J$ and $\theta_*$ in its interior. Fix an open interval $V$ containing
$J$ whose closure is in the interior of $I$, and take $\delta>0$ smaller
than the distance of $\overline V$ to $\partial I$. Write
\[
 N_{\rm ref}(\tau)=N(\tau,\theta_*),\qquad f(\tau,\theta)=N(\tau,\theta)/N_{\rm ref}(\tau).
\]
On $I$, $f$ is bounded above and away from zero and all its angular
derivatives are uniformly bounded. Indeed $f^2=D(\tau,\theta)/D(\tau,\theta_*)$.
In the exponential formula for $2D$ preceding \eqref{lapse}, both angular
factors have a positive lower bound on $I$ and all their derivatives are
bounded. Also $N_{\rm ref}(v)/N_{\rm ref}(t)\le C e^{-(v-t)/2}$ for $v\ge t$
by \eqref{lapse}. From \eqref{light},
\[
 \int_t^\infty c(v)^2\,\dd v\le Cc(t)^2,\qquad
 \sup_{v\ge \tau_{\rm a}}c(v)^2\longrightarrow0\quad(\tau_{\rm a}\to\infty).
\]

The length Lagrangian $-N\sqrt{1-\dot\theta^2/c^2}$ has momentum
$p_\theta=(N/c)w/\sqrt{1-w^2}$, with equations
\[
 \dot\theta=\frac{c^2p_\theta}{\sqrt{N^2+c^2p_\theta^2}},\qquad
 \dot p_\theta=-\frac{N_\theta N}{\sqrt{N^2+c^2p_\theta^2}} .
\]
To prescribe $\theta(\infty)=\vartheta$, seek bounded continuous
functions $e_{\rm obs}=\theta-\vartheta$ and $\varpi=p_\theta/N_{\rm ref}$ on $[\tau_{\rm a},\infty)$.
Set
\[
 A(v,\theta,\varpi)=\frac{\varpi}{\sqrt{f(v,\theta)^2+c(v)^2\varpi^2}},\qquad
 B(v,\theta,\varpi)=\frac{f_\theta(v,\theta)f(v,\theta)}
                         {\sqrt{f(v,\theta)^2+c(v)^2\varpi^2}} .
\]
Boundedness of the normalized momentum gives $p_\theta(t)\to0$, selecting the family considered here. Integration from infinity gives
\begin{align*}
 e_{\rm obs}(t)&=-\int_t^\infty c(v)^2 A(v,\vartheta+e_{\rm obs}(v),\varpi(v))\,\dd v,\\
 \varpi(t)&=\int_t^\infty\frac{N_{\rm ref}(v)}{N_{\rm ref}(t)}
                      B(v,\vartheta+e_{\rm obs}(v),\varpi(v))\,\dd v .
\end{align*}
Take the right sides as a map on the closed set
$\|e_{\rm obs}\|_\infty\le\delta$, $\|\varpi\|_\infty\le M_{\rm obs}$ in the product of the
two spaces of bounded continuous functions. Since $|B|\le|f_\theta|$,
the second output is at most $2C\sup|f_\theta|$ in supremum norm.
Choose $M_{\rm obs}$ larger than this bound. With $M_{\rm obs}$ fixed, $A$ is uniformly
bounded, so for large $\tau_{\rm a}$ the first output has norm strictly less
than $\delta$. The integrals define continuous functions of $t$ by
the displayed bounds and continuity on compact time intervals.

Throughout this set, $A_\theta,A_\varpi,B_\theta$ are bounded uniformly
for large $\tau_{\rm a}$, and $|B_\varpi(v,\theta,\varpi)|\le C_{M_{\rm obs}} c(v)^2$. Put
$q_{\tau_{\rm a}}=\sup_{v\ge \tau_{\rm a}}c(v)^2$. If the changes in the two inputs have norms
$d_{\rm ang},d_\varpi$, the changes in the outputs have norms bounded respectively by
\[
 C_{M_{\rm obs}} q_{\tau_{\rm a}}(d_{\rm ang}+d_\varpi),\qquad C_{M_{\rm obs}} d_{\rm ang}+C_{M_{\rm obs}} q_{\tau_{\rm a}} d_\varpi .
\]
All constants are independent of $\vartheta\in V$. Use the norm
$\|e_{\rm obs}\|_\infty+\epsilon\|\varpi\|_\infty$, first choosing $\epsilon>0$
so that $\epsilon C_{M_{\rm obs}}<1/4$ and then increasing $\tau_{\rm a}$ so that the
Lipschitz constant is less than $1/2$. The contraction principle \cite{Banach} gives a fixed point for
each $\vartheta\in V$ on the same time interval.

The integral map is jointly $C^1$ in the inputs and $\vartheta$ near
each fixed point. In fact the first and second $(\theta,\varpi)$ derivatives
of $A,B$ are uniformly bounded there, and the two integration kernels
have uniformly bounded integrals. Taylor's formula under the integrals
therefore gives the Fr\'echet derivatives in the supremum norm.
The identity minus the input derivative is invertible by the Neumann
series in the weighted norm. The implicit function theorem gives $C^1$
dependence of $(e_{\rm obs},\varpi)$ on $\vartheta$, with uniformly bounded parameter
derivatives on $J$. The first integral equation and its parameter
derivative now give $|e_{\rm obs}(t)|+|\partial_\vartheta e_{\rm obs}(t)|\le
C\int_t^\infty c(v)^2\,\dd v$, proving \eqref{eq:observer-angle}.
In particular $\partial_\vartheta\theta>0$ for sufficiently large $\tau_{\rm a}$.
The image of the interior of $J$ on each such slice is an open interval.

Differentiation of the fixed point equations in time recovers the two
momentum equations for $\theta$ and $p_\theta=N_{\rm ref} \varpi$. In particular
$|w|/\sqrt{1-w^2}=c|\varpi|/f$, proving \eqref{geo}. The quotient curves
are timelike geodesics after proper-time parametrization. Lift them
from a common choice of initial fiber coordinates at $\tau_{\rm a}$ using
$\dot x=-G\dot\theta$, $\dot y=-H\dot\theta$. These smooth equations
are defined on every finite time interval and give the horizontal
spacetime geodesics. Their remaining proper lengths are bounded by
$\int_{\tau_{\rm a}}^\infty N_{\rm ref}(v)\sup_I f(v,\cdot)\,\dd v<\infty$ by
\eqref{lapse}.
\end{proof}

For the proof of Theorem~\ref{thm}, choose $J$ with $\theta_*$ in its interior and set $\gamma=\gamma_{\theta_*}$. The horizontal geodesic extends from this common tail back to the initial slice of Section~\ref{sec:initial-slice}. Indeed $|\dot\theta|\le c$ and $|\dot p_\theta|\le |N_\theta|$ by the momentum equations. On the intervening compact time slab the lapse is positive and all coefficients and their angular derivatives are bounded on the torus. The quotient solution and its horizontal lift therefore extend across the slab. Its position and unit tangent on the initial slice fix one spacetime geodesic. Both families of events below use this same Cauchy marking.

\section{The four-dimensional transition}\label{sec-transition}

We use a single family of coordinate maps to compare the geometry at the crossings and at the intervening times. The spatial scales in these maps are determined by the metric at the base point. This choice keeps the angular derivative of $Q$ in the limit.
Compare the centering of the connection and the local Taub approximation in \cite[eqs.~(4.12)--(4.14)]{YKLi}. We first normalize by a lapse scale and then compute its ratio to the remaining proper time along $\gamma$.

\subsection{Coordinates based at an areal slice}
Fix a time $\tau_0$ on the orbit and a center angle $\vartheta$ in the interior of $I$. Subscript $0$ in this subsection denotes evaluation at $\tau_0$, and a subscript on a function of two variables will be accompanied by its angular argument. Put
\[
 d_0=D(\tau_0,\vartheta),\qquad E_0=R_0e^{\beta_0}
       =R_0^2z_0/K,\qquad Q_{\mathrm c}=Q(\tau_0,\vartheta).
\]
Choose a lift of an arc around $\vartheta$ to $\R$. On that arc set
\[
 \widetilde x=x+\int_\vartheta^\theta G(\tau_0,\theta')\,\dd\theta',\qquad
 \widetilde y=y+\int_\vartheta^\theta H(\tau_0,\theta')\,\dd\theta' .
\]
Substituting their differentials into \eqref{metric} replaces $H$ and $G$ by
$\widehat H=H-H(\tau_0,\theta)$ and $\widehat G=G-G(\tau_0,\theta)$. We translate the fiber origin to the base point and let $\Psi_{\tau_0,\vartheta}$ be the coordinate map given by
\begin{equation}
 \tau=\tau_0+s,\qquad \theta=\vartheta+c_0\xi,\qquad
 \widetilde y=\frac{E_0}{R_0}Y,\qquad
 \widetilde x=E_0 d_0 X-Q_{\mathrm c}\frac{E_0}{R_0}Y .
 \label{eq-transition-chart}
\end{equation}
In the equations below unadorned spacetime functions are evaluated at $(\tau_0+s,\vartheta+c_0\xi)$. Define the positive time-dependent ratios
\[
 \mathcal C(s)=c/c_0,\qquad \mathcal Z(s)=z/z_0,\qquad
 \mathcal P(s)=e^{\beta-\beta_0}
\]
and the normalized coefficients
\[
 \mathcal B=\frac{Q-Q_{\mathrm c}}{R_0d_0},\qquad
 \mathcal H=\frac{c_0R_0}{E_0}\widehat H,\qquad
 \mathcal G=\frac{c_0}{E_0d_0}(\widehat G+Q\widehat H).
\]
With $R/R_0=e^{-s}$, direct substitution of \eqref{eq-transition-chart} gives
\begin{align}
 \frac{\Psi_{\tau_0,\vartheta}^{*}g}{E_0^2 d_0}
  ={}&\frac{D}{d_0}\,e^{-2s}
    \left\{\mathcal P^2(-\dd s^2+\mathcal C^{-2}\dd\xi^2)
                       +(\dd Y+\mathcal H\dd\xi)^2\right\}\notag\\
    &+\frac{d_0}{D}(\dd X+\mathcal B\dd Y+\mathcal G\dd\xi)^2 .
 \label{eq-normalized-four-metric}
\end{align}
For instance, the coefficient of the first fiber square is $D^{-1}(E_0d_0)^2/(E_0^2d_0)=d_0/D$. The coefficient of the angular part of the quotient metric follows from $e^{2\nu}=e^{2\beta}R^2/c^2$.

The equations for the normalized coefficients avoid dividing an error estimate by a small base-point scale. From \eqref{Q} one obtains
\begin{align}
 \partial_\xi\mathcal B
   &=-\frac{a}{d_0}\,e^{-s}\mathcal C^{-1}\sin(n\theta),
      \label{eq-metric-bxi}\\
 \partial_s\mathcal B
   &=-\frac{n c_0}{d_0}\,e^{-s}\mathcal C
       \left(\sinh\rho\cosh\rho\cos(n\theta)-\sinh^2\rho\right).
      \label{eq-metric-bs}
\end{align}
Indeed $Q_\theta=-(Ra/c)\sin(n\theta)$, while
$\dot Q=-nRc(\sinh\rho\cosh\rho\cos(n\theta)-\sinh^2\rho)$.
From \eqref{aux}, $\dot H=-z^2R/(Kc)$ and
$\partial_s(\widehat G+Q\widehat H)=\dot Q\,\widehat H$. Thus
\begin{equation}
 \partial_s\mathcal H=-z_0 e^{-s}\mathcal Z^2\mathcal C^{-1},
 \qquad \partial_s\mathcal G=\mathcal H\,\partial_s\mathcal B.
 \label{eq-metric-connections}
\end{equation}
Here $\mathcal G(0,\xi)=\mathcal H(0,\xi)=0$ and $\mathcal B(0,0)=0$.
The value of $\mathcal B(0,\xi)$ is obtained by integrating \eqref{eq-metric-bxi} on the central slice.

These charts are embeddings on any fixed compact box in $(s,\xi,X,Y)$ for all sufficiently large $\tau_0$. By \eqref{light}, $c_0\to0$. Boundedness of $u,v,z$ on the orbit gives
\[
 d_0\le e^{|\rho_0|}=\frac{\max(u_0,v_0)}{nc_0},\qquad
 E_0/R_0=R_0z_0/K\longrightarrow0 .
\]
Integrating $\dot c/c\ge-1$ gives $c_0\ge C R_0$ with $C>0$, so $E_0d_0\le C'R_0\to0$ as well. For two points in the box having the same image modulo the torus periods, equality of $\tau$ and then of $\theta$ first gives equality of $s,\xi$. The small range of $\widetilde y$ next gives equality of $Y$. The shear terms in $\widetilde x$ are then identical, and the small variation of $E_0 d_0 X$ gives equality of $X$. The Jacobian of \eqref{eq-transition-chart} is nonsingular.

\subsection{The limit at a zero of the signed radius}
For $\tau_0=\tau_j$ from \eqref{cross}, one has $d_0=1$ for every center angle. Set $L_j=R_j e^{\beta_j}$, where indices $j$ now denote evaluation at $\tau_j$. For $\vartheta$ near $\theta_*$ define
\[
 D_\vartheta(s)=\cosh(ks)-\cos(n\vartheta)\sinh(ks),\qquad
 \ell_\vartheta=-k\sin(n\vartheta).
\]
We write $D_*=D_{\theta_*}$ and $\ell=\ell_{\theta_*}$ for the coefficients at the limiting angle of $\gamma$.

\begin{lemma}\label{lem-metric-limit}
Define the metric $g_\vartheta$ on $\R^4$ by
\begin{align}
 g_\vartheta={}&D_\vartheta(s)\left(-e^{-(2+k^2/2)s}\dd s^2+
       e^{-k^2s/2}\dd\xi^2+e^{-2s}\dd Y^2\right)
       +D_\vartheta(s)^{-1}
                (\dd X+\ell_\vartheta\xi\,\dd Y)^2. \label{limit}
\end{align}
Write $g_*=g_{\theta_*}$. Let $\mathcal K$ be a compact coordinate box, $I'$ a compact subarc of the interior of $I$, and $m,m_\theta$ nonnegative integers. Then there exists a constant $C_{m,m_\theta,\mathcal K,I'}$ such that, for all sufficiently large $j$,
\begin{equation}
 \sup_{\vartheta\in I'}
 \left\|\partial_\vartheta^{\,m_\theta}
     \big(L_j^{-2}\Psi_{\tau_j,\vartheta}^{*}g-g_\vartheta\big)
 \right\|_{C^m(\mathcal K)}
 \le C_{m,m_\theta,\mathcal K,I'}\bigl(|a_j-k|+c_j+z_j\bigr).       \label{quant}
\end{equation}
The norm is the maximum of the absolute coordinate components and their derivatives through order $m$.
\end{lemma}

\begin{proof}
At a crossing the initial polynomial state is $(a_j,nc_j,nc_j,z_j)$ in the order $(a,u,v,z)$, and $\rho_j=0$. Adjoin $\dot\rho=a$ and the evolution equations for $\log\mathcal C,\log\mathcal Z,\log\mathcal P$ with zero initial logarithms. Their right hand sides are the polynomials in \eqref{poly}, \eqref{radial}, \eqref{twist} and the formula for $\dot\beta$ after the substitution $nc\sinh\rho=(u-v)/2$. At initial state $(k,0,0,0)$ these equations give
\[
 a=k,\qquad \rho=ks,\qquad \mathcal C=e^{-s},\qquad
 \mathcal Z=e^{(1-k^2/4)s},\qquad \mathcal P=e^{-k^2s/4}.
\]
Smooth dependence of the flow on initial data gives errors bounded by
$C(|a_j-k|+c_j+z_j)$ on every compact $s$-interval, also after any fixed number of time derivatives. The constants can be taken uniform by using a compact neighborhood of the limiting initial state small enough for the flow to exist on the prescribed interval.

It remains to estimate the fiber coefficients. On the central slice, integrating \eqref{eq-metric-bxi} gives
\[
 \mathcal B(0,\xi)
   =-a_j\int_0^\xi\sin(n(\vartheta+c_j \xi'))\,\dd \xi' .
\]
The mean value theorem bounds its difference from $\ell_\vartheta\xi$ by
$C(|a_j-k|+c_j)$ on bounded $\xi$-intervals, with the same bound for each fixed number of $\xi$ and $\vartheta$ derivatives. Equation \eqref{eq-metric-bs} gives $\partial_s\mathcal B=O(c_j)$ because $\rho$ stays bounded on the chosen time interval. The first equation of \eqref{eq-metric-connections} gives $\mathcal H=O(z_j)$, and the second gives $\mathcal G=O(c_jz_j)$. These bounds hold for the indicated mixed derivatives by differentiating the integrands. The ratio $\mathcal C$ stays bounded away from zero, the time derivatives of all three ratios are bounded, and each $\xi$ derivative of an angular function contributes a factor $c_j$. Angular derivatives with respect to $\vartheta$ are uniformly bounded even without that factor. Substitution in \eqref{eq-normalized-four-metric} proves \eqref{quant}, since $D_\vartheta$ is bounded away from zero on the chosen box and $\vartheta$-interval.
\end{proof}

\begin{lemma}\label{lem:growing-window}
Use the indexing and constants of Lemma~\ref{lem:crossing-rate} and set
$S_j=\Lambda_{\rm r}^{\,j/2}$. Let $M>0$, let $\mathcal K_{\rm sp}$
be a compact spatial coordinate box, and let $J$ be a compact subarc
of $(0,\pi/n)$, with $I$ chosen to contain $J$ in its interior. Set
$\mathcal K_j=[-M S_j,M S_j]\times\mathcal K_{\rm sp}$ and
$g_{j,\vartheta}=L_j^{-2}\Psi_{\tau_j,\vartheta}^{*}g$. For every
fixed pair of nonnegative integers $m,l$, on all sufficiently late
windows,
\begin{equation}\label{eq:growing-window}
 \sup_{\vartheta\in J}
 \left\|\partial_\vartheta^{\,l}(g_{j,\vartheta}-g_\vartheta)
       \right\|_{C^m(\mathcal K_j)}
 \le C_{m,l,M,\mathcal K_{\rm sp},J}
             \exp(-b_{\rm r}\Lambda_{\rm r}^{\,j}),\qquad b_{\rm r}=B_1/2 .
\end{equation}
The same bound, with a possibly different prefactor, holds for the
difference of the $r$th covariant derivatives of the fully covariant
Riemann tensors of the two metrics, for each fixed $r\ge0$. The
$\vartheta$ derivatives here differentiate the centers of the charts.
\end{lemma}

\begin{proof}
Write $\delta_j=|a_j-k|+c_j+z_j$. By \eqref{eq:crossing-rate},
$\delta_j\le C_1 e^{-B_1\Lambda_{\rm r}^{\,j}}$.
For any fixed $M$, the preceding gap dominates $M S_j$, so that the
backward interval is in the domain of the constructed solution.
Both the state $x=(a,u,v,z)$ and $x_*=(k,0,0,0)$ are in a common
compact ball on this interval and on the forward one. The polynomial
vector field has a bounded derivative on the ball. Gronwall's
inequality \cite{Gronwall} in each time direction gives
$|x(\tau_j+s)-x_*|\le C\delta_j e^{C|s|}$. Each positive order
time derivative of $x$ is the value of a polynomial in $x$, vanishing
at $x_*$. This gives the same bound with order-dependent constants
for time derivatives of every fixed order. The time derivatives of
$\rho,\log\mathcal C,\log\mathcal Z,\log\mathcal P$ are polynomials
in $x$. Integration from $s=0$ gives errors at most
$C\delta_j e^{C|s|}$ relative to the model functions
$ks,-s,(1-k^2/4)s,-k^2s/4$, respectively. In particular the
logarithms and $\rho$ are $O(1+|s|)$ throughout the window.

Exponentiation, inversion of the three positive ratios and the
formula for $D$ now cost at most $C e^{C|s|}$ at each fixed
derivative order. For $D^{-1}$ use $D\ge e^{-|\rho|}$.
On a fixed spatial box, replacing $\vartheta+c_j\xi$ by
$\vartheta$ in a trigonometric factor costs $O(c_j)$ also after
any fixed number of $\vartheta$ derivatives. A $\xi$ derivative
of such a factor introduces $c_j$. At $s=0$, the formula for
$\mathcal B(0,\xi)$ in the proof of Lemma~\ref{lem-metric-limit}
gives an error $O(\delta_j)$ relative to $\ell_\vartheta\xi$.
In \eqref{eq-metric-bs} the two hyperbolic factors contribute at
most $C e^{2|\rho|}$, so $\partial_s\mathcal B$ is bounded by
$C c_j e^{C|s|}$. Equation \eqref{eq-metric-connections} gives
$|\partial_s\mathcal H|\le C z_j e^{C|s|}$ and then
$|\partial_s\mathcal G|\le C c_j z_j e^{C|s|}$. These three
bounds persist for every fixed number of mixed derivatives after
enlarging the constants, by the product rule and the preceding
time estimates. Integration from zero and substitution in
\eqref{eq-normalized-four-metric} give an error at most
$C_{m,l}\delta_j e^{C_{m,l}(1+M S_j)}$ in the indicated norm.
The coordinate widths used in the embedding argument following
\eqref{eq-metric-connections} depend only on the spatial box, since
the first coordinate of the chart is $\tau=\tau_j+s$.
Thus the charts are embeddings on these windows for all large $j$.

The model metric and its inverse in the coframe of \eqref{limit}
have coefficients bounded by $C e^{C|s|}$ on the spatial box,
also in coordinates and after fixed-order differentiation.
The product of the metric error and the model inverse norm tends
to zero uniformly on $\mathcal K_j$. The inverse matrix identity
and its differentiated forms thus give $C_{m,l}\delta_j
e^{C_{m,l}(1+M S_j)}$ errors for inverse metrics as well.
In coordinates each covariant curvature derivative of fixed order
is a finite sum of products of inverse metric entries and
derivatives of metric entries. All powers and all differentiations
needed here cost at most another factor $C e^{C(1+M S_j)}$.
Since $S_j=o(\Lambda_{\rm r}^{\,j})$, each resulting error is
bounded by a constant times $e^{-b_{\rm r}\Lambda_{\rm r}^{\,j}}$,
with the lower index threshold allowed to depend on the orders.
\end{proof}

The one-forms $\dd X+\ell_\vartheta\xi\,\dd Y,\dd\xi,\dd Y$ are left-invariant for the group operation
\[
 (X,\xi,Y)\cdot(X',\xi',Y')=
 (X+X'-\ell_\vartheta\xi Y',\ \xi+\xi',\ Y+Y').
\]
The first has exterior derivative $\ell_\vartheta\,\dd\xi\wedge\dd Y$. For $\sin(n\vartheta)\ne0$ this is the Heisenberg group, so \eqref{limit} has Bianchi II spatial symmetry. The metric is vacuum by the $C^2$ convergence in Lemma~\ref{lem-metric-limit}.

The vacuum equations for the limiting metric can also be checked in its invariant frame. Write the three scale factors, in the order $(X,\xi,Y)$, as
\[
 A_1=D_\vartheta^{-1/2},\qquad A_2=e^{-2s}\sqrt{D_\vartheta},
 \qquad A_3=e^{-s}\sqrt{D_\vartheta}.
\]
Their product is the lapse $N_\vartheta=e^{-3s}\sqrt{D_\vartheta}$. Use a prime for $\partial_s$ and put $\lambda_i=\log A_i$ and $v_D=D_\vartheta'/(2D_\vartheta)$. Differentiating $D_\vartheta$ gives $D_\vartheta''=8D_\vartheta$ and $8D_\vartheta^2-(D_\vartheta')^2=\ell_\vartheta^2$. Thus
\[
 (\lambda_1',\lambda_2',\lambda_3')=(-v_D,v_D-2,v_D-1),\qquad
 v_D'=4-2v_D^2=\frac{\ell_\vartheta^2}{2D_\vartheta^2}.
\]
Let $e_i$ be the orthonormal spatial frame dual to the invariant forms multiplied by $A_i$, and let $e_0=N_\vartheta^{-1}\partial_s$. The only independent spatial bracket is $[e_2,e_3]=-b_{\rm II} e_1$, where
$b_{\rm II}=\ell_\vartheta A_1/(A_2A_3)=\ell_\vartheta/(N_\vartheta D_\vartheta)$.
On a spatial slice the Koszul formula gives
$\nabla^{(3)}_{e_1}e_2=b_{\rm II}e_3/2$,
$\nabla^{(3)}_{e_1}e_3=-b_{\rm II}e_2/2$ and
$\nabla^{(3)}_{e_2}e_3=-b_{\rm II}e_1/2$.
The reversed pairs follow from the brackets, and $\nabla^{(3)}_{e_i}e_i=0$.
Inserting these identities in the curvature definition gives the sectional curvatures of the $12$, $13$ and $23$ planes as $b_{\rm II}^2/4,b_{\rm II}^2/4,-3b_{\rm II}^2/4$, respectively. Their pairwise sums give the diagonal spatial Ricci tensor, in agreement with Milnor's formula for unimodular three-dimensional groups \cite[Theorem~4.3]{Milnor}.

Put $H_i=e_0\lambda_i$. The spacetime brackets $[e_0,e_i]=-H_i e_i$ give $\nabla_{e_i}e_0=H_i e_i$, $\nabla_{e_0}e_i=\nabla_{e_0}e_0=0$, and $\nabla_{e_i}e_j=\nabla^{(3)}_{e_i}e_j+\delta_{ij}H_i e_0$. Contracting the curvature gives
\[
 \Ric(e_0,e_0)=-\sum_i(e_0 H_i+H_i^2),\qquad
 \Ric(e_i,e_i)=\Ric^{(3)}(e_i,e_i)+e_0 H_i+H_i\sum_j H_j.
\]
Since $N_\vartheta'/N_\vartheta=\sum_i\lambda_i'$, the spatial equations reduce to
\[
 \bigl(N_\vartheta^2\Ric(e_i,e_i)\bigr)_{i=1}^3
   =(v_D',-v_D',-v_D')+(\lambda_1'',\lambda_2'',\lambda_3'')=0.
\]
The time component multiplied by $N_\vartheta^2$ is
\[
 -\sum_i\lambda_i''+\left(\sum_i\lambda_i'\right)^2-\sum_i(\lambda_i')^2
 =-v_D'+4-2v_D^2=0 .
\]
The sign changes $(X,\xi,Y)\mapsto(\epsilon\delta X,\epsilon\xi,\delta Y)$, with independent signs $\epsilon,\delta$, fix the spatial origin and act by distinct characters on the four frame directions. Their invariance forces all off-diagonal Ricci components to vanish there, and left translation gives the same conclusion throughout the slice. At $s=0$, $\vartheta=\theta_*$ one has $v_D=0$, $N_\vartheta=1$ and $\ell_\vartheta^2=8$. By the Gauss equation the spacetime sectional curvature of the $12$ plane there is $b_{\rm II}^2/4+H_1H_2=2$.

\subsection{The marked geodesic and its proper-time scale}
Take $\vartheta=\theta_j=\theta(\tau_j)$. Equation \eqref{eq:observer-angle} gives $|\theta_j-\theta_*|=O(c_j^2)$. On each compact interval $|s|\le S$ the ratio $c(\tau_j+s)/c_j$ is bounded by Lemma~\ref{lem-metric-limit}, and hence
\[
 \sup_{|s|\le S}\frac{|\theta(\tau_j+s)-\theta_j|}{c_j}
 \le C_S c_j .
\]
In particular, the marked geodesic stays within a vanishing angular distance of the center even in the rescaled coordinates. Smoothness of $\vartheta\mapsto g_\vartheta$ transfers \eqref{quant} to convergence to $g_*$ with the same order of error. At the center event the shifted connections and $\mathcal B$ vanish. The vanishing torus momenta imply that both fiber one-forms annihilate the tangent of $\gamma$. In the coordinates \eqref{eq-transition-chart} the tangent, parametrized first by $s$, therefore has spatial components $(\dd X/\dd s,\dd\xi/\dd s,\dd Y/\dd s)=(0,w(\tau_j),0)$ at the center. The rescaled metric there has unit lapse and identity spatial matrix. Since $w(\tau_j)\to0$ by \eqref{geo}, the unit tangent for the rescaled metric tends to the unit normal in the direction of increasing $s$. In \eqref{limit} the lapse depends only on $s$ and the shift vanishes. Thus its normal worldlines are geodesics. Smooth dependence in the geodesic equation, applied on any compact interval of this limiting worldline, gives smooth convergence of the marked geodesics. A subsequence of the initial orientations of any parallel orthonormal spatial triad converges by compactness of $\mathrm{SO}(3)$. The parallel transport equations then give smooth convergence of the triads on the same intervals. On a sufficiently narrow normal tube of fixed radius about a compact subinterval, convergence in the resulting normal coordinates follows by applying smooth dependence to the normal exponential maps.

Let $T_j$ be the remaining proper time on $\gamma$ after the crossing $\tau_j$, measured toward the past. The horizontal lift and the definition of $w$ give the exact formula
\[
 \frac{T_j}{L_j}=\int_0^\infty
 \frac{N(\tau_j+s,\theta(\tau_j+s))}{L_j}
       \sqrt{1-w(\tau_j+s)^2}\,\dd s .
\]
Since $D(\tau_j,\theta_j)=1$, \eqref{lapse} bounds the integrand by $C e^{-s/2}$. For fixed $s$ it tends by \eqref{cross}, \eqref{geo} and the logarithmic equations in Lemma~\ref{lem-metric-limit} to $e^{-(1+k^2/4)s}\sqrt{D_*(s)}$. Dominated convergence yields
\begin{equation}
 \lim_{j\to\infty}\frac{T_j}{L_j}
   =\int_0^\infty e^{-(1+k^2/4)s}\sqrt{D_*(s)}\,\dd s\in(0,\infty).
 \label{eq-remaining-time}
\end{equation}
Thus normalization by $T_j$ multiplies $g_*$ by a fixed positive constant in the limit. Write $\Delta_j=\tau_{j+1}-\tau_j$. At both crossings $D=1$, so \eqref{lapse} gives $L_{j+1}\le C e^{-\Delta_j/2}L_j$. Since \eqref{eq-remaining-time} bounds $T_j/L_j$ above and away from zero for all large $j$, we have
\begin{equation}\label{eq:proper-separation}
 \frac{T_{j+1}}{T_j}\le C' e^{-\Delta_j/2}\longrightarrow0 .
\end{equation}
Here $\Delta_j\to\infty$ by \eqref{cross} and the subsequent exit-time argument.

\subsection{The two Kasner limits}
Set $m_0=|k|=2\sqrt2$. Write $D_\vartheta=A_+e^{m_0s}+A_-e^{-m_0s}$, where $A_\pm>0$ since $|\cos(n\vartheta)|<1$. At $s\to\pm\infty$, $\partial_s\log D_\vartheta\to\pm m_0$ and every higher derivative of $\log D_\vartheta$ tends to zero. Use the decreasing proper time $T(s)=\int_s^\infty N_\vartheta(s')\,\dd s'$. It tends to zero as $s\to+\infty$ and to infinity as $s\to-\infty$. By l'H\^opital's rule,
\[
 \lim_{s\to\pm\infty}\frac{T(s)}{N_\vartheta(s)}
        =\frac1{3\mp m_0/2}.
\]
The Kasner exponents are the limiting logarithmic derivatives of the three scale factors with respect to $T$. Using $\partial_s\log T=-N_\vartheta/T$ gives the triples at $s\to+\infty$ and $s\to-\infty$, respectively,
\begin{equation}
 p^+=\frac{(m_0/2,\ 2-m_0/2,\ 1-m_0/2)}{3-m_0/2},\qquad
 p^-=\frac{(-m_0/2,\ 2+m_0/2,\ 1+m_0/2)}{3+m_0/2}.
 \label{kasner}
\end{equation}
Direct substitution gives $\sum_i p_i^\pm=\sum_i(p_i^\pm)^2=1$. In both triples all entries are nonzero, and
$\prod_i p_i^+-\prod_i p_i^-=12\sqrt2/343$. The unordered spectra therefore differ. Moreover $1+2p_X^-=(3-m_0/2)/(3+m_0/2)$, and entrywise substitution in \eqref{kasner} gives
\[
 p_X^+=-\frac{p_X^-}{1+2p_X^-},\qquad
 p_i^+=\frac{p_i^-+2p_X^-}{1+2p_X^-},\qquad i\in\{\xi,Y\}.
\]
This is the Kasner map in \cite[eq.\ (1.18)]{Li} for the incoming negative exponent $p_X^-$. Its one-form satisfies
$(\dd X+\ell_\vartheta\xi\,\dd Y)\wedge
 \dd(\dd X+\ell_\vartheta\xi\,\dd Y)
 =\ell_\vartheta\dd X\wedge\dd\xi\wedge\dd Y\ne0$.

In the usual Kasner parametrization the ratio of the larger positive exponent to the smaller one is $\sqrt2$ for $p^-$ and $1+\sqrt2$ for $p^+$. These are the two values in the period-two Kasner sequence of Heinzle and Uggla \cite[\S5]{HU}. The period counts changes of the unordered spectrum. The three arrows in \eqref{cycle} count connections of the reduced polynomial system.

We record why the normalized spacetime curvature has the corresponding Kasner limits. For a spatial scale factor $A$, put $h_A=\partial_T\log A$. The preceding formulas give $Th_A\to p_A^\pm$ and $T^2\partial_T h_A\to-p_A^\pm$. For the second limit differentiate
$Th_A=-(T/N_\vartheta)\partial_s\log A$ and use
$\partial_s(T/N_\vartheta)=-1-(T/N_\vartheta)\partial_s\log N_\vartheta\to0$.
The only spatial bracket coefficient, up to sign, in the orthonormal invariant frame is $b_{\mathrm{II}}=\ell_\vartheta e^{3s}D_\vartheta^{-3/2}$. Hence $T b_{\mathrm{II}}=O(D_\vartheta^{-1})\to0$ and $T^2\partial_T b_{\mathrm{II}}\to0$ because $\partial_s\log|b_{\mathrm{II}}|$ is bounded. In the frame of the unit normal and the three unit invariant vectors the brackets are determined by $h_A$ and $b_{\mathrm{II}}$. The Koszul formula gives connection coefficients linear in these brackets. Curvature coefficients are sums of their time derivatives and products, as their spatial derivatives vanish. After multiplication by $T^2$, the terms containing $b_{\mathrm{II}}$ or its derivative disappear at both ends, and the remaining terms are those of the diagonal Kasner metric with exponents \eqref{kasner}. In particular $g_\vartheta$ is nonflat.

The two Kasner triples can also be recovered from the original spacetime along $\gamma$. The endomorphism $h^{-1}\mathsf K/(\tr_h\mathsf K)$ is unchanged under a constant rescaling of the spacetime metric. In $g_*$ its eigenvalues are $\lambda_i'/\sum_l\lambda_l'$, and the denominator is $v_D-3<0$ since $|v_D|\le\sqrt{2}$. They tend to $p_i^\pm$ as $s\to\pm\infty$. For fixed $S>0$, the charts \eqref{eq-transition-chart} preserve the areal slices. Smooth marked convergence on $[-S,S]$ therefore gives convergence of the unordered eigenvalues at the points of $\gamma$ with times $\tau_j\pm S$ to those of the model at $\pm S$. Indeed, $h$ and $\mathsf K$ depend on the metric and its first derivatives, the limiting trace is nonzero there, and the sorted eigenvalues depend continuously on the entries of the endomorphism in an orthonormal frame.

Use the half-width $S_j=\Lambda_{\rm r}^{\,j/2}$ of Lemma~\ref{lem:growing-window} and put
\begin{equation}\label{eq:all-windows}
 \mathcal I_j=[\tau_j-S_j,\tau_j+S_j].
\end{equation}
By \eqref{eq:crossing-rate}, $(S_j+S_{j+1})/\Delta_j\to0$, so the intervals are pairwise disjoint on a tail. Their endpoint spectra converge to the two Kasner triples. Indeed the metric and inverse metric in the model orthonormal frame cost at most $Ce^{C S_j}$ in coordinates; the model trace times its lapse has absolute value at least $3-\sqrt2$. Thus \eqref{eq:growing-window} also controls the normalized second fundamental form there. We give the uniform comparison for the whole family of observers below.

\subsection{Spatial curvature along the marked geodesic}\label{sec:marked-curvature}

The spatial curvature of the original areal slices can be computed before taking the limit. Put $P=\tau+\phi$ and $Y_{\rm curv}=ce^P Q_\theta$. For the induced metric $h$ of any such slice we have
\begin{equation}\label{eq:areal-scalar-curvature}
 -2N^2\operatorname{Scal}(h)=(cP_\theta)^2+Y_{\rm curv}^2 .
\end{equation}
Indeed, with $R$ fixed, the one-forms $\dd x+G\,\dd\theta$ and $\dd y+H\,\dd\theta$ are locally exact. Take their primitives as orbit coordinates, and introduce the arclength coordinate $r_\perp$ by $\dd r_\perp=(N/c)\,\dd\theta$. In these coordinates $h$ has the form $\dd r_\perp^2+(\mathsf A_{\rm orb})_{AB}(r_\perp)\,\dd x^A\dd x^B$, where the matrix of the orbit metric is
\[
 \mathsf A_{\rm orb}=\begin{pmatrix}
  e^\phi&e^\phi Q\\ e^\phi Q&e^\phi Q^2+R^2e^{-\phi}
 \end{pmatrix}.
\]
Writing $\mathsf S=\tfrac12\mathsf A_{\rm orb}^{-1}\partial_{r_\perp} \mathsf A_{\rm orb}$, we have $\tr \mathsf S=0$ because $\det \mathsf A_{\rm orb}=R^2$. The only possibly nonzero Christoffel symbols, up to symmetry in the two lower indices, are $\Gamma^{r_\perp}_{AB}=-(\mathsf A_{\rm orb}\mathsf S)_{AB}$ and $\Gamma^A_{r_\perp B}=\mathsf S^A{}_B$. Their contraction gives
\[
 \Ric(h)_{r_\perp r_\perp}=-\partial_{r_\perp}\tr \mathsf S-\tr(\mathsf S^2),\qquad
 (\mathsf A_{\rm orb}^{-1})^{AB}\Ric(h)_{AB}=-\partial_{r_\perp}\tr \mathsf S-(\tr \mathsf S)^2 .
\]
Hence $\operatorname{Scal}(h)=-\tr(\mathsf S^2)$. At the point of evaluation a constant shear of the orbit coordinates sets $Q=0$ while preserving $\partial_{r_\perp} Q$. There the two diagonal entries of $2\mathsf S$ are $\partial_{r_\perp}\phi$ and $-\partial_{r_\perp}\phi$, and its off-diagonal entries are $\partial_{r_\perp} Q$ and $e^{2P}\partial_{r_\perp} Q$. Taking the trace of the square and using $\partial_{r_\perp}=(c/N)\partial_\theta$ proves \eqref{eq:areal-scalar-curvature}.

For normalization set $\Theta=\partial_\tau\log(NR/c)$, with $\theta$ held fixed. The spatial volume density in the original coordinates is $NR/c$, and the future unit normal is $-N^{-1}\partial_\tau$. Thus \eqref{cauchy-pair} gives $N\tr_h\mathsf K=\Theta$. Differentiating $N=Re^\beta\sqrt D$ and using the equations for $\dot\beta$ and $\dot c/c$ gives
\[
 \Theta=-1-\tfrac14\bigl(z^2+a^2+n^2c^2\sinh^2\rho\bigr)
              +\frac{aD_\rho}{2D}
 \le -\tfrac34-\tfrac14(|a|-1)^2 .
\]
The inequality follows from $D^2-D_\rho^2=\sin^2(n\theta)$. In particular, the normalized spatial scalar curvature $\operatorname{Scal}(h)/(\tr_h\mathsf K)^2$ is defined on every slice of the construction.
For the orbit shape operator calculation and the corresponding general expansion bound see Yangcheng Li \cite[Lemmas~2.1--2.2]{YLG}. In our notation the future expansion is $-\tr_h\mathsf K$ and $\nu_R(\log R)=1/N$, where $\nu_R$ is the future unit normal.

In the following limits all quantities of the original solution are evaluated at $\gamma(\tau_j+s)$. By \eqref{circle} and \eqref{Q},
\[
 P_\theta=-D_\theta/D,\qquad
 Y_{\rm curv}=-a\sin(n\theta)/D,\qquad
 P_\tau-1=-aD_\rho/D .
\]
On every compact interval in $s$, the angle tends uniformly to $\theta_*=\pi/(2n)$, $\rho$ tends to $ks$, and $a$ tends to $k$. In particular, $D$ tends to $D_*(s)=\cosh(ks)$ and is bounded away from zero. Since $c,z\to0$ uniformly there, \eqref{eq:areal-scalar-curvature} gives
\begin{equation}\label{eq:marked-scalar-profile}
 \frac{\operatorname{Scal}(h)}{(\tr_h\mathsf K)^2}
 \longrightarrow
 -\frac{k^2}{2D_*(s)^2\bigl(3-D_*'(s)/(2D_*(s))\bigr)^2}.
\end{equation}
At a zero of $\rho$ one has $P_\theta=0$ exactly. At the decreasing centers the limiting ratio is $-4/9$ since $k^2=8$. It tends to zero at either end of the model since $D_*(s)\to\infty$ and $|D_*'/(2D_*)|\le\sqrt2$. On $|s|\le S_j$, the same comparison of orthonormal coframes as for the endpoint spectra applies to the spatial scalar curvature multiplied by the squared model lapse. It requires two metric derivatives and hence follows from \eqref{eq:growing-window}. Division by the squared normalized trace is uniform. Thus the normalized spatial scalar curvature tends to zero at both endpoints of \eqref{eq:all-windows} on $\gamma$.

The same angular derivative that produces the curvature in \eqref{eq:areal-scalar-curvature} accounts for the change in the orbit field across each transition. Indeed, multiplying \eqref{original-phi} by $R/M$, using $R\partial_R=-\partial_\tau$, $M_\theta=0$ and $\dot M/M=-z^2/2$, gives
\[
 P_{\tau\tau}=c^2P_{\theta\theta}+\tfrac12z^2(P_\tau-1)
                  +(e^P Q_\tau)^2-Y_{\rm curv}^2 .
\]
The pair $(P_\tau,Y_{\rm curv})$ is the analogue of the variables in Li's analysis along timelike curves \cite[Theorem~2.2, eq.~(2.9)]{Li}. In the Gowdy gauge $t=R$, $M=1$, it becomes $(-t\partial_tP,e^P t\partial_\theta Q)$. Here the equation contains the additional twist term $\tfrac12 z^2(P_\tau-1)$, and evaluating it on a moving curve gives a transport term.
Define $V_j(s)=(P_\tau-1)(\tau_j+s,\theta(\tau_j+s))$. For $|s|\le S$ with $S$ fixed the chain rule gives
\begin{align*}
 V_j'(s)+Y_{\rm curv}^2
 &=c^2P_{\theta\theta}+\tfrac12z^2(P_\tau-1)
            +(e^PQ_\tau)^2+\dot\theta P_{\tau\theta}\\
 &=O_S(c_j^2+z_j^2).
\end{align*}
For the last estimate the logarithmic equations in Lemma~\ref{lem-metric-limit} give $c=O_S(c_j)$ and $z=O_S(z_j)$. The displayed formulas for $P_\theta$ and $P_\tau-1$ bound $P_{\theta\theta}$ and $P_{\tau\theta}$, since $\rho,a$ are bounded and $D$ is bounded below. Differentiation of \eqref{Q} as in Section~\ref{sec:dual} gives
\[
 e^P Q_\tau=-\frac{nc}{D}
       \bigl(\sinh\rho\cosh\rho\cos(n\theta)-\sinh^2\rho\bigr)=O_S(c_j).
\]
Finally \eqref{geo} gives $|\dot\theta|=c|w|=O_S(c_j^2)$. As $Y_{\rm curv}$ tends uniformly to $-k/\cosh(ks)$, integration along the moving observer yields, for every $S>0$,
\[
 \lim_{j\to\infty}\bigl(V_j(S)-V_j(-S)\bigr)
 =-\int_{-S}^{S}\frac{k^2}{\cosh^2(ks)}\,\dd s
 =-2|k|\tanh(|k|S).
\]
For the growing intervals in \eqref{eq:all-windows}, the four terms in $V_j'+Y_{\rm curv}^2$ are bounded by $C(c_j^2+z_j^2)e^{C S_j}$. Indeed $c/c_j$ and $z/z_j$ grow at most exponentially in $S_j$ by their logarithmic equations. The formulas for $D$ and its inverse, for $P_\tau-1$, and for the angular derivatives in the preceding display have the same exponential bound by the proof of Lemma~\ref{lem:growing-window}. The bound on $\dot\theta$ follows from $|w|\le Cc$. The formula $Y_{\rm curv}=-a\sin(n\theta)/D$ likewise differs from $-k/\cosh(ks)$ by at most $C(|a_j-k|+c_j+z_j)e^{C S_j}$. Multiplication by the interval length $2S_j$ preserves convergence to zero by \eqref{eq:crossing-rate}. Hence
\[
 \int_{-S_j}^{S_j}Y_{\rm curv}^2\,\dd s\longrightarrow 2|k|,
 \qquad V_j(S_j)-V_j(-S_j)\longrightarrow -2|k| .
\]

\begin{corollary}\label{cor:window-time}
Fix a closed subarc $J\subset(0,\pi/n)$ and the half-widths $S_j$ in Lemma~\ref{lem:growing-window}. On the observers of Lemma~\ref{lem:observer}, at $s=-S_j$ and $+S_j$,
the generalized Kasner exponents tend respectively to the incoming
and outgoing triples in \eqref{kasner} and the intrinsic scalar curvature divided by
$(\tr_h\mathsf K)^2$ tends to zero. These limits are uniform on $J$
and persist after any uniformly bounded shifts of the endpoints.
For the observer with limiting angle $\alpha_\infty\in J$ write
$T_{\gamma_{\alpha_\infty}}(\tau)$ for its remaining proper time. Put
\[
 N_{\alpha_\infty}(s)=e^{-3s}\sqrt{D_{\alpha_\infty}(s)},\qquad
 T_{\alpha_\infty}(s)=\int_s^\infty N_{\alpha_\infty}(v)\,\dd v,\qquad
 \kappa_+=3-|k|/2 .
\]
For every fixed $D_{\rm off}\ge0$ one has
\[
 \sup_{\alpha_\infty\in J,\ |s|\le S_j+D_{\rm off}}
 \left|\frac{T_{\gamma_{\alpha_\infty}}(\tau_j+s)}
              {L_j T_{\alpha_\infty}(s)}-1\right|
       \le C_{J,D_{\rm off}}e^{-\kappa_+ S_j}.
\]
The intervals with endpoints $\tau_j\pm S_j$ are pairwise disjoint
on a tail, also after uniformly bounded shifts.
\end{corollary}

\begin{proof}
Put $\delta_j=|a_j-k|+c_j+z_j$ and $b_{\rm r}=B_1/2$, with $B_1$ from \eqref{eq:crossing-rate}.
For the observer with limiting angle $\alpha_\infty$ use the chart centered
at $\vartheta=\alpha_\infty$. Equations \eqref{geo} and
\eqref{eq:observer-angle} give
\[
 |\theta-\alpha_\infty|\le C_J c_j^2 e^{C|s|},\qquad
 |w|\le C_J c_j e^{C|s|}.
\]
Its rescaled angular coordinate $(\theta-\alpha_\infty)/c_j$ consequently
tends to zero uniformly throughout each such window. The torus
translations preserve all the slice quantities under consideration.
At these points the model spatial metric and its inverse have norms
at most $C e^{C|s|}$. Passing to a model orthonormal spatial frame
costs at most this factor. In that frame the actual spatial metric
is the identity plus an error of size $C\delta_j e^{C(1+|s|)}$,
so its inverse square root is the identity up to an error of the
same size. The two second fundamental forms are obtained from the
first time derivatives of the spatial metrics by dividing by twice
their respective lapses, with the same sign. These lapses and their
inverses have size at most $C e^{C|s|}$ in the normalized charts.
The model trace has absolute value
$|D_{\alpha_\infty}'/(2D_{\alpha_\infty})-3|/N_{\alpha_\infty}\ge(3-\sqrt2)/N_{\alpha_\infty}$.
Thus dividing by either trace in the normalized shape operator
costs at most another exponential in $|s|$. Applying the
eigenvalue perturbation inequality for symmetric matrices in the
orthonormal frames gives an error $C\delta_j e^{C(1+|s|)}$ for
the sorted spectra. The same estimate for normalized spatial scalar
curvature follows from the spatial metric, its inverse and its first
two spatial derivatives. The model spectra tend to the triples
in \eqref{kasner}. Its normalized scalar curvature is
$-\ell_{\alpha_\infty}^2/[2D_{\alpha_\infty}^2(3-D_{\alpha_\infty}'/(2D_{\alpha_\infty}))^2]$ by
the spatial frame computation in Section~\ref{sec-transition}. On $J$, both coefficients of
$e^{\pm |k|s}$ in $D_{\alpha_\infty}$ are bounded away from zero. These
model limits are therefore uniform and hold after bounded shifts.

Let $f_{j,\alpha_\infty}(s)=
N(\tau_j+s,\theta(\tau_j+s))\sqrt{1-w(\tau_j+s)^2}/L_j$.
The estimates of Lemma~\ref{lem:growing-window} for the logarithms, the observer bounds and
$N/L_j=e^{-s}\mathcal P\sqrt D$ give
$|f_{j,\alpha_\infty}(s)-N_{\alpha_\infty}(s)|\le C_J\delta_j e^{C(1+|s|)}$
for $|s|\le 2S_j$. The estimate also holds for the lapse without
the velocity factor. The model lapse is comparable on $J$ to
$e^{-\kappa_+s}$ for $s\ge0$ and to
$e^{-(3+|k|/2)s}$ for $s\le0$. Hence the model integral beyond
$2S_j$ is $O_J(e^{-2\kappa_+ S_j})$. By \eqref{lapse} the actual
integral beyond that time is bounded by a fixed multiple of the
actual normalized lapse at $2S_j$. It obeys the same tail bound.
Integration from $s$ to $2S_j$ now gives
\[
 \left|T_{\gamma_{\alpha_\infty}}(\tau_j+s)/L_j-T_{\alpha_\infty}(s)\right|
 \le C_{J,D_{\rm off}}
       \bigl(S_j e^{-b_{\rm r}\Lambda_{\rm r}^{\,j}}+e^{-2\kappa_+ S_j}\bigr)
 \qquad (|s|\le S_j+D_{\rm off}) .
\]
On this interval $T_{\alpha_\infty}(s)\ge c_{J,D_{\rm off}}
e^{-\kappa_+S_j}$, proving the relative estimate even at the
positive endpoint. Finally $\Delta_j\ge A\Lambda_{\rm r}^{\,j}$
dominates $S_j+S_{j+1}$ and any bounded displacements.
\end{proof}

\subsection{Limits at intermediate times}
Let $\widehat\tau_i\to\infty$ be arbitrary times on the same geodesic, and set $\tau_0=\widehat\tau_i$, $\vartheta_i=\theta(\widehat\tau_i)$ in \eqref{eq-transition-chart}. Write $d_i=D(\widehat\tau_i,\vartheta_i)$, $E_i=R_i e^{\beta_i}$ and $\rho_i=\rho(\widehat\tau_i)$. The bounded state $(a_i,u_i,v_i,z_i)$ has a convergent subsequence with limit on \eqref{cycle}. Its translates converge to the solution through this limit on every compact $s$-interval by smooth dependence and completeness of the orbits in the cycle. The logarithmic equations give smooth convergence of $\mathcal C,\mathcal Z,\mathcal P$ to positive functions there. Also
$\rho(\widehat\tau_i+s)-\rho_i=\int_0^s a(\widehat\tau_i+s')\,\dd s'$ has a smooth time limit. We may pass to a further subsequence on which $\rho_i$ tends to a finite number, to $+\infty$, or to $-\infty$.

If $\rho_i$ has a finite limit, $D/d_i$ tends smoothly to a positive function of time on compact boxes. Equation \eqref{eq-metric-bs} gives $\partial_s\mathcal B=O(c_i)$ with all derivatives on such boxes. Equation \eqref{eq-metric-bxi} on $s=0$ and $\mathcal B(0,0)=0$ give $\mathcal B\to\ell_0\xi$, where $\ell_0=\lim_i[-a_i\sin(n\vartheta_i)/d_i]$. Equation \eqref{eq-metric-connections} then gives $\mathcal G\to0$, while $\mathcal H$ tends to a function of time alone. The limiting spatial metric in \eqref{eq-normalized-four-metric} is expressed in the fixed coframe $\dd X+\ell_0\xi\,\dd Y,\dd\xi,\dd Y$ with time-dependent coefficients.

If $|\rho_i|\to\infty$, use the elementary identity
\[
 D=\tfrac12 e^\rho(1-\cos(n\theta))
       +\tfrac12e^{-\rho}(1+\cos(n\theta)).
\]
Since $\vartheta_i\to\theta_*$ and the arc avoids the zeros of $\sin(n\theta)$, $d_i/e^{|\rho_i|}$ has a strictly positive limit. Division of the displayed identity by $e^{|\rho_i|}$ gives smooth convergence of $D/d_i$ to a positive function of time. Likewise the expression in parentheses in \eqref{eq-metric-bs}, divided by $e^{2|\rho_i|}$, converges smoothly to a function of time by the exponential formulas for $\sinh$ and $\cosh$. Here $c_i e^{|\rho_i|}=\max(u_i,v_i)/n$ converges and is bounded. Consequently $\partial_s\mathcal B$ has a smooth limit depending only on $s$. On $s=0$, \eqref{eq-metric-bxi} gives $\mathcal B(0,\xi)\to0$ on compact intervals. Integrating \eqref{eq-metric-bs} and \eqref{eq-metric-connections} therefore gives time-dependent limits for all three coefficients. These convergences hold with all derivatives because each spatial derivative of an angular coefficient contributes $c_i$, and all the time derivatives of the exponential ratios are bounded on the prescribed compact interval.

Thus \eqref{eq-normalized-four-metric}, with length scale $E_i\sqrt{d_i}$, always admits a smooth subsequential vacuum limit on compact sets. The finite-radius case has a Bianchi II action for $\ell_0\ne0$ and a Bianchi I action for $\ell_0=0$. The infinite-radius case has a Bianchi I action. At each center the normalized lapse equals one, and the angular velocity in the chart is $w(\widehat\tau_i)\to0$. The horizontal lift and smooth dependence of geodesics therefore give the orthogonal marking in each of these limits.

\subsection{The intervening Bianchi II transition}\label{sec:forward-transition}

Fix the geodesic $\gamma$ with limiting angle $\theta_*=\pi/(2n)$. Write
$m=d+b=4\sqrt2$, so that $db=4$. In addition to the times $\tau_j$
of decreasing passage through $\rho=0$, the same orbit has times of
increasing passage through $\rho=0$. The metric at these times has a
second Bianchi II limit.

\begin{proposition}\label{prop:forward-transition}
For all sufficiently large $j$, there is exactly one zero
$\widehat\tau_j$ of $\rho$ in $(\tau_j,\tau_{j+1})$.
One has $\dot\rho(\widehat\tau_j)>0$, and both
$\widehat\tau_j-\tau_j$ and $\tau_{j+1}-\widehat\tau_j$ tend to infinity.
At the events $\gamma(\widehat\tau_j)$, normalization by the remaining
proper time gives smooth pointed convergence to $C_{\rm f}^{-2}g_{\rm f}$
with the past-directed normal marking, where
\begin{align}
 g_{\rm f}={}&\cosh r\bigl(-e^{-mr/2}\dd r^2+
                 e^{-dr/2}\dd U^2+e^{-br/2}\dd V^2\bigr)
       +\frac{1}{\cosh r}\Bigl(\dd W-\tfrac12(U\dd V-V\dd U)\Bigr)^2,
       \label{eq:forward-canonical}\\
 C_{\rm f}={}&\int_0^\infty e^{-mr/4}\sqrt{\cosh r}\,\dd r .
       \notag
\end{align}
The marked point has $r=U=V=W=0$. The incoming and outgoing
unordered Kasner triples of this nonflat vacuum Bianchi II solution
are respectively $p^+$ and $p^-$ of \eqref{kasner}.
At these events the normalized spatial scalar curvature
$\operatorname{Scal}(h)/(\tr_h\mathsf K)^2$ tends to $-1/4$.
\end{proposition}

Both limiting metrics belong to Taub's vacuum Bianchi II family \cite{Taub}. To check their normalizations, reverse the signature in \cite[Appendix~B, eqs.~(B.1)--(B.2)]{BCGJ}. For $g_*$ use $(A,B)=(1,2)$, Taub time $-s$ and $(x^1,x^2,x^3)=(X/|k|,Y,-\xi)$, then multiply the metric by $|k|$. For $g_{\rm f}$ use $(A,B)=(d/4,b/4)$, Taub time $-r$ and $(x^1,x^2,x^3)=(W-UV/2,U,-V)$.

\begin{proof}
Proposition~\ref{prop:sharp-return} gives the ordering, the two gaps and the two parity limits on the open $z$-connection. In particular every limit at an increasing zero satisfies $u=v=0$, $d<a<b$, and $z^2+a^2+4=ma$. We now show that even when the parity limits are different the four-dimensional metric has a single marked limit.

Take an arbitrary subsequence of increasing zeros and extract a further
one with limiting state $(a_0,0,0,z_0)$, where $a_0\in[d,b]$ and
$z_0\ge0$. Write $s=\tau-\widehat\tau_j$ along this sequence and
$E_j=e^{-\widehat\tau_j}e^{\beta(\widehat\tau_j)}$. With center
$\vartheta_j=\theta(\widehat\tau_j)$, one has $d_0=1$ in the metric
chart \eqref{eq-transition-chart}. Let $a(s),z(s)$ denote the
solution through $(a_0,0,0,z_0)$ on the closed arc. Then
\[
 a_s=\tfrac12 z^2a,\qquad z^2+a^2+4=ma,\qquad
 r(s)=\int_0^s a(t)\,\dd t .
\]
Here $d\le a\le b$, including at either constant endpoint solution,
so $r$ is a smooth increasing coordinate with range $\R$.
In the limit $\rho=r$, $D=\cosh r$ since $\vartheta_j\to\theta_*$,
and
\[
 \mathcal C=e^{-s}a/a_0,\qquad
 \mathcal P=e^s(a/a_0)e^{-mr/4}.
\]
These identities follow from
$(\log\mathcal C)_s=-1+z^2/2$ and
$(\log\mathcal P)_s=(z^2-a^2)/4=1+z^2/2-ma/4$.
On each compact time interval $\rho$ stays bounded; hence
\eqref{eq-metric-bxi}--\eqref{eq-metric-connections} give
$\mathcal B=-a_0\xi$, $\mathcal G=0$ in the limit.
Write $H_{\rm f}(s)$ for the limit of $\mathcal H$.
When $z_0=0$ it vanishes. When $z_0>0$ the same equations give
\[
 (H_{\rm f})_s=-\frac{a_0 z^2}{a z_0},\qquad
 H_{\rm f}=\frac{2}{z_0}\left(\frac{a_0}{a}-1\right).
\]
The convergence of all metric coefficients with their derivatives on
compact boxes follows from the finite-radius estimates of the preceding subsection, or by integration of
\eqref{eq-metric-connections} with the displayed smooth limits.
The resulting $E_j^{-2}g$ limit in the chart is
\begin{align*}
 \cosh r\Bigl(-a_0^{-2}e^{-mr/2}\dd r^2
  + e^{2s-mr/2}\dd\xi^2+e^{-2s}(\dd Y+H_{\rm f}\dd\xi)^2\Bigr)
  +(\cosh r)^{-1}(\dd X-a_0\xi\dd Y)^2 .
\end{align*}

We diagonalize the transverse two-dimensional quadratic form by a
constant change of coordinates. Denote its matrix in the order $(\xi,Y)$
by $M(r)$, omitting the factor $\cosh r$. It has $M(0)=I$,
$\det M(r)=e^{-mr/2}$, and
\[
 B=M'(0)=
 \begin{pmatrix}
 2/a_0-m/2 & -z_0/a_0\\
 -z_0/a_0 & -2/a_0
 \end{pmatrix},
\]
where the prime denotes $\partial_r$. Its trace is $-m/2$ and its
determinant is one by the arc identity. In fact $M(r)=\exp(rB)$.
To see this, $q=M_{22}=e^{-2s}$ satisfies $q'=-2q/a$ and
$q''=(4+z^2)q/a^2$, hence
$q''+(m/2)q'+q=0$. When $z_0>0$,
$M_{12}=H_{\rm f}q=(-a_0q'-2q)/z_0$ satisfies the same equation;
when $z_0=0$ it vanishes identically. The corresponding two entries
of $\exp(rB)$ solve that equation by the Cayley--Hamilton identity for $2\times2$ matrices \cite{Cayley}, with the same
initial values and initial derivatives. The determinants agree and
$q>0$, so the remaining entries agree as well.
The eigenvalues of the symmetric matrix $B$ are $-d/2$ and $-b/2$.
The diagonalization and change of central coordinate below have counterparts in the Taub comparison of \cite[\S4.5]{YKLi}.
Choose a rotation that takes $a_0(\xi,Y)$ to coordinates $(U,V)$
diagonalizing this form in the indicated order, and put
$W=a_0X-a_0^2\xi Y/2$. The identity
\[
 a_0(\dd X-a_0\xi\dd Y)=\dd W-\tfrac12(U\dd V-V\dd U)
\]
uses preservation of the oriented area form under that rotation.
The limit therefore equals $a_0^{-2}g_{\rm f}$ in these coordinates.
At the origin the vanishing orbit momenta and $w\to0$ give the unit
normal marking. Smooth convergence and the vacuum equations for the
original spacetime give $\Ric(g_{\rm f})=0$. The last spatial one-form
in \eqref{eq:forward-canonical} has exterior derivative
$-\dd U\wedge\dd V$, giving the Heisenberg action.

One can also check the vacuum equations directly in the diagonal invariant frame of \eqref{eq:forward-canonical}. Its scale factors $A_i$ in the order $(W,U,V)$ satisfy $\prod_i A_i=N_{\rm f}=e^{-mr/4}\sqrt{\cosh r}$. With $\lambda_i=\log A_i$ and $v_{\rm f}=\tfrac12\tanh r$, their derivatives are $(-v_{\rm f},v_{\rm f}-d/4,v_{\rm f}-b/4)$. The spatial bracket coefficient multiplied by $N_{\rm f}$ has absolute value $1/\cosh r$. The Heisenberg Ricci components multiplied by $N_{\rm f}^2$ are therefore $(1,-1,-1)/(2\cosh^2 r)$. As $\partial_r v_{\rm f}=1/(2\cosh^2r)$, the three spatial vacuum equations $N_{\rm f}^2\Ric^{(3)}_{ii}+\lambda_i''=0$ hold in this frame. Here the first derivative terms cancel because $(\log N_{\rm f})'=\sum_i\lambda_i'$. The Hamiltonian equation follows from $\sum_{i<l}\lambda_i'\lambda_l'=db/16-v_{\rm f}^2=1/(4\cosh^2 r)$, and the mixed components vanish by the spatial sign symmetries.

Let $\widehat T_j$ be the remaining proper time of $\gamma$ at the
increasing zero. By \eqref{lapse} the integrand of
$\widehat T_j/E_j$, expressed in $s\ge0$, is bounded by $Ce^{-s/2}$.
Its compact-interval limit is $(a/a_0)e^{-mr/4}\sqrt{\cosh r}$.
Since $\dd r=a\,\dd s$, dominated convergence gives
$\widehat T_j/E_j\to C_{\rm f}/a_0$ on this subsequence. The integral
$C_{\rm f}$ is positive and finite since $m/4>1/2$. Thus proper-time
normalization removes the dependence on $a_0$. Every subsequence has
a further subsequence with the same marked limit. Explicitly, on any
fixed compact box of the canonical coordinates, to any fixed derivative
order and positive tolerance, centered embeddings realizing that tolerance
exist for every sufficiently large $j$. A subsequence violating this
would contradict the convergence just proved on a further subsequence.
A diagonal choice over increasing boxes and orders gives the full pointed
smooth convergence. The embeddings preserve the time slices because
the only time change used here is $s\mapsto r(s)$.

For the incoming and outgoing exponents order the directions as
$(W,U,V)$. Logarithmic scale-factor derivatives divided by their sum
give respectively
\[
 \frac{(-1/2,\ 1/2+d/4,\ 1/2+b/4)}{m/4+1/2},
 \qquad
 \frac{(1/2,\ d/4-1/2,\ b/4-1/2)}{m/4-1/2}.
\]
Indeed $\partial_r\log\cosh r$ tends to $-1$ at the incoming end
and to $1$ at the outgoing end. The curvature one-form has the incoming
negative exponent in the first slot. Substitution shows that the
second triple is its image under \eqref{bkl-law}. Using
$d=2(\sqrt2-1)$ and $b=2(\sqrt2+1)$, their unordered spectra agree
with $p^+$ and $p^-$ respectively. The bracket multiplied by the lapse
in $r$ is $1/\cosh r$ in absolute value and tends to zero at both
ends. The proper-time and orthonormal-curvature calculation following
\eqref{kasner} thus applies with lapse $e^{-mr/4}\sqrt{\cosh r}$:
the two Kasner limits have nonzero curvature, so $g_{\rm f}$ is
nonflat. Finally at an increasing zero, $P_\theta=0$,
$Y_{\rm curv}=-a\sin(n\theta)$, and $D_\rho/D=-\cos(n\theta)$.
Equations \eqref{eq:areal-scalar-curvature} and the formula for
$\Theta$ give along the extracted subsequence
\[
 \frac{\operatorname{Scal}(h)}{(\tr_h\mathsf K)^2}
 \longrightarrow
 -\frac{a_0^2}{2(1+(z_0^2+a_0^2)/4)^2}
 =-\frac{8}{m^2}=-\frac14 .
\]
This value is independent of the extracted limit and hence holds on
the whole sequence.
\end{proof}

At each zero $D=1$, so \eqref{lapse} also
gives exponential separation of the lapse scales for consecutive zeros.
The ratio of remaining proper time to that lapse stays bounded above
and away from zero on both families by \eqref{eq-remaining-time}
and the subsequence formula $C_{\rm f}/a_0$ with $d\le a_0\le b$.
Consequently, the ratio of remaining proper times at consecutive
zeros in the combined sequence tends to zero.

The gap formula \eqref{eq:half-circuit-times} also gives a count in the proper time of $\gamma$. Fix a late event on $\gamma$ with remaining proper time $T_{\rm ref}>0$. For $0<T<T_{\rm ref}$, let $\mathcal N_\gamma(T)$ count the centers of the two sequences in Theorem~\ref{thm} whose remaining proper time is in $[T,T_{\rm ref}]$. Then
\begin{equation}\label{eq:proper-count}
 \mathcal N_\gamma(T)=\frac{2}{\log(3+2\sqrt2)}\log\log(T_{\rm ref}/T)+O(1)
 \qquad(T\downarrow0).
\end{equation}
Indeed, summing \eqref{eq:half-circuit-times} gives $\tau_j=(2D_{\rm t}/(\lambda-1))\lambda^j+O(j+1)$. For the decreasing centers, \eqref{eq-remaining-time} compares $T_j$ with $L_j=e^{-\tau_j+\beta(\tau_j)}$. Boundedness of the polynomial state and $4\dot\beta=z^2-a^2-(u-v)^2/4$ give $|\beta(\tau_j)|\le C(1+\tau_j)$. The lapse bound \eqref{lapse} at the fixed reference angle also gives $L_j\le C'e^{-\tau_j/2}$. Thus $\log(T_{\rm ref}/T_j)$ lies between positive constant multiples of $\tau_j$ for large $j$. Taking another logarithm yields $j\log\lambda+O(1)$. Between consecutive decreasing centers there is exactly one of the selected increasing centers, and proper time is strictly monotone. Bracketing $T$ by $T_j,T_{j+1}$ proves \eqref{eq:proper-count}. This count concerns the two specified families of Bianchi II centers on $\gamma$.
Compare the frequency of departures from Kasner-like geometry for constant-mean-curvature flows in \cite[Theorem~1.7]{Lott} and the statistical counts for radial data in \cite[Theorem~1 and Corollary~12]{YKLi}. Here the specified two-cycle fixes both the coefficient and the bounded remainder estimate in \eqref{eq:proper-count}.

\begin{corollary}\label{cor:gap-kasner}
Let $t_i\to\infty$ be logarithmic times on $\gamma$ whose distances
from the union of both families of zeros tend to infinity. Then
$|\rho(t_i)|\to\infty$. On a subsequence on which $\rho(t_i)$ has
fixed sign, all the smooth subsequential metric limits furnished by
the intermediate-time charts are Kasner. Their unordered exponents
are $p^-$ for positive sign and $p^+$ for negative sign.
\end{corollary}

\begin{proof}
In a $k$ passage, $|\dot\rho|$ is bounded below, and the passage
contains the decreasing zero. Between the $d$ entry and the $b$ exit
the same conclusion holds with the increasing zero. In either case
bounded $|\rho(t_i)|$ would bound the time distance to the corresponding
zero. On each of the remaining finite flights $|\rho|$ tends uniformly
to infinity by the proof of Proposition~\ref{prop:forward-transition}.
This proves the first assertion. The infinite-radius charts above give,
after extraction, a vacuum Bianchi I limit with lapse depending only
on time, zero shift and a positive spatial matrix $h$ depending only
on time. For increasing proper time $t$ put
$L=\frac12h^{-1}\partial_t h$. In these coordinates the only possible
nonzero Christoffel symbols are $\Gamma^0_{AB}=(hL)_{AB}$ and
$\Gamma^A_{0B}=L^A{}_B$, up to lower-index symmetry. Direct contraction
gives $h^{-1}\Ric_{\rm spatial}=\partial_t L+(\tr L)L$ and the
vacuum Hamiltonian constraint gives $(\tr L)^2=\tr(L^2)$.
The trace is nonzero by the bound for $\Theta$ above, evaluated on each
fixed time slice in the limit. Therefore $L/\tr L$ is constant and
self-adjoint relative to the initial $h$. Simultaneous integration of
$\partial_t(\tr L)=-(\tr L)^2$ and $\partial_t h=2hL$ in an initial
orthonormal eigenbasis gives a Kasner metric, with its unordered
exponents constant throughout the limit.

We evaluate those exponents at an end of the limiting polynomial
trajectory. In the original metric use on a time slice the orthonormal
coframe, in order,
\[
 D^{-1/2}\bigl(\dd x+G\dd\theta+Q(\dd y+H\dd\theta)\bigr),\qquad
 (N/c)\dd\theta,\qquad R\sqrt D(\dd y+H\dd\theta).
\]
Set $h_0=aD_\rho/(2D)$ and $j_0=nc\sinh\rho\,D_\rho/D$. Differentiating
this coframe at fixed spatial coordinates and taking the symmetric part
gives the matrix of $N h^{-1}\mathsf K$ in the associated orthonormal
frame:
\[
 \begin{pmatrix}
 -h_0&0& j_0/2\\
 0&\dot\beta-z^2/2+h_0&-z/2\\
 j_0/2&-z/2&-1+h_0
 \end{pmatrix}.
\]
Indeed $\dot G+Q\dot H=0$, $\dot Q/(RD)=j_0$ by \eqref{Q}, and
$R\sqrt D\,c\dot H/N=-z$ by \eqref{aux}. Divide by its trace to get
the generalized Kasner exponents. For each fixed translated time $s$
the polynomial variables converge to an orbit on the closed cycle.
Since $|\rho(t_i)|\to\infty$ and $\rho(t_i+s)-\rho(t_i)$ stays bounded,
$D_\rho/D\to\epsilon=\operatorname{sgn}\rho(t_i)$ on compact $s$
intervals. The displayed matrix therefore gives the limit exponents
at each such $s$. Now tend along the limiting orbit to an equilibrium
$\mathsf e(\chi)$, $\chi\in\{d,b,k\}$; if it is constant simply use
its value. Then $z,u,v\to0$, $nc\sinh\rho=(u-v)/2\to0$ in the
limiting coefficients, and $\dot\beta\to-\chi^2/4$. The constant
unordered exponents are the three numbers
\[
 \frac{(-h,\ -\chi^2/4+h,\ -1+h)}{-1-\chi^2/4+h},
 \qquad h=\epsilon\chi/2 .
\]
For $\chi=k$ these give the respective triples in \eqref{kasner}.
For $\chi=d,b$ they give the outgoing triple of
Proposition~\ref{prop:forward-transition} when $\epsilon=1$ and
its incoming triple when $\epsilon=-1$; replacing $d$ by $b=4/d$
interchanges the last two entries. This proves the assertion for
every extracted limit. Conversely, times at a bounded distance from
a zero have, after extraction, a time translate and constant rescaling of the appropriate Bianchi II
limit by the two crossing results. Thus this classification also
covers arbitrary late time sequences after passage to subsequences.
\end{proof}

\subsection{Quantitative estimates at increasing crossings}
\label{sec:forward-windows}

Write $H_j=\Lambda_{\rm r}^{\,j}$ and $S_j=H_j^{1/2}$ as in
Lemmas~\ref{lem:crossing-rate} and \ref{lem:growing-window}. The
initial polynomial state of the increasing transition may vary along
the closed $z$-arc. Its distance to the arc admits the same type of
estimate as the distance to the equilibrium at a decreasing crossing.

\begin{lemma}\label{lem:forward-arc-rate}
Let $\widehat x_j=(\widehat a_j,n\widehat c_j,n\widehat c_j,\widehat z_j)$
be the polynomial state at $\widehat\tau_j$. Write
$\mathcal A=\{(A,0,0,Z):d\le A\le b,\ Z\ge0,\ A^2+Z^2+4=mA\}$,
where $m=d+b$. There are points $y_j=(A_j,0,0,Z_j)\in\mathcal A$
and constants $C,\beta_1,\beta_2>0$ such that
\begin{align}
 |\widehat x_j-y_j|&\le C e^{-\beta_1 H_j},
 \label{eq:forward-arc-rate}\\
 \min(\widehat\tau_j-\tau_j,\ \tau_{j+1}-\widehat\tau_j)
 &\ge \beta_2 H_j \label{eq:alternating-rate}
\end{align}
for all sufficiently large $j$.
\end{lemma}

\begin{proof}
By \eqref{light} and \eqref{eq:crossing-rate},
$\widehat c_j\le Cc(\tau_j)\le C e^{-B_1 H_j}$.
There are three possible locations of the zero, namely the $d$ passage,
the $z$-excursion, and the $b$ passage. On either passage at
$\chi=d,b$, with incoming index $i=3j+1,3j+2$ respectively, the
inverse expansion and drift estimates in the proof of
Proposition~\ref{prop:positive-cycle} give
$|\zeta_\chi(t)|\le C r_i$ throughout. On $u=v=0$ the same chart
has the exact value $\sigma_\chi(\kappa_z(a,z)-\chi)$ by
\eqref{eq:stable-center}. Its first derivatives are bounded on the
closed box. Here and below the boxes are chosen within the domains
of the corresponding analytic charts. At the zero it follows that
$|\kappa_z(\widehat a_j,\widehat z_j)-\chi|\le C(r_i+\widehat c_j)$.
The defining identity for $\kappa_z$ then gives
\[
 \big|\widehat a_j^2+\widehat z_j^2+4-m\widehat a_j\big|
       \le C(r_i+\widehat c_j).
\]
On the middle excursion the $d$ exit differs from its reference
section point by $O(r_{3j+1})$, by the same center bound and the
outgoing transverse estimate. The excursion times are uniformly
bounded. Comparing the two flows at equal elapsed times, continuing
the reference orbit on $\mathcal A$ up to the larger time, gives
the same bound $O(r_{3j+1})$ for the displayed defect.
The return estimate gives $r_i\le C e^{-B(9/8)^i}$.

In the $(a,z)$-plane the arc is the upper semicircle of radius $2$
centered at $(m/2,0)$. Radially project $(\widehat a_j,\widehat z_j)$
from this center onto the circle. The projection stays on the upper
semicircle and its displacement is
\[
 \frac{\big|\widehat a_j^2+\widehat z_j^2+4-m\widehat a_j\big|}
 {2+\sqrt{(\widehat a_j-m/2)^2+\widehat z_j^2}} .
\]
For large $j$ the square root tends to $2$. These estimates prove
\eqref{eq:forward-arc-rate} uniformly up to the two endpoints.
The arc is at positive distance from $\mathsf e(k)$. On the compact
ball containing the positive orbit and the cycle let $L>0$ bound
the derivative of the vector field. Gronwall's inequality from
$\tau_j$ forward, or from $\tau_{j+1}$ backward, bounds the distance
to $\mathsf e(k)$ by $C e^{-B_1 H_j+L|\tau-\tau_j|}$ or by
$C e^{-B_1 H_{j+1}+L|\tau-\tau_{j+1}|}$, respectively. At
$\tau=\widehat\tau_j$ that distance has a positive lower bound,
which proves \eqref{eq:alternating-rate}.
\end{proof}

\begin{proposition}\label{prop:forward-window-rate}
Let $E_j=e^{-\widehat\tau_j}e^{\beta(\widehat\tau_j)}$ and let
$\widehat T_j$ be the remaining proper time of the reference geodesic
at $\widehat\tau_j$. For some $\beta_3>0$,
\begin{equation}\label{eq:forward-length-rate}
 \left|\frac{\widehat T_j}{E_j}-\frac{C_{\rm f}}{A_j}\right|
       \le C e^{-\beta_3 H_j}.
\end{equation}
For each $M>0$ and compact spatial coordinate box $K$ containing
the origin, there are slice-preserving embeddings $\Xi_j$ of
$[-M S_j,M S_j]_r\times K$ centered at the reference events.
For every fixed derivative order $q$ there are constants $C_{q,M,K}$
and $\beta_4>0$, with $\beta_4$ independent of $q,M,K$, such that
\begin{equation}\label{eq:forward-window-metric}
 \big\|\widehat T_j^{-2}\Xi_j^*g-C_{\rm f}^{-2}g_{\rm f}
       \big\|_{C^q([-M S_j,M S_j]_r\times K)}
       \le C_{q,M,K}e^{-\beta_4 H_j}
\end{equation}
on a tail. The same estimate in components holds for each fixed
covariant derivative of the fully covariant curvature tensors.
The marked unit tangents at the origins converge at this rate.

On any compact angle arc $J\subset(0,\pi/n)$, the observers of
Lemma~\ref{lem:observer} have, at $\widehat\tau_j-S_j$ and
$\widehat\tau_j+S_j$, sorted exponents converging uniformly to the
sorted triples $p^+$ and $p^-$ respectively. The error at each end
and the absolute normalized spatial scalar curvature there are
$O_J(e^{-2d S_j}+e^{-\beta_4 H_j})$. These estimates persist under
uniformly bounded endpoint shifts with adjusted prefactors. The
windows of radius $M S_j$ in logarithmic areal time about \emph{both}
crossings of circuit $j$ are pairwise disjoint on a tail.
\end{proposition}

\begin{proof}
Starting from $y_j$, write $(A(s),0,0,Z(s))$ for the entire solution
on $\mathcal A$, and put $r_j(s)=\int_0^s A(v)\,\dd v$. In particular
$d\le r_j'\le b$. For an angle $\vartheta$ let
$D_\vartheta^{\rm f}(r)=\cosh r-\cos(n\vartheta)\sinh r$. Define
the comparison metric $h_{j,\vartheta}$ in the $(s,\xi,X,Y)$ chart
by \eqref{eq-normalized-four-metric} with $d_0=1$, $D=D_\vartheta^{\rm f}(r_j)$,
\[
 \mathcal C_*=e^{-s}A(s)/A_j,\qquad
 \mathcal P_*=e^s(A(s)/A_j)e^{-mr_j/4},\qquad
 \mathcal B_*=-A_j\sin(n\vartheta)\xi,\qquad \mathcal G_*=0 .
\]
For its remaining coefficient integrate
$\partial_s\mathcal H_*=-Z_j e^{-s}\mathcal Z_*^2/\mathcal C_*$
from zero, where $\log\mathcal Z_*(0)=0$ and
$\partial_s\log\mathcal Z_*=1+(Z(s)^2-A(s)^2)/4$.
These formulas include the constant endpoint orbits.

Fix a compact spatial box $K'$ in these coordinates and a compact
angle arc $J$ with $\theta_*$ adjoined or enclosed in a larger such arc.
Uniformly in $\vartheta\in J$ and in $y_j\in\mathcal A$, the
coordinate components at time $s$ satisfy
\begin{equation}\label{eq:forward-chart-rate}
 \left|\partial_{s,\xi,X,Y}^{\alpha}\partial_\vartheta^l
       \left(E_j^{-2}\Psi_{\widehat\tau_j,\vartheta}^*g
                     -h_{j,\vartheta}\right)\right|
 \le C e^{-\beta_1 H_j+C(1+|s|)}
\end{equation}
whenever $\widehat\tau_j+s$ is in the constructed tail. The constant
$C$ can depend on $|\alpha|,l,K',J$. Indeed the two polynomial
trajectories stay in a common compact ball. Gronwall gives their
difference $O(e^{-\beta_1 H_j+C|s|})$ in either time direction.
Time derivatives of each fixed order are polynomials of the states.
Integrate the polynomial equations for $\rho,\log\mathcal C,
\log\mathcal P,\log\mathcal Z$ from their common zero initial
values. These quantities are $O(1+|s|)$ for both solutions, and
their differences satisfy the same exponential estimate. Exponentiation,
inversion and the angular formulas for $D$ and $D^{-1}$ cost at
most $C e^{C|s|}$ per fixed order. The physical angular arguments
are $\vartheta+\widehat c_j\xi$. In \eqref{eq-metric-bs} the factor
$\widehat c_j$ bounds all the errors in $\partial_s\mathcal B$ by
the right side of \eqref{eq:forward-chart-rate}; the initial values
are compared using \eqref{eq-metric-bxi}. The first equation in
\eqref{eq-metric-connections} uses the initial factor $\widehat z_j$,
whose difference from $Z_j$ is covered by \eqref{eq:forward-arc-rate}.
The second equation contains $\partial_s\mathcal B$.
Integration gives \eqref{eq:forward-chart-rate}, also for the stated
mixed derivatives. The comparison uses no inverse power of $Z_j$.

For the reference observer, \eqref{geo} and \eqref{eq:observer-angle}
bound $|w|$ by $C\widehat c_j e^{C|s|}$ and $|\theta-\theta_*|$
by $C\widehat c_j^2 e^{C|s|}$. Its remaining-time integrand in units
$E_j$ is $e^{-s}\mathcal P\sqrt D\sqrt{1-w^2}$. The coefficient
estimates show that, for $s\ge0$, this integrand differs by at most
$C e^{-\beta_1 H_j+C(1+s)}$ from
\[
 f_*(s)=\frac{A(s)}{A_j}e^{-m r_j(s)/4}\sqrt{\cosh r_j(s)} .
\]
Choose $\epsilon>0$ so small that integration up to
$s=\epsilon H_j$ has error $O(e^{-\beta_1 H_j/2})$.
Beyond this cutoff the actual integral is $O(e^{-\epsilon H_j/2})$
by \eqref{lapse} based at $\widehat\tau_j$, where $N=E_j$.
The model tail is $O(e^{-(m/4-1/2)d\epsilon H_j})$.
Changing variables $\dd r=A(s)\dd s$ in its full integral yields
$C_{\rm f}/A_j$, proving \eqref{eq:forward-length-rate}.

Use $r=r_j(s)$ and the constant spatial change in the proof of
Proposition~\ref{prop:forward-transition}, with $(a_0,z_0)=(A_j,Z_j)$.
It takes $h_{j,\theta_*}$ to $A_j^{-2}g_{\rm f}$. The spatial
changes and their inverses have uniformly bounded derivatives on
bounded spatial boxes because $d\le A_j\le b$ and the diagonalizing
matrices are rotations. The inverse time change has $|s|\le |r|/d$
and uniformly bounded derivatives of each positive order by the
polynomial equations and $A\ge d$. Compose its inverse coordinate
map with $\Psi_{\widehat\tau_j,\theta(\widehat\tau_j)}$, translated
to the marked fiber origin, to define $\Xi_j$. The angle at this
center differs from $\theta_*$ by $O(\widehat c_j^2)$. The angular
derivatives of $h_{j,\vartheta}$ cost at most $C e^{C|s|}$, so
\eqref{eq:forward-chart-rate} applies with $h_{j,\theta_*}$ as
comparison. Equation \eqref{eq:alternating-rate} includes the
backward windows in the domain, and injectivity follows from the
spatial widths in \eqref{eq-transition-chart}. In these coordinates
the model metric, its inverse and all their fixed-order derivatives
are bounded by $C e^{C|r|}$ on the spatial box. Thus the inverse
metric of the perturbed family and the formula for covariant curvature
derivatives cost at most further factors of that size on the window.
Multiplying by $(E_j/\widehat T_j)^2$ and using
\eqref{eq:forward-length-rate} proves \eqref{eq:forward-window-metric}
and its curvature estimate, for instance with
$\beta_4=\min(\beta_1,\beta_3)/3$, since $S_j=o(H_j)$.
At the origin the horizontal marking has $\dd\xi/\dd s=w$ and zero
fiber velocities in the chart by horizontality and
$\mathcal B=\mathcal G=\mathcal H=0$ there; normalization uses
\eqref{eq:forward-length-rate}.

For the endpoint assertions use \eqref{eq:forward-chart-rate} with
$\vartheta$ equal to the observer's limiting angle. By
\eqref{eq:observer-angle} its rescaled angular coordinate is
$O_J(\widehat c_j e^{C|s|})$; fiber translations preserve all slice
quantities. The same transverse spatial change as above, with
$W=A_j X-A_j^2\sin(n\vartheta)\xi Y/2$, puts the comparison
metric, multiplied by $A_j^2$, in the form \eqref{eq:forward-canonical}
with $\cosh r$ replaced by $D_\vartheta^{\rm f}$ and bracket
coefficient $\sin(n\vartheta)$ in the central one-form.
In particular its logarithmic scale-factor derivatives are
$(-v,v-d/4,v-b/4)$ with
$v=\tfrac12\tanh(r-\eta)$ and
$\eta=\operatorname{arctanh}(\cos(n\vartheta))$.
Their sum $v-m/4$ stays bounded away from zero. The squared spatial
bracket multiplied by the squared lapse is
$\operatorname{sech}^2(r-\eta)$, so normalized scalar curvature
is $-\operatorname{sech}^2(r-\eta)/(2(v-m/4)^2)$.
On $J$, $\eta$ is bounded. The trace bound and the exponential
bounds for the frame and lapse allow division by the actual trace
and comparison of sorted eigenvalues as in
Corollary~\ref{cor:window-time}, with error $O_J(e^{-\beta_4 H_j})$.
At $s=\pm S_j+O(1)$ one has $|r_j(s)|\ge d S_j-O(1)$ with the
corresponding sign. The endpoint rates follow from the exponential
limits of $\tanh$ and $\operatorname{sech}^2$. Finally
\eqref{eq:alternating-rate} dominates $M(S_j+S_{j+1})$, proving
disjointness on the full alternating tail.
\end{proof}

The decreasing family also satisfies the metric and curvature estimates
in remaining-proper-time units. Indeed, for some $\beta_6>0$ one has
$|T_j/L_j-C_*|\le C e^{-\beta_6 H_j}$. The Gronwall and logarithmic
estimates in the proof of Lemma~\ref{lem:growing-window} give an
absolute error $C e^{-B_1 H_j+C(1+s)}$ between the normalized
proper-time integrand and $e^{-3s}\sqrt{\cosh(ks)}$ up to
$s=\epsilon H_j$. For sufficiently small fixed $\epsilon>0$ the
integrated error is $O(e^{-B_1H_j/2})$. Beyond the cutoff the actual
normalized integral is $O(e^{-\epsilon H_j/2})$ by \eqref{lapse},
and the model tail is $O(e^{-(3-|k|/2)\epsilon H_j})$.
On $|s|\le M S_j$ the model components and their fixed-order
derivatives grow at most as $Ce^{C M S_j}$. Centering at the actual
observer angle changes them by $O(c_j^2 e^{C M S_j})$.
Multiplication by $(L_j/T_j)^2$ in \eqref{eq:growing-window}
therefore gives the same type of estimate with limit $C_*^{-2}g_*$,
including all fixed covariant derivatives of curvature.

\subsection{The spatial-curvature contribution at both passages}
\label{sec:both-curvature-impulses}

On the increasing passage the normalized twist $z$ can have a nonzero
limit, so the twist term in the equation for $P_{\tau\tau}$ must be
retained. A normalization of the orbit velocity cancels this term
exactly. In the resulting radial coordinate the spatial-curvature
contribution has the same profile in both directions of passage.

Use the finite sections from Proposition~\ref{prop:forward-transition}.
Let $I_j^-$ be the entire local passage from entry to exit at
$\mathsf e(k)$, and let $I_j^+$ run from entry at $\mathsf e(d)$ to
exit at $\mathsf e(b)$, including the connecting flight. Write
$[T_-,T_+]$ for any of these intervals on a sufficiently late circuit.
There is a constant $a_*>0$ such that on each interval
$\epsilon_{\rm p}=\operatorname{sgn}a$ is constant and $|a|\ge a_*$.
In fact, $a<k/2$ in the chosen $k$ neighborhood, and the positive
lower bound on the other interval follows from the two node
neighborhoods and the compact part of the $z$-arc between their
sections. The intervals in their combined order are disjoint, and
\begin{equation}\label{eq:two-passage-radial-ends}
 \epsilon_{\rm p}\rho(T_-)\longrightarrow-\infty,\qquad
 \epsilon_{\rm p}\rho(T_+)\longrightarrow+\infty .
\end{equation}
At the $k$ entry $u$ is fixed and $v\to0$, and at its exit $v$ is
fixed and $u\to0$. At the $d$ entry the section points approach the
incoming $v$-arc, and at the $b$ exit they approach the outgoing
$u$-arc. The two limits follow from $2\rho=\log(u/v)$.

Let $\mathcal Z_n=\{\theta\in\R/(2\pi\mathbb Z):\sin(n\theta)=0\}$.
Fix a compact subarc $J$ of its complement. Consider any causal curve
which reaches all sufficiently large $\tau$ and whose limiting quotient
angle is $\alpha\in J$. Quotient angles are taken in a lift near $J$
on a late tail. With $\tau$ as parameter, a dot on $\theta$ denotes
the almost-everywhere derivative along the curve. All fields below are
evaluated at $(\tau,\theta(\tau))$, and subscripts on fields denote
coordinate partial derivatives. Set
\[
 \eta(\theta)=\operatorname{arctanh}(\cos(n\theta)),\qquad
 r=\epsilon_{\rm p}(\rho-\eta(\alpha)),\qquad
 V=P_\tau-1,\qquad Y=Y_{\rm curv}=ce^P Q_\theta .
\]
Thus $\dd r=|a|\,\dd\tau$ increases toward the past on both passages.
Write $r_\pm=r(T_\pm)$ and define the signed velocity and two
nonnegative curvature densities on $[r_-,r_+]$ by
\[
 W=\frac{V}{|a|},\qquad
 F=\frac{Y^2}{a^2},\qquad
 \mathcal S=-\frac{2N^2\operatorname{Scal}(h)}{a^2}.
\]
By \eqref{circle} and \eqref{Q}, $V=-aD_\rho/D$ and
$Y=-a\sin(n\theta)/D$. Hence $a^2=V^2+Y^2$ and $F=1-W^2$.
In particular the normalization can also be read from the original
orbit fields in the fixed torus marking.
In the reduced Gowdy system of \cite[eq.~(1.19) and Fig.~2]{Li} the corresponding squared radius is conserved. Here $a^2$ can vary even in the limiting passage, which explains the normalization by $|a|$.

\begin{proposition}\label{prop:both-curvature-impulses}
On each such passage, almost everywhere along the curve,
\begin{equation}\label{eq:two-passage-forcing}
 \frac{\dd W}{\dd r}=-F+\mathcal E,\qquad
 \mathcal E=-\frac{n\dot\theta}{a\sin(n\theta)}F,\qquad
 \mathcal S=F+\left(\frac{cP_\theta}{a}\right)^2 .
\end{equation}
Extend $F,\mathcal S,\mathcal E$ by zero off $[r_-,r_+]$. As the
passages approach the singularity, on the full alternating sequence,
\[
 \begin{split}
 &\|F-\operatorname{sech}^2 r\|_{L^1(\R)}
 +\|\mathcal S-\operatorname{sech}^2 r\|_{L^1(\R)}
 +\|\mathcal E\|_{L^1(\R)}\longrightarrow0,\\
 &(W(r_-),W(r_+))\longrightarrow(1,-1).
 \end{split}
\]
In circuit $j$ the sum of the three norms is at most
$C_J\exp(-\beta_5 H_j)$ for some $\beta_5>0$, where
$H_j=\Lambda_{\rm r}^{\,j}$. The bounds and limits are uniform over the causal
curves defined throughout that passage and its subsequent tail with
$\alpha\in J$.
In particular the two positive integrals in logarithmic areal time
satisfy
\begin{equation}\label{eq:two-passage-total}
 \int_{T_-}^{T_+}\frac{Y^2}{|a|}\,\dd\tau\longrightarrow2,\qquad
 \int_{T_-}^{T_+}\frac{-2N^2\operatorname{Scal}(h)}{|a|}
                  \,\dd\tau\longrightarrow2 .
\end{equation}
\end{proposition}

\begin{proof}
We first compute the source from the orbit field equation at fixed
angle. Write $B=nc\sinh\rho$, $M_1=nc\cosh\rho$, $d_1=D_\rho/D$
and $e_1=\sin(n\theta)/D$. Differentiation of \eqref{circle} and
\eqref{Q} gives
\[
 cP_\theta=-Be_1,\quad c\partial_\theta e_1=-(M_1-Bd_1)d_1,
 \quad c^2 P_{\theta\theta}=B(M_1-Bd_1)d_1,\quad
 e^P Q_\tau=Bd_1 .
\]
The orbit field equation in Section~\ref{sec:marked-curvature} and the
radial equation \eqref{radial} are
\[
 \partial_\tau V=c^2P_{\theta\theta}+\tfrac12z^2V
                       +(e^P Q_\tau)^2-Y^2,\qquad
 \dot a=-BM_1+\tfrac12z^2a .
\]
Since $V=-ad_1$, one has the exact cancellation
\[
 c^2P_{\theta\theta}+(e^P Q_\tau)^2
       -\frac Va\bigl(\dot a-\tfrac12z^2a\bigr)
   =B(M_1-Bd_1)d_1+B^2d_1^2-BM_1d_1=0 .
\]
Subtracting $V\dot a/a$ from $\partial_\tau V$ leaves $-Y^2$.
On the curve the angular derivative adds
$\dot\theta\,\partial_\theta V$. Indeed
\[
 D=|\sin(n\theta)|\cosh(\rho-\eta(\theta)),\qquad
 d_1=\tanh(\rho-\eta(\theta)),\qquad
 \eta'(\theta)=-n/\sin(n\theta).
\]
These formulas give
$\partial_\theta V=-anF/\sin(n\theta)$. Dividing by $a^2$ gives
the first two identities of \eqref{eq:two-passage-forcing}. The last is
the areal slice identity \eqref{eq:areal-scalar-curvature}.

The two nonnegative fiber squares in \eqref{metric} imply
$|\dot\theta|\le c$ almost everywhere, including for curves with fiber
motion. Equation \eqref{light} bounds $|\theta(\tau)-\alpha|$ by
$\int_\tau^\infty c(v)\,\dd v\le Cc(\tau)$. Thus all curves under
consideration lie in one slightly larger compact subarc
$J'\subset(\R/(2\pi\mathbb Z))\setminus\mathcal Z_n$ for all sufficiently large $\tau$. Put
\[
 H=\sup_{[T_-,T_+]}|\eta(\theta)-\eta(\alpha)|,\qquad
 Q_0=\operatorname*{ess\,sup}_{[T_-,T_+]}
             \left|\frac{n\dot\theta}{a\sin(n\theta)}\right| .
\]
By \eqref{light}, $H+Q_0\le C_J c(T_-)\to0$. For the observers of
Lemma~\ref{lem:observer} on compact subarcs of $(0,\pi/n)$ the same upper bound improves to
$C_J c(T_-)^2$.

For the finite-interval estimate put
$h_1=\epsilon_{\rm p}(\eta(\alpha)-\eta(\theta))$ and
$f(r)=\operatorname{sech}^2r$. Then $W=-\tanh(r+h_1)$ and
$F=f(r+h_1)$. Since $|(\log f)'|\le2$, on $[r_-,r_+]$,
$e^{-2H}f\le F\le e^{2H}f$. Consequently
\[
 \begin{split}
 \|F-f\|_{L^1(\R)}
 &\le 2(e^{2H}-1)+2+\tanh r_- -\tanh r_+,\\
 \|\mathcal E\|_{L^1(\R)}&\le 2Q_0e^{2H}.
 \end{split}
\]
The last three terms in the first bound give the integral of $f$
outside the two endpoints. They tend to zero uniformly by
\eqref{eq:two-passage-radial-ends} and boundedness of $\eta$ on $J$.
The formula for $W$ gives its endpoint limits. Finally
$P_\theta=-n\sinh\rho\,\sin(n\theta)/D$ stays uniformly bounded on
$J'$ for every $\rho$, since $D$ is comparable there to $e^{|\rho|}$.
Hence
\[
 \|\mathcal S-F\|_{L^1(\R)}
 =\int_{T_-}^{T_+}\frac{c^2 P_\theta^2}{|a|}\,\dd\tau
 \le C_J\int_{T_-}^\infty c^2\,\dd\tau
 \le C_J c(T_-)^2
\]
by \eqref{light}. Since $\int_\R f\,\dd r=2$, these estimates prove
the two integral limits.

For the rate, use the incoming quantities $p_i,q_i,r_i$ of
Lemma~\ref{lem:crossing-rate}, with $r_i\le C\exp(-B(9/8)^i)$.
At the $k$ entry $v=\varepsilon p_{3j}$ and $u=\varepsilon$,
where $\varepsilon$ is the section height of
Section~\ref{sec:cycle}. At the $d$ entry, $v=\varepsilon$
and $u=\varepsilon q_{3j+1}$. Thus $nc(T_-)=\sqrt{uv}$
is $O(e^{-\beta H_j})$ on both families for some $\beta>0$.
At the $k$ and $b$ exits, respectively, $v$ and $u$ equal the section
height, while the opposite coordinate is at most
$\varepsilon r_i^{9/8}$ by the outgoing estimate, with
$i=3j$ and $3j+2$. At each endpoint
$e^{-2|\rho|}=\min(u/v,v/u)=O(e^{-\beta H_j})$, reducing $\beta$
if necessary. Since $\eta(\alpha)$ is bounded on $J$, the omitted
tails of $\operatorname{sech}^2 r$ are $O_J(e^{-\beta H_j})$.
The finite-interval estimates above prove the asserted $L^1$ rate.
\end{proof}

The endpoint velocities recover two of the bounce rules of Berger, Isenberg and Weaver \cite[Table~III]{BIW}. Indeed, away from $\mathcal Z_n$, $D_\rho/D\to\pm1$ as $\rho\to\pm\infty$. Since $P_\tau=1-aD_\rho/D$, the decreasing passage has limiting velocities $1-k$ and $1+k$. The increasing passage has limiting velocities $1+d$ and $1-b$. Thus the first pair obeys the curvature rule $x\mapsto2-x$, and $db=4$ gives the combined curvature--twist rule $x\mapsto(x-5)/(x-1)$ for the second. Proposition~\ref{prop:both-curvature-impulses} also controls the curvature contribution between these endpoints.

The per-passage errors in each integral of \eqref{eq:two-passage-total}
are absolutely summable. In particular, after subtracting two per
passage the partial sums over the successive monotone intervals converge.
Also $|a|\ge a_*$ on their union and the two integrands below are
nonnegative on the entire areal tail. For every causal curve in the
proposition and every late $\tau_{\rm a}$ in its domain one therefore has
\[
 \int_{\tau_{\rm a}}^\infty Y^2\,\dd\tau=\infty,\qquad
 \int_{\tau_{\rm a}}^\infty -2N^2\operatorname{Scal}(h)\,\dd\tau=\infty .
\]
These integrals use logarithmic areal time.
Yi-kun Li \cite[eq.~(4.11)]{YKLi} integrates the expansion-normalized intrinsic curvature in expansion time. The weights in \eqref{eq:two-passage-total} instead give the common mass $2$ for the two radial passages.

The normalization above is used only on the passages where $|a|$ is
bounded below. At every fixed angle $\theta\in\mathcal Z_n$,
both $Y$ and $P_\theta$ vanish identically,
and the spatial scalar curvature there is zero on every areal slice.

\section{Spatial inhomogeneity of the transition regions}
\label{sec:curvature-rank}

Let $C_{abcd}$ be the Weyl tensor. For a chosen spacetime orientation, denote its Hodge dual on the first pair of indices by $\vphantom C{}^\star C$. Use the two quadratic contractions
\[
 W_{\rm K}=C_{abcd}C^{abcd},\qquad
 W_{\rm P}=C_{abcd}({}^\star C)^{abcd}.
\]
In vacuum these are the Kretschmann scalar and the Chern--Pontryagin pseudoscalar, respectively, with the sign of the latter fixed by the orientation. Define
\begin{equation}\label{eq:weyl-invariants}
 A_0=W_{\rm P}^2,\qquad B_0=W_{\rm K}^2+W_{\rm P}^2,\qquad
 F_0=A_0/B_0\quad\text{on }\{B_0>0\}.
\end{equation}
Both $A_0$ and $B_0$ are independent of the orientation. Under $g\mapsto\lambda^2g$ the orthonormal curvature components are multiplied by $\lambda^{-2}$, hence $A_0,B_0$ are multiplied by $\lambda^{-8}$ and $F_0$ is unchanged.

\begin{lemma}\label{lem:taub-shape}
For the reference metric $g_*$ one has $B_0>0$ and $\partial_s F_0>0$ at $s=0$.
\end{lemma}

\begin{proof}
Use the orthonormal frame of Section~\ref{sec-transition} in the order $(X,\xi,Y)$. Denote the electric and magnetic parts of the Weyl tensor by $\mathcal E$ and $\mathcal H_{\rm W}$. For the magnetic part use the sign convention in which it is the spatial curl of the diagonal tensor with eigenvalues $H_i$. In an orthonormal frame the Weyl components with zero, one, or two time indices are respectively the spatial double dual of $-\mathcal E$, the spatial dual of $\mathcal H_{\rm W}$ up to sign, and the entries of $\mathcal E$. Contraction gives $W_{\rm K}=8(\mathcal E:\mathcal E-\mathcal H_{\rm W}:\mathcal H_{\rm W})$ and $W_{\rm P}^2=256(\mathcal E:\mathcal H_{\rm W})^2$, where the colon denotes the spatial tensor inner product. These contractions agree with \cite[Appendix~C, eqs.~(C15)--(C16)]{LAGP}, with the orientation sign removed by squaring $W_{\rm P}$. The frame connection computed above gives
\[
 N_\vartheta^2\mathcal E_{ii}=-\lambda_i''+S_\lambda\lambda_i'-(\lambda_i')^2,
 \qquad S_\lambda=\sum_l\lambda_l'.
\]
Indeed $\mathcal E_{ii}=-(e_0 H_i+H_i^2)$ in vacuum. To evaluate the curl, the derivative in the $e_j$ direction of the $(l,i)$ entry of the diagonal tensor, for $l\ne i$, is $(H_l-H_i)\langle\nabla^{(3)}_{e_j}e_l,e_i\rangle$. Taking the antisymmetric differences and using the three spatial connection coefficients gives
\[
 N_\vartheta^2\bigl((\mathcal H_{\rm W})_{11},(\mathcal H_{\rm W})_{22},
                         (\mathcal H_{\rm W})_{33}\bigr)
 =\frac{\ell_\vartheta}{2D_\vartheta}
       (2\lambda_1'-\lambda_2'-\lambda_3',\
          \lambda_3'-\lambda_1',\ \lambda_2'-\lambda_1').
\]
The off-diagonal entries of both tensors vanish by the orientation-preserving spatial sign changes used in Section~\ref{sec-transition}.

Write $Z_i=N_{\theta_*}^2(\mathcal E_{ii}+\mathrm i(\mathcal H_{\rm W})_{ii})$ at the reference angle. At $s=0$ we have $\ell=-k$, $D_*=1$, $v_D=0$, $v_D'=4$ and $v_D''=-4v_Dv_D'=0$. Thus the two displayed formulas and their first derivatives give
\[
 \begin{aligned}
 (Z_1,Z_2,Z_3)&=(4-3\mathrm i k/2,\ -2+\mathrm i k/2,\ -2+\mathrm i k),\\
 (Z_1',Z_2',Z_3')&=(12+8\mathrm i k,\ -4-4\mathrm i k,\ -8-4\mathrm i k).
 \end{aligned}
\]
Write $x_{\rm W}+\mathrm i y_{\rm W}=\sum_i Z_i^2$. The real and imaginary parts are proportional to $N_{\theta_*}^4W_{\rm K}$ and $N_{\theta_*}^4W_{\rm P}$ with the same absolute proportionality constant. Thus $F_0=y_{\rm W}^2/(x_{\rm W}^2+y_{\rm W}^2)$, including when the orientation reverses the sign of $W_{\rm P}$. Squaring and summing the entries above, then using $(\sum_i Z_i^2)'=2\sum_i Z_iZ_i'$ and $k^2=8$, gives at $s=0$
\[
 (x_{\rm W},y_{\rm W})=(-4,-18k),\qquad
 (x_{\rm W}',y_{\rm W}')=(432,40k).
\]
The two squares have positive sum. Moreover $x_{\rm W}y_{\rm W}=72k$ and $x_{\rm W}y_{\rm W}'-y_{\rm W}x_{\rm W}'=7616k$. Differentiating the quotient gives
\[
 F_0(0)=\frac{162}{163},\qquad
 F_0'(0)=\frac{2x_{\rm W}y_{\rm W}(x_{\rm W}y_{\rm W}'-y_{\rm W}x_{\rm W}')}
                   {(x_{\rm W}^2+y_{\rm W}^2)^2}
          =\frac{34272}{26569}>0 .
\]
\end{proof}

\begin{lemma}\label{lem:actual-weyl-rank}
For all sufficiently large $j$ the two-form $\dd A_0(g)\wedge\dd B_0(g)$ is nonzero on $\gamma$ at $\tau=\tau_j$.
\end{lemma}

\begin{proof}
Vary the center $\vartheta$ in a small arc about $\theta_*$ on which $\sin(n\vartheta)>0$. Use the metric $g_\vartheta$ in \eqref{limit}. Put
\[
 \eta=\operatorname{arctanh}(\cos(n\vartheta)),\qquad
 b_\vartheta=\sin(n\vartheta),\qquad
 \sigma=s-\eta/k,\qquad \mu^2=b_\vartheta\,e^{-6\eta/k}.
\]
The identities $b_\vartheta\cosh\eta=1$ and $b_\vartheta\sinh\eta=\cos(n\vartheta)$ turn the coefficient $D_\vartheta$ at this angle into $b_\vartheta\cosh(k\sigma)$. With $(\sigma,\xi',Y',X')$ as the arguments of the reference metric, let $\mathcal T_\vartheta$ be the change of variables
\[
 \xi'=e^{\eta/k}\xi,\qquad Y'=e^{2\eta/k}Y,\qquad
 X'=b_\vartheta^{-1}e^{3\eta/k}X,\qquad \sigma=s-\eta/k .
\]
Then $g_\vartheta=\mu^2\mathcal T_\vartheta^*g_*$. Indeed, $k^2=8$ makes the time and the two diagonal spatial coefficients inside the parentheses in \eqref{limit} proportional to $e^{-6s},e^{-4s},e^{-2s}$. The three indicated changes of variables give these coefficients with $D_\vartheta=b_\vartheta\cosh(k\sigma)$, and
\[
 \dd X'-k\xi'\dd Y'=b_\vartheta^{-1}e^{3\eta/k}
                      (\dd X-k b_\vartheta\,\xi\dd Y).
\]
In particular
\begin{equation}
 \partial_\vartheta\log\mu^2
   = n\,\frac{\cos(n\vartheta)+6/k}{\sin(n\vartheta)},
 \qquad
 \partial_\vartheta\log\mu^2\big|_{\theta_*}=6n/k\ne0 .
 \label{eq:angular-scale}
\end{equation}

On the two-dimensional parameter domain $(s,\vartheta)$, the values of the two scalars of $g_\vartheta$ are therefore
\[
 B_0(g_\vartheta)(s)=\mu^{-8} B_0(g_*)(\sigma),
 \qquad
 F_0(g_\vartheta)(s)=F_0(g_*)(\sigma).
\]
At $s=0$ Lemma~\ref{lem:taub-shape} gives $B_0(g_*)>0$ and $\partial_s F_0(g_*)>0$. At $\vartheta=\theta_*$ one has $\sigma=s$. Since $\dd\sigma\wedge\dd\sigma=0$, the coefficient of $\dd\vartheta\wedge\dd s$ in $\dd B_0(g_\vartheta)\wedge\dd F_0(g_\vartheta)$ is
\[
 -8\mu^{-8}(\partial_\vartheta\log\mu)
        B_0(g_*)(\sigma)
        \frac{\dd}{\dd\sigma}F_0(g_*)(\sigma).
\]
By \eqref{eq:angular-scale} and Lemma~\ref{lem:taub-shape}, its absolute value is bounded below by a positive constant on a closed rectangle about $(0,\theta_*)$ small enough that $B_0(g_\vartheta)$ is also bounded below there.

It remains to relate this parameter derivative to two independent tangent directions of the original spacetime. Put $g_{j,\vartheta}=L_j^{-2}\Psi_{\tau_j,\vartheta}^*g$ in the chart \eqref{eq-transition-chart}. At its spatial coordinate origin, the time and angle in the original spacetime are exactly $\tau_j+s,\vartheta$. Since all the curvature scalars are constant on the torus orbits, the choices of origin in the two orbit coordinates drop out of the identities
\begin{align}
 B_0(g_{j,\vartheta})(s,0,0,0)
      &=L_j^{8} B_0(g)(\tau_j+s,\vartheta), \label{eq:scalar-pullback}\\
 F_0(g_{j,\vartheta})(s,0,0,0)
      &=F_0(g)(\tau_j+s,\vartheta). \notag
\end{align}
The length $L_j$ depends only on the crossing time. The estimate \eqref{quant} with differentiation in the center angle gives convergence in $C^1$ of the left sides, as functions of $(s,\vartheta)$ on the rectangle, to the corresponding scalars of $g_\vartheta$. In detail, the curvature expressions involve the metric, its inverse and at most two coordinate derivatives. Their first derivatives require at most one additional differentiation. Inversion is smooth on the uniformly nondegenerate family, and division by $B_0$ is smooth on this rectangle for all sufficiently large $j$. It follows from \eqref{eq:scalar-pullback} that the coefficient of $\dd\vartheta\wedge\dd s$ in $L_j^{8}\dd B_0(g)\wedge\dd F_0(g)$ is also bounded away from zero there. Here varying $\vartheta$ changes the physical center angle by $\dd\vartheta$, whereas varying the rescaled spatial coordinate $\xi$ changes the physical angle by $c_j\,\dd\xi$. The map $(s,\vartheta)\mapsto(\tau_j+s,\vartheta)$ has unit Jacobian. We have therefore obtained a nonvanishing component of a two-form on the single original spacetime. At $\tau_j$ the angle of $\gamma$ lies in this rectangle for all sufficiently large $j$ by \eqref{eq:observer-angle} and \eqref{light}. Finally $\dd A_0\wedge\dd B_0=B_0\,\dd F_0\wedge\dd B_0$ there, which proves the assertion.
\end{proof}

On a locally spatially homogeneous open set, the differentials of all scalar curvature invariants annihilate the tangent spaces to the three-dimensional orbits, so their pairwise exterior products vanish. For the general relation between these products and the codimension of the isometry orbits see \cite{PS}. Lemma~\ref{lem:actual-weyl-rank} excludes such a neighborhood at the specified events. In fact the areal metric \eqref{metric} is analytic throughout its connected domain. The variables in \eqref{poly} solve an analytic ordinary differential equation, and $u,v,z$ stay positive at finite time. Formulas \eqref{circle} and \eqref{Q} then give analytic $U,Q$. The time primitives in \eqref{aux} with zero initial connections give analytic $G,H$ since their time derivatives are analytic functions of time with finitely many angular Fourier modes. Hence $\dd A_0\wedge\dd B_0$ is analytic. Its vanishing on any nonempty open set would imply its vanishing on the whole connected domain, which contradicts Lemma~\ref{lem:actual-weyl-rank}. Consequently this connected areal cylinder contains no nonempty locally spatially homogeneous open set.

\begin{corollary}\label{cor:local-killing}
On every connected open subset of the constructed areal cylinder, the local Killing fields are precisely the constant linear combinations of the two torus generators.
\end{corollary}

\begin{proof}
Coley, Gregoris and Lim \cite[eq.~(55) and the discussion following it]{CGL} used the Jacobian of three curvature invariants to constrain the Killing fields of a stiff-fluid spike solution. Here two invariants suffice to establish tangency to the orbits. The nonzero twist then forces the coefficients to be constant.
The two-form $\dd A_0\wedge\dd B_0$ is nonzero on a dense open set by the preceding analytic continuation argument. Both scalars are constant along the torus orbits. Where their differentials are independent, their common kernel is exactly the orbit plane. A Killing field $V$ preserves both scalars, hence is tangent to the torus orbits on this dense set and, by continuity, everywhere. Write $V=V^x\partial_x+V^y\partial_y$. The vertical distribution and its orthogonal complement are preserved by the local flow of $V$. The horizontal lifts of $\partial_R,\partial_\theta$ in \eqref{metric} are
\[
 E_R=\partial_R,\qquad E_\theta=\partial_\theta-G\partial_x-H\partial_y .
\]
For each lift $E$, the bracket $[V,E]$ is horizontal by invariance and vertical by the displayed coordinate formula, so $E(V^x)=E(V^y)=0$. Consequently $[E_R,E_\theta]=-G_R\partial_x-H_R\partial_y$ also annihilates both coefficients. This vertical vector is nonzero everywhere because $H_R=KM e^{2\beta}/R^3>0$ by \eqref{aux}. At a point let $J=(\partial_B V^A)_{A,B=x,y}$. Its kernel contains the nonzero vector $(G_R,H_R)$. The vertical Killing equations state that $J$ is skew-adjoint for the positive definite orbit metric, whose coefficients are independent of $x,y$. In two dimensions a skew-adjoint endomorphism with nontrivial kernel vanishes. Thus all vertical and horizontal derivatives of the coefficients vanish. Connectedness makes them constant, and both torus generators are Killing fields.
\end{proof}

Write $p_j$ for the event on $\gamma$ at $\tau=\tau_j$. Equations \eqref{eq:scalar-pullback} and \eqref{eq:observer-angle} give
\[
 L_j^{8}B_0(g)(p_j)
   \longrightarrow B_0(g_*)(0)>0.
\]
Since $L_j\to0$, the invariant $B_0(g)$ is unbounded along $\gamma$ towards its finite past proper-time end. In a $C^2$ Lorentzian extension the Weyl tensor and the scalar $B_0$ would be continuous at any endpoint of $\gamma$. The divergence just proved excludes such an endpoint, including an extension of $\gamma$ through that proper time within the maximal globally hyperbolic development. 

\subsection{Transition events for an interval of observers}

Let $J$ be a closed interval with nonempty interior contained in
$(0,\pi/n)$. Denote an angle in $J$ by $\alpha_\infty$ and put
\[
 \eta(\theta)=\operatorname{arctanh}(\cos(n\theta)),\qquad
 s_0(\theta)=\eta(\theta)/k,\qquad
 \mu(\theta)=\sqrt{\sin(n\theta)}\,e^{-3\eta(\theta)/k}.
\]
Use the horizontal geodesics $\gamma_{\alpha_\infty}$ of
Lemma~\ref{lem:observer}, with limiting angle $\alpha_\infty$.
The following events are specified by the orbit geometry of the original
spacetime. Let $X_1=\partial_x$ and $q_X=g(X_1,X_1)$. With a fixed ordered pair of symmetry generators, the twist functional of a lattice vector $mX_1+lX_2$ is proportional to $lK$ by linearity. Hence the primitive generator of the zero-twist circle is determined up to sign, and its squared length $q_X$ is independent of that choice. Denote the future unit normal of the areal slices by $\nu_R$.
On a late monotone passage at fixed $\theta$ in this arc, the condition $\rho=\eta(\theta)$ is the length maximum of \cite[\S4.1]{YKLi}, since $\eta(\theta)=-\log|\tan(n\theta/2)|$. We will also locate the events $\nu_R(q_X)=0$ along moving observers.

The two limiting values in Corollary~\ref{cor:phase-product} can also be read from the geometry of whole areal slices. The squared length $q_X=D^{-1}$ is constant around the quotient circle precisely when $\rho=0$. On such a slice $\partial_\tau\log q_X=a\cos(n\theta)$, by \eqref{circle}. As the shift vanishes, we obtain
\[
 \max_{\{R=\mathrm{const}\}}\left|
       \frac{R\,\nu_R(\log q_X)}{\nu_R(R)}\right|=|a|.
\]
At increasing zeros $a>0$, so this measurement has limits $a_{\rm e},a_{\rm o}$ on the two parities. In particular the choice in Proposition~\ref{prop:prescribed-phase} yields the single limit $3/\sqrt2$ along the whole sequence.

\begin{corollary}\label{cor:phase-observers}
In each sufficiently late selected passage near $\mathsf e(k)$, every
$\gamma_{\alpha_\infty}$ has exactly one event $p_{j,\alpha_\infty}$
at which $\nu_R(q_X)=0$. Write its logarithmic areal time as
$\tau_j+s_{j,\alpha_\infty}$. Uniformly for $\alpha_\infty\in J$,
\begin{equation}\label{eq:phase-root-location}
 s_{j,\alpha_\infty}
 =s_0(\alpha_\infty)+O_J\bigl(|a_j-k|+c_j^2+z_j^2\bigr).
\end{equation}
There is $\delta_J>0$ such that the curvature invariants $A_0,B_0$ have
independent differentials throughout the regions
\[
 \theta\in J,\qquad |\tau-\tau_j-s_0(\theta)|\le\delta_J
\]
for all sufficiently large $j$, and also at every $p_{j,\alpha_\infty}$.
At these events $\operatorname{Scal}(h)/(\tr_h\mathsf K)^2\to-4/9$
uniformly on $J$.

Write $N_{j,\alpha_\infty}$ for the areal lapse in logarithmic time
at $p_{j,\alpha_\infty}$, and $T_{j,\alpha_\infty}$ for the remaining
proper time on its geodesic. Then, uniformly on $J$,
\begin{equation}\label{eq:phase-length}
 \frac{N_{j,\alpha_\infty}}{L_j}\longrightarrow\mu(\alpha_\infty),
 \qquad
 \frac{T_{j,\alpha_\infty}}{N_{j,\alpha_\infty}}\longrightarrow
 C_*=\int_0^\infty e^{-3u}\sqrt{\cosh(ku)}\,\dd u .
\end{equation}
Rescaling about these events by their respective remaining proper times
gives the same marked limit $(C_*^{-2}g_*,0)$ for every $\alpha_\infty$.
The events can also be marked by strict local maxima of $q_X$ along the geodesic. For every sufficiently large $j$ there is exactly one such maximum in a fixed neighborhood in logarithmic time of $p_{j,\alpha_\infty}$, and its time differs from that of $p_{j,\alpha_\infty}$ by $O_J(c_j^2)$. Both markings apply at every sufficiently late decreasing passage on each of these geodesics.
\end{corollary}

\begin{proof}
Choose a slightly larger closed interval $J'$ with
$J\subset\operatorname{int}(J')\subset J'\subset(0,\pi/n)$.
The observer bounds are uniform for $\alpha_\infty\in J$ and give
$|\theta-\alpha_\infty|=O_J(c^2)$, $|\dot\theta|=O_J(c^2)$.
In particular all these observers remain in $J'$ on a common tail.
Since $q_X=e^\phi=D^{-1}$ and the shift vanishes, $\nu_R(q_X)=0$
is equivalent to $\partial_\tau\phi=0$, or $P_\tau=1$, with the
angle held fixed in this partial derivative. Within the selected
passage, $a<k/2<0$, so this condition is equivalent to
$D_\rho=0$, that is, $\rho=\eta(\theta)$. Along the observer,
\[
 \frac{\dd}{\dd\tau}\bigl(\rho-\eta(\theta)\bigr)
     =a+\frac{n\dot\theta}{\sin(n\theta)}<0
\]
on each sufficiently late such passage. The entry and exit values of
$\rho$ tend respectively to $+\infty$ and $-\infty$, whereas $\eta$
is bounded on $J'$. This proves existence and uniqueness within the
passage. At its root $D_{\rho\rho}=D$ and $D_\rho=0$ give $\partial_\tau^2\log q_X=-a^2$ and hence $\nu_R(\nu_R\log q_X)=-a^2/N^2<0$. The implicit function
theorem also gives $C^1$ dependence of the event time on $\alpha_\infty$.

Choose $S>\max_{J'}|s_0|+1$. For $|s|\le S$ the translated states
converge to $\mathsf e(k)$, and $u,v=O_S(c_j)$, $z=O_S(z_j)$ by
their logarithmic equations. Consequently
$\dot a=O_S(c_j^2+z_j^2)$, so
$\rho(\tau_j+s)=a_j s+O_S(c_j^2+z_j^2)$. Meanwhile
$\eta(\theta(\tau_j+s))=\eta(\alpha_\infty)+O_{S,J}(c_j^2)$.
These estimates bracket the root inside $[-S,S]$ and give
\eqref{eq:phase-root-location}. At the root $D=\sin(n\theta)$,
$Y_{\rm curv}=-a$ and $cP_\theta=-\mathsf b$, where $\mathsf b=nc\sinh\rho$.
Equations \eqref{eq:areal-scalar-curvature} and the expression for
$\Theta$ give the exact identity there
\[
 \frac{\operatorname{Scal}(h)}{(\tr_h\mathsf K)^2}
  =-\frac{a^2+\mathsf b^2}{2\bigl(1+(z^2+a^2+\mathsf b^2)/4\bigr)^2}.
\]
Since $a\to k$, $\mathsf b,z\to0$ uniformly and $k^2=8$, the claimed
curvature limit follows.

To locate a maximum measured along the geodesic itself, set
\[
 U_{j,\alpha_\infty}(s)
     =\log q_X(\tau_j+s,\theta(\tau_j+s,\alpha_\infty)).
\]
On fixed compact $s$-intervals this converges with two derivatives in $s$, uniformly on $J$, to
$-\log\sin(n\alpha_\infty)-\log\cosh(k(s-s_0(\alpha_\infty)))$.
Indeed $\dot\theta=O_{S,J}(c_j^2)$ by Lemma~\ref{lem:observer}.
For the second derivative, use the notation of that lemma and differentiate $\dot\theta=c^2\varpi/\sqrt{f^2+c^2\varpi^2}$.
The equation for $p_\theta=N_{\rm ref}\varpi$ bounds $\dot\varpi$ on these windows, since $|\dot N_{\rm ref}/N_{\rm ref}|$ and $|f_\theta|$ are bounded there. The logarithmic equations bound $\dot c/c$, and the formula $f^2=D(\tau,\theta)/D(\tau,\theta_*)$ bounds the total time derivative of $f$ along the observer. Hence $\ddot\theta=O_{S,J}(c_j^2)$. Together with the smooth convergence of $\rho$ to $ks$ and the lower bound for $D$, these estimates prove the asserted $C^2$ convergence. The limiting second derivative is $-k^2\operatorname{sech}^2(k(s-s_0(\alpha_\infty)))$. It is bounded strictly below zero in a fixed neighborhood of the center, where the first derivative has opposite signs at the two ends. At the normal critical event the total derivative of $\log q_X$ is $(\partial_\theta\log q_X)\dot\theta=O_{S,J}(c_j^2)$. The intermediate value and mean value theorems now give a unique critical point in this neighborhood and the stated time bound. It is also a strict local maximum in proper time, since proper time is a regular parameter there. The torus translations take the geodesic to geodesics, so the restriction of $X_1$ is a Jacobi field. It is orthogonal to the velocity by horizontality. Its length, and thus the length of the corresponding circle orbit, is maximal at the same event within this window.

For the rank assertion use the family of charts centered at the
crossing time $\tau_j$ before shifting in $s$. The estimates of
Lemma~\ref{lem-metric-limit} hold on $J'$: their proof uses only
bounded angular derivatives on compact boxes and a positive lower bound
for $D_\vartheta$. In the model, $\sigma=s-s_0(\vartheta)$ and
$g_\vartheta=\mu(\vartheta)^2\mathcal T_\vartheta^*g_*$ by the
explicit change of variables in Lemma~\ref{lem:actual-weyl-rank}.
This identity holds on the whole open arc $(0,\pi/n)$.
Equation \eqref{eq:angular-scale} gives a nonzero scale derivative
throughout $J'$ since $|6/k|>1$. The coefficient of
$\dd\vartheta\wedge\dd s$ in $\dd B_0(g_\vartheta)\wedge
\dd F_0(g_\vartheta)$ is therefore bounded away from zero in absolute
value on $\vartheta\in J'$, $|\sigma|\le\delta_J$ for some
$\delta_J>0$. Here $B_0(g_*)(0)>0$ and $\partial_\sigma F_0(g_*)(0)>0$.
The parameter derivative estimate in \eqref{quant} and the exact
identifications \eqref{eq:scalar-pullback} transfer this bound to
the original metric. More precisely, for some $c_J>0$,
\[
 L_j^{16}\big|(\dd A_0(g)\wedge\dd B_0(g))
                    (\partial_\theta,\partial_\tau)\big|\ge c_J
 \quad\text{if }\theta\in J',\
          |\tau-\tau_j-s_0(\theta)|\le\delta_J .
\]
The second factor of $L_j^{8}$ comes from $B_0$ in
$\dd A_0\wedge\dd B_0=B_0\,\dd F_0\wedge\dd B_0$.
The root estimate and the angular bound place every marked event
in this region, including events for the endpoints of $J$. At the events themselves \eqref{eq:scalar-pullback} also gives
\[
 L_j^8 B_0(g)(p_{j,\alpha_\infty})\longrightarrow
        \mu(\alpha_\infty)^{-8} B_0(g_*)(0)>0
\]
uniformly on $J$. Since $L_j\to0$, no geodesic in this family can have an endpoint in a $C^2$ extension at its finite remaining proper time.

The contribution to the change of orbit velocity can likewise be read off on every member of the family. Use the centered logarithmic time $\hat s=\tau-\tau_j-s_{j,\alpha_\infty}$. On each fixed interval $|\hat s|\le S$ the exact formula $Y_{\rm curv}=-a\sin(n\theta)/D$ gives
\[
 Y_{\rm curv}\longrightarrow -k\,\operatorname{sech}(k\hat s)
\]
uniformly on $J$. Indeed $D$ converges to $\sin(n\alpha_\infty)\cosh(k\hat s)$ and $\theta$ to $\alpha_\infty$ there. The remaining terms in the derivative of $P_\tau-1$ along the observer are $O_{S,J}(c_j^2+z_j^2)$ by the equation and the chain rule in Section~\ref{sec:marked-curvature}: the shifted center times stay bounded relative to $\tau_j$ and all angles remain in $J'$. Thus the limiting integrated change across $[-S,S]$ is $-2|k|\tanh(|k|S)$ on every one of these geodesics.

Finally, on fixed compact $s$-intervals the lapse along each observer,
divided by $L_j$, converges uniformly in $s,\alpha_\infty$ to
$e^{-3s}\sqrt{D_{\alpha_\infty}(s)}$. At the root its limit is
$\mu(\alpha_\infty)$, because
\[
 e^{-3s}\sqrt{D_{\alpha_\infty}(s)}
   =\mu(\alpha_\infty)e^{-3(s-s_0(\alpha_\infty))}
                      \sqrt{\cosh(k(s-s_0(\alpha_\infty)))} .
\]
In the proper-time integral starting at $s_{j,\alpha_\infty}$ the
velocity factor $\sqrt{1-w^2}$ tends uniformly to one on compact
intervals. The bound \eqref{lapse}, measured from this root,
dominates the normalized integrand by $C_J e^{-u/2}$ for
$u=s-s_{j,\alpha_\infty}\ge0$. Integrating gives
\eqref{eq:phase-length}.

For the marked convergence, choose the center angle of the crossing
chart to be the angle at $p_{j,\alpha_\infty}$ and translate the torus
origin to put this event at spatial zero. Shift $s$ by
$s_{j,\alpha_\infty}$ and use the inverse of the spatial coordinate
change $\mathcal T_{\alpha_\infty}$ displayed in
Lemma~\ref{lem:actual-weyl-rank}. On compact sets \eqref{quant} and
\eqref{eq:phase-root-location} then give the limit
$\mu(\alpha_\infty)^2 g_*$ in units $L_j$. The angular velocity
$\dd\xi/\dd s=(c/c_j)w$ tends to zero, and horizontality in the fiber
squares of \eqref{eq-normalized-four-metric} makes both other spatial
velocities tend to zero as well. This gives the normal marking.
Using $T_{j,\alpha_\infty}$ as unit gives $C_*^{-2}g_*$.
The shifts \eqref{eq:phase-root-location} are uniformly bounded, and
the two ratios in \eqref{eq:phase-length} stay bounded above and away from zero. Thus the separation in \eqref{eq:proper-separation}
persists for successive events on each observer. The displacement between the two markings tends uniformly to zero. Their remaining proper times differ by $O_J(L_jc_j^2)$ by the lapse bound on that displacement. All center shifts are bounded by a constant depending only on $J$. Hence \eqref{eq:crossing-rate} keeps the translated intervals of half-width $S_j$ disjoint. Applying \eqref{eq:growing-window} with time radius $2S_j$, and using the nonvanishing normalized model trace as in \eqref{eq:all-windows}, gives convergence to the two endpoint spectra, uniformly in the limiting angles in $J$.
\end{proof}

\begin{proposition}\label{prop:forward-rank}
On the reference geodesic $\gamma$ the differentials of $A_0(g)$
and $B_0(g)$ are independent at every sufficiently late increasing
zero $\widehat\tau_j$. More generally, let $J$ be a closed subarc of
$(0,\pi/n)$ and use the observers $\gamma_{\alpha_\infty}$ of
Lemma~\ref{lem:observer} for $\alpha_\infty\in J$. On each
sufficiently late portion between $d$ entry and $b$ exit there is
exactly one event on each such geodesic with $\nu_R(q_X)=0$, where
$q_X=g(\partial_x,\partial_x)=D^{-1}$ and $\nu_R$ is the unit
future normal. The same two curvature differentials are independent
at all these events, and their normalized spatial scalar curvature
tends uniformly to $-1/4$.
\end{proposition}

\begin{proof}
Define $\eta(\theta)=\operatorname{arctanh}(\cos(n\theta))$ and
$B_\theta=\sin(n\theta)$. Choose a slightly larger compact subarc
$J'$ containing $J$ in its interior. On the positive portion
described in Proposition~\ref{prop:forward-transition}, $a$ has a
uniform positive lower bound. Thus $\nu_R(q_X)=0$ is equivalent there
to $\rho=\eta(\theta)$. Along each observer,
$\partial_\tau(\rho-\eta(\theta(\tau)))=a+n\dot\theta/\sin(n\theta)$
has a uniform positive lower bound at sufficiently late times by
Lemma~\ref{lem:observer}. The entry and exit values of $\rho$ tend
respectively to $-\infty$ and $+\infty$, uniformly in the observers
since $\rho$ is independent of angle. This proves existence and
uniqueness. Their logarithmic times differ from $\widehat\tau_j$
by a uniformly bounded amount, by monotonicity and boundedness of
$\eta$ on $J'$.

First compute a scalar derivative for the canonical metric
\eqref{eq:forward-canonical}. Set $N_{\rm f}=e^{-mr/4}\sqrt{\cosh r}$,
$v=\tfrac12\tanh r$, and put the spatial directions in order $(W,U,V)$.
The logarithmic derivatives of their scale factors are
\[
 (\lambda_1',\lambda_2',\lambda_3')=(-v,\ v-d/4,\ v-b/4).
\]
The first invariant one-form has exterior derivative $-\dd U\wedge\dd V$.
The electric and magnetic formulas in the proof of
Lemma~\ref{lem:taub-shape} apply with
$\ell_\vartheta/D_\vartheta=-1/\cosh r$. In detail, with
$S_\lambda=\sum\lambda_i'$ the diagonal entries of the normalized
electric tensor are $e_i=-\lambda_i''+S_\lambda\lambda_i'-(\lambda_i')^2$,
and those of the normalized magnetic tensor are
\[
 (h_1,h_2,h_3)
  =-\frac{(2\lambda_1'-\lambda_2'-\lambda_3',\
             \lambda_3'-\lambda_1',\ \lambda_2'-\lambda_1')}
          {2\cosh r}.
\]
Both tensors have been multiplied by $N_{\rm f}^2$. With this
magnetic sign convention, $v(0)=v''(0)=0$, $v'(0)=1/2$ give
\[
 \begin{array}{ll}
 (e_i)=(1/2,-1/4,-1/4),&
 (h_i)=(-\sqrt2/2,b/8,d/8),\\
 (e_i')=(\sqrt2/2,-b/8,-d/8),&
 (h_i')=(1,-1/2,-1/2).
 \end{array}
\]
Consequently for $x+\mathrm i y=\sum_i(e_i+\mathrm i h_i)^2$ one has
\[
 (x,y)=(-1/2,-3\sqrt2/4),\qquad (x',y')=(9\sqrt2/4,-1/4).
\]
In particular $B_0(g_{\rm f})(0)>0$, and
$\partial_r F_0(g_{\rm f})(0)=168\sqrt2/121>0$ since
$F_0=y^2/(x^2+y^2)$. Reversing the magnetic sign changes both
$y$ and $y'$ and gives the same conclusion.

Take any subsequence of increasing zeros and extract a limiting
state $(a_0,0,0,z_0)$ as in Proposition~\ref{prop:forward-transition}.
Vary the center angle $\vartheta$ over $J'$ in the charts with the
same scale $E_j=e^{-\widehat\tau_j}e^{\beta(\widehat\tau_j)}$.
At $s=0$ the value $d_0=1$ is independent of $\vartheta$.
The finite-radius metric limit depends smoothly on the center angle,
including convergence of the $\vartheta$ derivatives on compact
coordinate boxes. Indeed $\rho$ stays bounded there, $D$ stays
bounded below, and the logarithmic variables are independent of
$\vartheta$. All angular derivatives of the integrands in
\eqref{eq-metric-bxi}--\eqref{eq-metric-connections} are uniformly
bounded, and angular differentiation in $\partial_s\mathcal B$
retains the factor $c(\widehat\tau_j)\to0$. These estimates give
the joint convergence needed to differentiate the scalar identities
\eqref{eq:scalar-pullback}, with $L_j$ there replaced by $E_j$.

Write $g^{\rm f}_\vartheta$ for this chart limit. In the computation
of \eqref{eq:forward-canonical} the two changes at angle $\vartheta$
are $D=\cosh r-\cos(n\vartheta)\sinh r$ and
$\mathcal B=-a_0B_\vartheta\xi$. The transverse matrix is unchanged.
Use the same transverse rotation as in that proof and put
$W=a_0X-a_0^2B_\vartheta\xi Y/2$. In the resulting spatial coordinates
$a_0^2g^{\rm f}_\vartheta$ has the form of \eqref{eq:forward-canonical}
with $\cosh r$ replaced by $D$ and with central one-form
$\dd W-\tfrac12B_\vartheta(U\dd V-V\dd U)$. Put
\[
 \sigma=r-\eta(\vartheta),\qquad
 \mu_{\rm f}^2=B_\vartheta e^{-m\eta(\vartheta)/2}.
\]
Then $D=B_\vartheta\cosh\sigma$. The further constant spatial changes
\[
 U'=e^{b\eta(\vartheta)/4}U,\qquad V'=e^{d\eta(\vartheta)/4}V,
 \qquad W'=B_\vartheta^{-1}e^{m\eta(\vartheta)/4}W
\]
show that $g^{\rm f}_\vartheta$ is the pullback of
$(\mu_{\rm f}/a_0)^2g_{\rm f}$ with time $\sigma$. Moreover
\[
 \partial_\vartheta\log\mu_{\rm f}^2
 =n\frac{\cos(n\vartheta)+m/2}{\sin(n\vartheta)}\ne0 .
\]
At the spatial origin the two scalar functions of the angle and time
are therefore $B_0=(a_0/\mu_{\rm f})^8 B_0(g_{\rm f})(\sigma)$ and
$F_0=F_0(g_{\rm f})(\sigma)$. The coefficient of
$\dd\vartheta\wedge\dd s$ in their differential product
$\dd B_0\wedge\dd F_0$ equals
\[
 -8(a_0/\mu_{\rm f})^8(\partial_\vartheta\log\mu_{\rm f})\,
    B_0(g_{\rm f})(\sigma)\,
    (\partial_\sigma F_0(g_{\rm f}))(\sigma)\,a(s).
\]
Here $\partial_s r=a(s)\ge d$. Its absolute value has a uniform
positive lower bound for $\vartheta\in J'$ and all sufficiently
small $|\sigma|$, independently of the extracted $a_0\in[d,b]$.

For the events with $\nu_R(q_X)=0$ one has precisely
$\rho=\eta(\theta)$. On the common bounded interval in $s$ containing
them, the translated radii converge uniformly to $r(s)$. Hence
$|r(s)-\eta(\theta)|\to0$ at these events along the extracted
subsequence. At the increasing zero on the reference observer this
also holds since $r(0)=0$ and $\theta\to\theta_*$. The parameter-to-
spacetime identities used in \eqref{eq:scalar-pullback} transfer the
lower bound to $E_j^8\dd B_0(g)\wedge\dd F_0(g)$ evaluated on
$(\partial_\theta,\partial_\tau)$, and $B_0(g)>0$ there.
Since $\dd A_0\wedge\dd B_0=B_0\dd F_0\wedge\dd B_0$, this proves
rank two. A sequence of exceptions, with observer angles varying in
$J$, would admit the extraction just used and give a contradiction.

Finally at a normal critical event $D=B_\theta$,
$D_\rho=0$ and $Y_{\rm curv}=-a$. Since $\rho$ stays bounded and
$c\to0$, \eqref{eq:areal-scalar-curvature} and the formula for
$\Theta$ give on extraction the ratio
$-a(s)^2/[2(1+(z(s)^2+a(s)^2)/4)^2]=-8/m^2$.
The arc identity holds everywhere along the extracted orbit, so this
value is independent of the limiting angle and event time. Compactness
gives the asserted uniform convergence.
\end{proof}

This proves independence of the two curvature differentials at the increasing crossings. Lemma~\ref{lem:actual-weyl-rank} gives the same assertion for the decreasing crossings. Propositions~\ref{prop:forward-transition} and \ref{prop:forward-window-rate} give the alternating Kasner limits on disjoint intervals. The lapse estimate and the comparison with remaining proper time give the separation of consecutive events. The Cauchy development and the geodesic were fixed in Section~\ref{sec:observer}.

\subsection{Transition centers on causal curves}
\label{sec:causal-centers}

Use the exceptional set $\mathcal Z_n$ defined in Section~\ref{sec:both-curvature-impulses}.
The two passages $I_j^-,I_j^+$ were defined in
Section~\ref{sec:both-curvature-impulses}. The squared length $q_X$ of
the primitive zero-twist circle and the future unit areal normal $\nu_R$
are as in Corollary~\ref{cor:phase-observers}.
At an event where $B_0>0$ the positive number
$\ell_{\rm W}=B_0^{-1/8}$ has the dimension of length.
Let $B_*=B_0(g_*)(0)$ and $B_{\rm f}=B_0(g_{\rm f})(0)$.

\begin{proposition}\label{prop:causal-centers}
Fix a compact subarc $J$ of the complement of $\mathcal Z_n$.
Consider any causal curve in the areal cylinder defined up to
$\tau=\infty$ whose limiting quotient angle belongs to $J$.
In each sufficiently late passage of either family there is exactly
one event at which $\nu_R(q_X)=0$. At these events $B_0>0$ and
$\dd A_0\wedge\dd B_0\ne0$. The metrics $\ell_{\rm W}^{-2}g$,
pointed at the events and marked by the past unit areal normal,
converge smoothly on compact sets to $B_*^{1/4}g_*$ at decreasing
passages and to $B_{\rm f}^{1/4}g_{\rm f}$ at increasing passages.
Both models are centered at their coordinate origins.
The assertions are uniform over such curves defined on a common tail.
For the horizontal timelike geodesics of Lemma~\ref{lem:observer}
with limiting angles in a compact subarc of $(0,\pi/n)$, the remaining
proper time may instead be used at both families of events. With the
past unit geodesic marking the limits are then $C_*^{-2}g_*$
and $C_{\rm f}^{-2}g_{\rm f}$, respectively.
\end{proposition}

\begin{proof}
Write $\theta(\tau)$ for the angle of the curve and $\alpha_\infty$
for its limit. All late angles lie in a slightly larger compact subarc
of the complement of $\mathcal Z_n$, since
$|\theta(\tau)-\alpha_\infty|\le\int_\tau^\infty c\le Cc(\tau)$.
Put $\eta(\theta)=\operatorname{arctanh}(\cos(n\theta))$.
On each of the two passages, $|a|\ge a_*>0$.
Since $q_X=D^{-1}$, the zero in the statement is equivalent to
$\rho=\eta(\theta)$. Along the curve the difference has
almost-everywhere derivative $a+n\dot\theta/\sin(n\theta)$.
The estimate $|\dot\theta|\le c$ gives this derivative the sign of
$a$ and absolute value at least $a_*/2$ on every sufficiently late
passage. The endpoint signs follow from
\eqref{eq:two-passage-radial-ends}. This proves uniqueness and existence on those passages.
On a connecting flight where $a=0$ the normal derivative can vanish
on a whole slice. Boundedness of $\eta$ and the lower bound for $|a|$
place the event within a bounded time of the corresponding zero of
$\rho$, uniformly over the curves.

Use the charts at this zero of $\rho$, with center angle equal to
the physical angle at the event. For the decreasing family use the
length $L_j$, and for the increasing family use $E_j$ of
Proposition~\ref{prop:forward-window-rate}. Denote the chosen length
temporarily by $L$. The coordinate shift in the torus fibers is a
translation, so the event can be placed at the spatial origin.
On each fixed box pass to a subsequence along which the center angles
converge to $\vartheta\in J$. On the increasing passages also extract
$A_j\to a_0\in[d,b]$ in Lemma~\ref{lem:forward-arc-rate}; the
corresponding normalized twist coordinates converge to the
nonnegative root of the arc equation. The limiting metrics have the
following descriptions, with $b_\vartheta=|\sin(n\vartheta)|$:
\[
 \begin{array}{c|c|c|c}
   &\text{reference metric}&\text{length multiple }\lambda_{\rm mod}
        &\text{reference time}\\ \hline
   I_j^- &g_* & (b_\vartheta e^{-6\eta(\vartheta)/k})^{1/2}
          & s-\eta(\vartheta)/k\\
   I_j^+ &g_{\rm f}&
          (b_\vartheta e^{-m\eta(\vartheta)/2})^{1/2}/a_0
          & r(s)-\eta(\vartheta)
 \end{array}
\]
Here $s$ is centered logarithmic areal time and on the increasing
passage $r(s)=\int_0^s a(v)\,\dd v$ along the limiting arc.
In the stated time and constant spatial coordinates the limit of
$L^{-2}g$ is $\lambda_{\rm mod}^2$ times the reference metric. For positive
sine these identities were proved in Lemma~\ref{lem:actual-weyl-rank}
and Proposition~\ref{prop:forward-rank}. On an arc of negative sine,
$D=b_\vartheta\cosh(\rho-\eta)$ still holds. Reflection of the central
spatial coordinate changes the sign of the Heisenberg coefficient.
The same two coordinate computations then give the displayed
multiples. The angle derivatives also converge: in
\eqref{eq-normalized-four-metric} all trigonometric factors have
bounded angle derivatives on the enlarged arc, and $D$ is bounded
below on each fixed time interval. Thus the proofs of \eqref{quant}
and \eqref{eq:forward-chart-rate} apply there with the indicated sign.

The limiting event has reference time zero, because its defining
condition is exactly $\rho=\eta(\theta)$. Recentering time at the
actual event changes the limiting time by zero in these reference
coordinates. It follows that $L^8 B_0(g)$ at the event tends to
$\lambda_{\rm mod}^{-8}B_{\rm ref}$, where $B_{\rm ref}$ equals $B_*$ or
$B_{\rm f}$. The central Weyl calculations give $B_*=166912$ and $B_{\rm f}=88$.
The values $F_0(g_*)(0)=162/163$ and $F_0(g_{\rm f})(0)=9/11$
distinguish the two pointed models under every constant change of scale. Multiplication of $L^{-2}g$ by
$(L^8 B_0(g))^{1/4}$ therefore gives $B_{\rm ref}^{1/4}g_{\rm ref}$.
The charts preserve the areal slices and their normals. This proves
the claimed marked limit on extraction. Every sequence of curves and
admissible late events has such an extraction with the same respective
limit, which gives uniformity on compact boxes. In particular $B_0$ is unbounded
along every such curve since $L$ tends to zero and the positive
limiting factors are bounded away from zero on $J$.
For rank, the angular logarithmic derivative of $\lambda_{\rm mod}^2$ is
$n(\cos(n\vartheta)+6/k)/\sin(n\vartheta)$ or
$n(\cos(n\vartheta)+m/2)/\sin(n\vartheta)$ on the two branches.
It never vanishes because $|6/k|>1$ and $m/2>1$. The derivative of
$F_0$ in reference time is nonzero at either model center.
The pullback identity \eqref{eq:scalar-pullback} and the exterior
product calculation in Proposition~\ref{prop:forward-rank} now give
rank two at the events, uniformly on $J$.

For the horizontal geodesics, $w\to0$ uniformly on every compact
centered time interval. Horizontality and the angular velocity
$\dd\xi/\dd s=(c/c_0)w\to0$ give the normal marking in the limit.
From the event onwards, the normalized proper-time integrand is
bounded by $C_J e^{-(s-s_{\rm ev})/2}$ by \eqref{lapse}, where
$s_{\rm ev}$ is its bounded centered time. In the decreasing case
the limit integral in reference time is $\lambda_{\rm mod}C_*$. In the
increasing case the change of time $\dd r=a(s)\dd s$ gives precisely
$\lambda_{\rm mod}\int_0^\infty e^{-mr/4}\sqrt{\cosh r}\,\dd r
=\lambda_{\rm mod} C_{\rm f}$. Dominated convergence thus removes the factor
$\lambda_{\rm mod}$ in both cases. Compactness of the angle arc gives
uniformity by the same extraction argument.
\end{proof}

\subsection{Curvature differentials throughout both transitions}
\label{sec:whole-window-rank}

For the same radial family, Yi-kun Li \cite[\S4.6, eq.~(4.15)]{YKLi} checks the two real components of the quadratic Weyl trace at a pole and uses analyticity to obtain independence on a dense open set. We now use the cubic trace as well, to establish independence at every point of the late transition intervals on the selected trajectory.

Fix an orientation and let $\mathcal W$ denote the self-dual Weyl endomorphism, with matrix $\mathcal E+\mathrm i\mathcal H_{\rm W}$ in the convention of Lemma~\ref{lem:taub-shape}. Put $I_2=\tr(\mathcal W^2)$ and $I_3=\tr(\mathcal W^3)$. The contractions preceding that lemma's center calculation give $B_0=64|I_2|^2$. On $\{I_2\ne0\}$ the speciality index is
\[
 \mathfrak S=6 I_3^2/I_2^3 .
\]
It is independent of a constant rescaling of the metric. Reversing orientation complex conjugates the traces. Baker and Campanelli introduced this index \cite{BC}, and Bini, Cherubini, Geralico and Jantzen studied its variation in the Taub and Lim solutions \cite[Appendices~B and~C]{BCGJ}. Here we use its angular derivative in the original vacuum solution.

\begin{proposition}\label{prop:whole-window-rank}
Let $H_j=\Lambda_{\rm r}^{\,j}$ as in Proposition~\ref{prop:forward-window-rate}. There is a constant $\delta>0$ such that for all sufficiently large $j$ and either $\tau_{\rm c}=\tau_j$ or $\tau_{\rm c}=\widehat\tau_j$, the following holds throughout $|\tau-\tau_{\rm c}|\le\delta H_j$ on the full three-torus. The trace $I_2$ is nonzero, and the map
\[
       (B_0,\operatorname{Re}\mathfrak S,\operatorname{Im}\mathfrak S)
\]
has differential of rank two at every point. These closed time intervals can be chosen pairwise disjoint. In particular they contain the transition intervals of half-width $S_j=\sqrt{H_j}$ in Theorem~\ref{thm}.
\end{proposition}

\begin{proof}
We compute at the spatial origin of each comparison chart, allowing its center angle $\vartheta$ to vary over the circle. Write $s=\tau-\tau_{\rm c}$ and $\psi_{\rm c}=n\vartheta$. In the increasing case use the comparison orbit $(A(s),0,0,Z(s))$ starting at the point $y_j$ of \eqref{eq:forward-arc-rate}, and put $r_j(s)=\int_0^s A(v)\,\dd v$, $A_j=A(0)$. The following constants and time coordinate specify both calculations:
\[
\begin{array}{c|c|c|c|c|c|c}
 & \sigma_{\rm m} & \kappa_{\rm m} & p_{\rm L} & \alpha_{\rm W} & \beta_{\rm W} & c_{\rm L}\\ \hline
 \tau_j &s &k &3 &2 &1 &1\\
 \widehat\tau_j &r_j(s) &1 &m/4 &d/4 &b/4 &1/A_j .
\end{array}
\]
Here $m=d+b$, and $d\le A(s)\le b$. Put $q_{\rm W}=\sqrt{\alpha_{\rm W}\beta_{\rm W}}=|\kappa_{\rm m}|/2$. Define
\[
 \begin{aligned}
 D_{\rm m}&=\cosh(\kappa_{\rm m}\sigma_{\rm m})-
        \cos\psi_{\rm c}\,\sinh(\kappa_{\rm m}\sigma_{\rm m}),&
 N_{\rm m}&=c_{\rm L}e^{-p_{\rm L}\sigma_{\rm m}}\sqrt{D_{\rm m}},\\
 t_{\rm W}&=\frac{\partial_{\sigma_{\rm m}}D_{\rm m}}{2D_{\rm m}},&
 h_{\rm W}&=-\frac{\kappa_{\rm m}\sin\psi_{\rm c}}{2D_{\rm m}} .
 \end{aligned}
\]
The comparison lapse in time $\sigma_{\rm m}$ is $N_{\rm m}$ by \eqref{limit} and the transverse coordinate change in Proposition~\ref{prop:forward-rank} applied to $y_j$. In both cases the three logarithmic scale derivatives in that frame are $(-t_{\rm W},t_{\rm W}-\alpha_{\rm W},t_{\rm W}-\beta_{\rm W})$, and the coefficient in the magnetic curl formula is $h_{\rm W}$. The increasing-family change of transverse basis is independent of $\vartheta$ and its central structure coefficient contains the signed factor $\sin\psi_{\rm c}$.

Put $\zeta_{\rm W}=t_{\rm W}+\mathrm i h_{\rm W}$. Expansion of $D_{\rm m}$ gives $t_{\rm W}^2+h_{\rm W}^2=q_{\rm W}^2$ and $\partial_{\sigma_{\rm m}} t_{\rm W}=2h_{\rm W}^2$. Multiplying the three eigenvalues of the comparison Weyl endomorphism by $N_{\rm m}^2$ gives
\begin{equation}\label{eq:weyl-roots}
 Z_1=\zeta_{\rm W}(\alpha_{\rm W}+\beta_{\rm W}-2\zeta_{\rm W}),\qquad
 Z_2=\zeta_{\rm W}(\zeta_{\rm W}-\beta_{\rm W}),\qquad
 Z_3=\zeta_{\rm W}(\zeta_{\rm W}-\alpha_{\rm W}).
\end{equation}
Dividing these expressions by $(\alpha_{\rm W}+\beta_{\rm W})^2$ gives the leading spectral polynomials in \cite[eq.~(6.1)]{YKLi}, up to permutation and the choice of orientation. The corresponding complex variable is $\zeta_{\rm W}/(\alpha_{\rm W}+\beta_{\rm W})$.
Indeed the electric formula in Lemma~\ref{lem:taub-shape} gives real parts
\[
 2\alpha_{\rm W}\beta_{\rm W}+(\alpha_{\rm W}+\beta_{\rm W})t_{\rm W}-4t_{\rm W}^2,\quad
 2t_{\rm W}^2-\beta_{\rm W} t_{\rm W}-\alpha_{\rm W}\beta_{\rm W},\quad
 2t_{\rm W}^2-\alpha_{\rm W} t_{\rm W}-\alpha_{\rm W}\beta_{\rm W} .
\]
The corresponding magnetic entries are $h_{\rm W}$ times $\alpha_{\rm W}+\beta_{\rm W}-4t_{\rm W}$, $2t_{\rm W}-\beta_{\rm W}$ and $2t_{\rm W}-\alpha_{\rm W}$. These are the imaginary parts in \eqref{eq:weyl-roots}. Equivalently one may first perform the frame computation for $0<\psi_{\rm c}<\pi$. The formulas for $I_2,I_3$ obtained by tracing the powers of \eqref{eq:weyl-roots} then extend to every real $\psi_{\rm c}$ by real analyticity of the comparison metrics, since $D_{\rm m}\ge e^{-|\kappa_{\rm m} \sigma_{\rm m}|}$. Choose the orientation of the frame accordingly. Its reversal leaves all rank statements unchanged.

Since $\alpha_{\rm W}\ne\beta_{\rm W}$, the circle $|\zeta_{\rm W}|=q_{\rm W}$ misses both $\alpha_{\rm W}$ and $\beta_{\rm W}$. The ratio
\[
 w_{\rm W}=\frac{Z_2}{Z_3}=\frac{\zeta_{\rm W}-\beta_{\rm W}}{\zeta_{\rm W}-\alpha_{\rm W}}
\]
has constant modulus $\sqrt{\beta_{\rm W}/\alpha_{\rm W}}$, by expanding the two squared moduli and using $|\zeta_{\rm W}|^2=\alpha_{\rm W}\beta_{\rm W}$. These radii are $1/\sqrt2$ and $1+\sqrt2$. Because $Z_1=-Z_2-Z_3$, we have
\[
 K_{\rm W}:=\sum_i Z_i^2=2 Z_3^2(w_{\rm W}^2+w_{\rm W}+1),\qquad
 \sum_iZ_i^3=-3 Z_3^3w_{\rm W}(w_{\rm W}+1).
\]
The roots of $w^2+w+1$ have modulus one. Thus $|K_{\rm W}|$ has a strictly positive minimum on each closed circle. The eigenvalue-ratio formula of Bini, Cherubini and Jantzen \cite[eq.~(14)]{BCJ} gives the index as the value at $w=w_{\rm W}$ of
\[
 \mathfrak s(w)=\frac{27}{4}\frac{w^2(w+1)^2}{(w^2+w+1)^3},\qquad
 \frac{\mathfrak s'(w)}{\mathfrak s(w)}
  =-\frac{(2w+1)(w-1)(w+2)}{w(w+1)(w^2+w+1)} .
\]
The second identity follows by logarithmic differentiation. Both circles miss $0,-1,-1/2,1,-2$ as well as the two poles. Also $\dd w_{\rm W}/\dd\zeta_{\rm W}=(\beta_{\rm W}-\alpha_{\rm W})/(\zeta_{\rm W}-\alpha_{\rm W})^2$. It follows by compactness that the derivative of $\mathfrak s(w_{\rm W})$ with respect to $\zeta_{\rm W}$ is bounded away from zero.

Write $B_{\rm m}=64N_{\rm m}^{-8}|K_{\rm W}|^2$ and $\mathfrak S_{\rm m}=\mathfrak s(w_{\rm W})$ for the two comparison scalars. We now differentiate in both variables, including at $\sin\psi_{\rm c}=0$. Differentiation of $D_{\rm m}$ gives
\[
 \partial_\vartheta\zeta_{\rm W}=\frac{\mathrm i n\zeta_{\rm W}}{D_{\rm m}},
 \qquad \partial_{\sigma_{\rm m}}\zeta_{\rm W}=-2\mathrm i h_{\rm W}\zeta_{\rm W},\qquad
 t_{\rm W}+h_{\rm W}\sin\psi_{\rm c}\,\sinh(\kappa_{\rm m} \sigma_{\rm m})=-\tfrac{\kappa_{\rm m}}{2}\cos\psi_{\rm c} .
\]
Since $\zeta_{\rm W}$ takes values on a circle, $\dd|K_{\rm W}|^2\wedge\dd\zeta_{\rm W}=0$. Furthermore $\partial_{\sigma_{\rm m}}\log N_{\rm m}=-p_{\rm L}+t_{\rm W}$ and $\partial_\vartheta\log N_{\rm m}=n\sin\psi_{\rm c}\,\sinh(\kappa_{\rm m} \sigma_{\rm m})/(2D_{\rm m})$. Substitution in $\dd B_{\rm m}\wedge\dd\mathfrak S_{\rm m}$ yields
\begin{equation}\label{eq:speciality-determinant}
 (\dd B_{\rm m}\wedge\dd\mathfrak S_{\rm m})(\partial_\vartheta,\partial_s)
 =-\frac{8\mathrm i n B_{\rm m}\zeta_{\rm W}}{D_{\rm m}}\,
   \frac{\dd\mathfrak S_{\rm m}}{\dd\zeta_{\rm W}}
    \bigl(p_{\rm L}+\tfrac{\kappa_{\rm m}}{2}\cos\psi_{\rm c}\bigr)\,\frac{\dd \sigma_{\rm m}}{\dd s}.
\end{equation}
Here $p_{\rm L}>|\kappa_{\rm m}|/2$ in both families, and $\dd \sigma_{\rm m}/\dd s$ is either $1$ or $A(s)\ge d$. Since $|\sigma_{\rm m}|\le\max(1,b)|s|$, the bounds on $K_{\rm W}$ and the explicit expressions for $D_{\rm m},N_{\rm m}$ give, for constants $c_1,C_1>0$, uniformly over the whole circle and in $j$,
\[
 B_{\rm m}\ge c_1e^{-C_1(1+|s|)},\qquad
 |(\dd B_{\rm m}\wedge\dd\mathfrak S_{\rm m})(\partial_\vartheta,\partial_s)|
     \ge c_1e^{-C_1(1+|s|)} .
\]

We transfer these bounds before taking any limit in the physical spacetime. Use the angle-independent crossing length $L=L_j$ or $E_j$ and the charts \eqref{eq-transition-chart}, defined using an angular lift about each center. The metric error and its derivatives through order three, including a first center-angle derivative, are at most $C\exp(-b_1H_j+C(1+|s|))$ for some $b_1>0$. For the decreasing family this is the estimate in the proof of \eqref{eq:growing-window} before the choice of window width. For the increasing family it is \eqref{eq:forward-chart-rate}. To obtain constants for the full circle, observe that the initial angular metric factor is $d_0=1$ at either crossing. Every center-angle derivative in \eqref{eq-metric-bxi}--\eqref{eq-metric-connections} differentiates trigonometric functions or powers of $D$. The trigonometric derivatives are uniformly bounded and $D^{-1}\le e^{|\rho|}$, with $|\rho|\le C|s|$ by boundedness of $a$. Integrating in $s$ thus costs at most another exponential factor. Neither argument divides by $\sin\psi_{\rm c}$. The comparison metrics and their inverses have bounds $Ce^{C(1+|s|)}$ in these charts, by their coframe formulas. The proof of \eqref{eq:alternating-rate} provides a common time domain for $|s|\le\delta H_j$ when $\delta>0$ is sufficiently small.

The inverse-matrix identity, the curvature formula and the definition of $I_2,I_3$ give the same error bound with enlarged $C$ for the traces and their first time and angle derivatives. Indeed the inverse metric is controlled whenever the product of the metric error and the comparison inverse norm is less than $1/2$, which is ensured by decreasing $\delta$. Since $|I_2|=\sqrt{B_{\rm m}}/8$ in the comparison family, its reciprocal costs at most $Ce^{C(1+|s|)}$. The corresponding rescaled physical trace stays away from zero relative to this model bound. Differentiating the quotients in $\mathfrak S$ and taking the exterior product gives an error at most $C\exp(-b_1 H_j+C(1+|s|))$ in \eqref{eq:speciality-determinant}. Choose $\delta$ smaller again so that this error is less than half its lower bound throughout the two windows. By \eqref{eq:alternating-rate} and $H_{j+1}=\Lambda_{\rm r} H_j$ we may also make the windows disjoint. On every such window the complex exterior product for the rescaled physical metric is nonzero.

At the spatial origin of the chart its physical coordinates are $(\tau_{\rm c}+s,\vartheta)$ on the quotient. There $B_0$ of the pulled-back rescaled metric equals $L^8 B_0(g)$ and its speciality index equals $\mathfrak S(g)$, with a consistent orientation. Hence differentiation with respect to $\vartheta$ is an actual spacetime derivative on the quotient, by \eqref{eq:scalar-pullback}. At least one real component of the exterior product is nonzero, which gives rank at least two. Both torus generators annihilate the scalars and are independent everywhere. This gives rank exactly two, also at the exceptional quotient angles. Since $B_0$ and $\mathfrak S$ are smooth functions of the real and imaginary parts of $I_2,I_3$ wherever $I_2\ne0$, the four components of these traces also have rank two.
\end{proof}

The role of orientation at the exceptional angles can be seen directly. Fix $\alpha_0$ with $\sin(n\alpha_0)=0$ and a point with fiber coordinates $(x_0,y_0)$ above it. The isometry
\[
 (\tau,\theta,x,y)\longmapsto(\tau,2\alpha_0-\theta,2x_0-x,2y_0-y)
\]
fixes the point and acts as minus the identity on its spatial tangent space. Indeed $D,Q$ are even about $\alpha_0$ by \eqref{circle} and \eqref{Q}. The connections $H,G$ are even by \eqref{aux} and their zero initial values. Under the displayed map the spatial one-forms in \eqref{metric} change sign. Thus every orientation-independent curvature scalar has zero spatial differential at the fixed point. The imaginary part of the speciality index is a pseudoscalar. Its sign changes under reflection, and its differential supplies the transverse direction detected by \eqref{eq:speciality-determinant} there.

The two scalars $A_0,B_0$ suffice at the marked transition centers but their differentials can become dependent inside a transition. For instance, on the decreasing reference metric the real part of $\sum_i Z_i^2$ obtained from \eqref{eq:weyl-roots} is $-4+108t_{\rm W}-68t_{\rm W}^2-72t_{\rm W}^3+48t_{\rm W}^4$. Its values at $t_{\rm W}=0,1/2$ are $-4,27$. On the reference geodesic of the original solution these opposite signs persist at the corresponding two fixed centered times for every sufficiently late decreasing passage, by \eqref{quant} and \eqref{eq:observer-angle}. Thus $W_{\rm K}$ has a zero between them. At such a zero $\dd(B_0-A_0)=\dd(W_{\rm K}^2)=0$. Proposition~\ref{prop:whole-window-rank} still applies there.

Finally consider the one geodesic $\gamma=\gamma_{\theta_*}$ fixed in Section~\ref{sec:observer}. On both sequences the comparison metrics describe pointed limits along this same curve. The rank statement applies to all their original transition intervals. On every fixed core $|\tau-\tau_{\rm c}|\le S$ around either type of crossing the spatial-curvature source itself stays positive uniformly in $j$ on a fixed compact angular neighborhood of $\theta_*$. Indeed $Y_{\rm curv}^2/a^2=\operatorname{sech}^2(\rho-\eta(\theta))$ there by \eqref{eq:two-passage-forcing}. The angle stays away from the exceptional set, $\rho(\tau_{\rm c})=0$ and $|\partial_\tau\rho|=|a|$ is bounded. The comparison states also give a positive lower bound for $|a|$ on each fixed core. Formula \eqref{eq:two-passage-total} gives the limiting integrated curvature contribution on each full passage. The distinct endpoint Kasner triples and the pointed Bianchi II limits on $\gamma$ therefore occur within the regions of rank two. The rank statement on the full torus makes no claim about the transition type of the exceptional geodesics.

Proposition~\ref{prop:whole-window-rank} gives the pointwise assertion in part~(3) of Theorem~\ref{thm}. The local Killing algebra was determined above, and Proposition~\ref{prop:causal-centers} gives part~(4). This completes the proof of Theorem~\ref{thm}.

\subsection{A scalar measuring the failure of local spatial homogeneity}
\label{sec:inhom-rate}

On $\{B_0>0\}$ write $\langle\ ,\ \rangle_g$ for the inverse metric
on covectors. Define the dimensionless scalar
\[
 \mathcal J=
 \frac{\langle\dd B_0,\dd F_0\rangle_g^2
 -\langle\dd B_0,\dd B_0\rangle_g
  \langle\dd F_0,\dd F_0\rangle_g}{B_0^{5/2}} .
\]
It vanishes wherever the two curvature differentials are linearly
dependent. Since the scalars are invariant under the torus action,
their gradients are determined by the Lorentzian quotient metric.
Thus $\mathcal J$ is strictly positive wherever the two differentials
are independent.
Abdelqader and Lake \cite[eq.~(9)]{AL} used a normalized Gram determinant of $\dd W_{\rm K}$ and $\dd W_{\rm P}$ in Kerr. Page and Shoom \cite[eqs.~(11)--(13)]{PS} expressed the construction in terms of exterior products. The relation here is
\[
 \dd B_0\wedge\dd F_0
 =\frac{4W_{\rm K}W_{\rm P}}{B_0}\,\dd W_{\rm K}\wedge\dd W_{\rm P}.
\]
We take the negative of the Gram determinant because the orbit space is Lorentzian.

\begin{corollary}\label{cor:rank-rate}
At the decreasing and increasing zeros of $\rho$ on the reference
geodesic, respectively,
\[
 \frac{a^2\mathcal J}{n^2c^2}\longrightarrow
 \frac{576\,(\partial_s F_0(g_*)(0))^2}{\sqrt{B_*}},\qquad
 \frac{a^2\mathcal J}{n^2c^2}\longrightarrow
 \frac{4m^2\,(\partial_r F_0(g_{\rm f})(0))^2}{\sqrt{B_{\rm f}}}.
\]
In particular each limit is finite and strictly positive.
\end{corollary}

\begin{proof}
The inverse quotient metric in $(\tau,\theta)$ has diagonal entries
$-N^{-2},c^2N^{-2}$. Expanding its two-by-two Gram determinant gives
\[
 \frac{\mathcal J}{c^2}=
 \frac{(\partial_\theta B_0\,\partial_\tau F_0-
         \partial_\tau B_0\,\partial_\theta F_0)^2}{N^4 B_0^{5/2}}.
\]
At a zero of $\rho$, $N=L$ where $L=L_j$ or $E_j$, independent of
the angle of the center. Replace $B_0$ by $\widetilde B=L^8B_0$ in
this fraction, keeping $L$ fixed in the derivatives. The factor
$N^4$ then cancels at that event. Under the homothety in
Proposition~\ref{prop:causal-centers}, $\widetilde B$ tends to
$\lambda_{\rm mod}^{-8}B_0(g_{\rm ref})$ and $F_0$ tends to
$F_0(g_{\rm ref})$ with first derivatives in time and center angle.
At $\theta_*=\pi/(2n)$ the angular derivative of $\log \lambda_{\rm mod}$
equals $3n/k$ or $mn/4$, respectively. The derivative of reference
time with respect to $\tau$ equals $1$ or $a_0$ at the corresponding
limit center. Terms involving the angular derivative of reference
time cancel in the determinant. The limiting determinant is therefore
$-8(3n/k)B_*\,\partial_s F_0(g_*)(0)$ or
$-2mn\,a_0^9 B_{\rm f}\,\partial_r F_0(g_{\rm f})(0)$.
Since $a\to k$ or $a\to a_0$ on the respective extractions,
substitution yields the two constants in the statement. The latter
constant is independent of $a_0$, so the full sequences converge.
\end{proof}

The strength of the rank test in Proposition~\ref{prop:whole-window-rank} can also be measured on a fixed interval about either crossing. For a real invariant $f$ define
\[
 \mathcal J[f]=
 \frac{\langle\dd B_0,\dd f\rangle_g^2-
       \langle\dd B_0,\dd B_0\rangle_g\langle\dd f,\dd f\rangle_g}
      {B_0^{5/2}},
 \qquad
 \mathcal J_{\rm W}=\mathcal J[\operatorname{Re}\mathfrak S]
                   +\mathcal J[\operatorname{Im}\mathfrak S].
\]
This sum is orientation independent and is strictly positive throughout the windows in Proposition~\ref{prop:whole-window-rank} by the quotient Gram determinant. For every fixed $S>0$ there are $0<l_S<u_S$ such that on both families, on the whole torus and for $|\tau-\tau_{\rm c}|\le S$, one has
\[
 l_S c(\tau)^2\le\mathcal J_{\rm W}\le u_S c(\tau)^2
\]
for all sufficiently large $j$. Indeed, with $\widetilde B=L^8B_0$ and the appropriate crossing length $L$ fixed in both derivatives, the quotient Gram determinant above gives
\[
 \frac{\mathcal J_{\rm W}}{c^2}=
 \left(\frac L N\right)^4
 \frac{|(\dd\widetilde B\wedge\dd\mathfrak S)
              (\partial_\theta,\partial_\tau)|^2}{\widetilde B^{5/2}} .
\]
On these fixed intervals $N/L$, $\widetilde B$ and the modulus in the numerator have upper and strictly positive lower bounds independent of $j$ and of angle, by the lapse comparison and \eqref{eq:speciality-determinant}. Thus $\mathcal J_{\rm W}$ detects the inhomogeneity at each finite transition, and its decay as $c\to0$ agrees with the homogeneous pointed limits.

\subsection{Marking the transition by a spacetime scalar}

On the open set $B_0>0$ define the normalized Weyl contraction
\[
 H_{\rm W}=\frac{W_{\rm K}}{\sqrt{B_0}} .
\]
This scalar is independent of orientation and constant changes of length
unit. Its measurement uses the spacetime curvature alone.
Where $\operatorname{Im} I_2\ne0$, the ratio $A=-\operatorname{Re} I_2/|\operatorname{Im} I_2|$ of \cite[eq.~(4.8)]{YKLi} gives $H_{\rm W}=-A/\sqrt{1+A^2}$. In particular the threshold $A=1/(9\sqrt2)$ used at length maxima in \cite[Corollary~9, eq.~(6.8)]{YKLi} corresponds to $H_{\rm W}=-1/\sqrt{163}$. We prove uniqueness of the upward crossing on the following windows.

\begin{corollary}\label{cor:weyl-clock}
For the family of observers of Corollary~\ref{cor:phase-observers}, take
the logarithmic half-widths $S_j=\Lambda_{\rm r}^{j/2}$ of
\eqref{eq:growing-window} about the selected passages at $\mathsf e(k)$.
On each sufficiently late window $H_{\rm W}$ crosses $-1/\sqrt{163}$ exactly once
with positive derivative in proper time directed towards the past.
Write $\tau_j+\widetilde s_{j,\alpha_\infty}$ for this time and
$\widetilde T_{j,\alpha_\infty}$ for the remaining proper time there.
Uniformly on $J$, with $\delta_j=|a_j-k|+c_j+z_j$,
\[
 \widetilde s_{j,\alpha_\infty}
       =s_0(\alpha_\infty)+O_J(\delta_j),\qquad
 \frac{\widetilde T_{j,\alpha_\infty}}{T_{j,\alpha_\infty}}
       =1+O_J(\delta_j).
\]
The differentials of $H_{\rm W}$ and $B_0$ are independent at these
events. Rescaling by $\widetilde T_{j,\alpha_\infty}$ gives the marked
limit $(C_*^{-2}g_*,0)$. These windows may be centered at the upward crossings themselves.
The uniqueness concerns upward crossings on these windows of the selected
$k$-family.
\end{corollary}

\begin{proof}
We first count the crossings on the entire reference solution.
Put $t=D_*'/(2D_*)=\sqrt{2}\tanh(\sqrt{8}\,s)$, so that $t'=4-2t^2>0$.
In the calculation of Lemma~\ref{lem:taub-shape}, write
$\sum_i Z_i^2=x+\mathrm i y$ and choose the magnetic sign used there.
Substituting $\lambda_i'=(-t,t-2,t-1)_i$ gives
\[
 \begin{split}
 x&=-4+108t-68t^2-72t^3+48t^4,\\
 y&=\sqrt{2-t^2}\,(36-20t-72t^2+48t^3).
 \end{split}
\]
Indeed the real parts of $Z_i$ are $4+3t-4t^2,-2-t+2t^2,-2-2t+2t^2$,
and their imaginary parts are $\sqrt{2-t^2}$ times $3-4t,2t-1,2t-2$.
Thus $H_{\rm W}=x/\sqrt{x^2+y^2}$ and $F_0=1-H_{\rm W}^2$.
Multiplying $F_0-162/163$ by $163(x^2+y^2)$ gives
\[
 \begin{split}
 y^2-162x^2&=16t\,q_7(t),\\
 q_7(t)&=8568-124285t+143766t^2+115241t^3\\
       &\hspace{1.4em}{}-205380t^4+13692t^5+70416t^6-23472t^7 .
 \end{split}
\]
We count roots exactly by Sturm's theorem \cite{Sturm}, using the sequence
$q_7,q_7',-\operatorname{rem}(q_7,q_7'),\ldots$. Its last member is a
nonzero constant. The variation counts at $-1415/1000$ and $1415/1000$
are $6$ and $1$, respectively. The five isolating intervals below give
all intervening drops; the last column encloses $x$ on each interval.
\[
 \begin{array}{rrcc}
 1000t_{\rm left}&1000t_{\rm right}&
     (V_{\rm left},V_{\rm right})&x\\ \hline
 -1240&-1235&(6,5)&(6,9)\\
 -1202&-1198&(5,4)&(-9,-6)\\
    75&   77&(4,3)&(3,4)\\
  1315& 1319&(3,2)&(1/5,1/4)\\
  1345& 1348&(2,1)&(7/50,4/25)
 \end{array}
\]
The last column follows by bounding the five Bernstein coefficients
of $x$ on each interval. After scaling the interval to $[0,1]$, the Bernstein basis functions are nonnegative and sum to one, so the minimum and maximum coefficients enclose the range \cite{CS}. Since $q_7(0)=8568$, the additional root $0$
is simple as well. A separate expansion gives
\[
 x^2+y^2=2608-3744t+1344t^2
        =\tfrac47+1344(t-\tfrac{39}{28})^2 .
\]
In particular $B_0>0$ throughout the model. At the six simple roots in increasing order the signs of the
derivative of $F_0$ alternate as $+,-,+,-,+,-$, since the third root is
$0$ and $F_0'(0)>0$. Only the second and third roots have $x<0$.
At either root $F_0'=-2H_{\rm W}H_{\rm W}'$ has the sign of
$H_{\rm W}'$. Hence the negative level of $H_{\rm W}$ is crossed twice,
first downwards and then upwards at $s=0$. For comparison the level of
$F_0$ alone has three upward crossings.

Set $u=\tau-\tau_j-s_0(\alpha_\infty)$. On each fixed compact
$u$-interval, \eqref{quant}, \eqref{eq:scalar-pullback} and the
homothety in Lemma~\ref{lem:actual-weyl-rank} give
\[
 H_{\rm W}(g)(\gamma_{\alpha_\infty}(\tau))
       =H_{\rm W}(g_*)(u)+O_{C^1,J}(\delta_j).
\]
Here the derivative is taken in $u$. The denominator of the normalized
scalar in the rescaled metrics is bounded below on each such compact
set, uniformly on $J$. In evaluating the field at the moving angle we
used $|\theta-\alpha_\infty|+|\dot\theta|=O_J(c_j^2)$ on that set and
the center-angle derivative estimate in \eqref{quant}. The compact
interval may be enlarged to contain both model roots in its interior.
Choose disjoint neighborhoods of these roots on which their respective
derivatives are bounded away from zero and retain their signs. Outside
these neighborhoods the model values on the compact interval have a
positive distance from the level. Uniform $C^1$ convergence therefore
gives one root of each sign there for every sufficiently large $j$,
uniformly on $J$. The mean value theorem gives $|u|=O_J(\delta_j)$
at the upward root. The lapse times $\sqrt{1-w^2}$ is positive, so
changing from $\tau$ to elapsed proper time towards the past preserves
the crossing direction.

By \eqref{eq:phase-root-location} the new event differs from
$p_{j,\alpha_\infty}$ by $O_J(\delta_j)$ in logarithmic time.
The lapse is $O_J(L_j)$ on the intervening interval, and
\eqref{eq:phase-length} bounds $T_{j,\alpha_\infty}/L_j$ away from zero
uniformly. This gives the asserted relative proper-time estimate. The
vanishing time shift in the crossing charts gives the same smooth marked
limit, with $\widetilde T_{j,\alpha_\infty}/L_j\to\mu(\alpha_\infty)C_*$
uniformly. The events belong to the rank region in
Corollary~\ref{cor:phase-observers}; there
$\dd F_0=-2H_{\rm W}\dd H_{\rm W}$ and $H_{\rm W}\ne0$ at the event.

It remains to exclude additional crossings near the ends of the specified
growing windows. At $t=\pm\sqrt2$ we have $x=52\mp36\sqrt2>0$, $y=0$.
Together with the simple-root calculation this gives
$\min_{[-\sqrt2,\sqrt2]}(x^2+y^2)>0$ and
$H_{\rm W}(g_*)(s)\to1$ as $s\to\pm\infty$. For $\vartheta\in J'$ as
in Corollary~\ref{cor:phase-observers}, the exact homothety gives
\[
 B_0(g_\vartheta)(s)
   =64\mu(\vartheta)^{-8}N_{\theta_*}(s-s_0(\vartheta))^{-8}(x^2+y^2),
\]
where $t$ is evaluated at $s-s_0(\vartheta)$. In particular this
denominator is bounded below by $c_J e^{-C_J M S_j}$ on $|s|\le M S_j$
for any fixed $M>1$. The entries of $g_\vartheta$, their derivatives
through second order and the inverse metric on a fixed spatial box are
bounded above in absolute value by $C_J e^{C_J M S_j}$ by \eqref{limit}.
The metric error in \eqref{eq:growing-window} is
$O(e^{-b_{\rm r}\Lambda_{\rm r}^j})$ in $C^2$. The inverse-matrix identity transfers
this bound to the inverse up to a factor $C_J e^{C_J M S_j}$.
Contraction of the curvature and division by $\sqrt{B_0}$ cost at most
another factor of this form. Since $S_j=\Lambda_{\rm r}^{j/2}$, this gives,
uniformly for $\vartheta\in J'$ and $|s|\le M S_j$,
\[
 H_{\rm W}(g)(\tau_j+s,\vartheta)
       =H_{\rm W}(g_*)(s-s_0(\vartheta))+o(1).
\]
All the observers stay in $J'$ there on a common tail. The shifts
$s_0(\vartheta)$ are bounded on $J'$, so outside a fixed central
interval the right side is positive for all sufficiently large $j$.
Only the two roots already found on the compact interval can occur.
The new centers have bounded shifts from $\tau_j$, so windows of radius
$S_j$ about them lie in $|s|\le M S_j$ and retain the disjointness from
\eqref{eq:growing-window}. This argument makes no count over an entire
circuit of the heteroclinic cycle.
\end{proof}

\section{Recurrent spikes and the past boundary}\label{sec:spike-past}

\subsection{Timelike geodesics at the exceptional angles}
\label{sec:axial-limits}

Yi-kun Li \cite[\S6.12]{YKLi} analyzes the tidal record of the two polar geodesics for one winding. We determine the full pointed metric at the exceptional angles and compare it with the explicit Gowdy spike solution.

Fix $\alpha\in\mathcal Z_n$ and put $\sigma=\cos(n\alpha)\in\{1,-1\}$.
The curve $\gamma_\alpha$ with $\theta=\alpha$ and $x,y$ constant is a
horizontal timelike geodesic after proper-time parametrization.
Indeed $\partial_\theta D=0$ on this line, so the normal to the areal
slices has vanishing acceleration there by \eqref{quotient}. Write
$T(\tau)=\int_\tau^\infty N(t,\alpha)\,\dd t$ for its remaining proper
time in the areal region. At a fixed angle, the differential bound
in the proof of \eqref{lapse} uses only $|\partial_\rho\log D|\le1$.
Integrating it with \eqref{avg} gives
\begin{equation}\label{eq:axial-lapse}
 N(\tau+s,\alpha)\le C e^{-s/2}N(\tau,\alpha),\qquad s\ge0.
\end{equation}
In particular $T$ is finite.

Use the variables
\[
 A=\sigma a,\qquad t=\sigma\rho,\qquad
 w=nc e^t,\qquad \widetilde w=nc e^{-t}.
\]
Here $w$ is the active polynomial coordinate along the chosen connection. Thus $w=u$ for $\sigma=1$ and $w=v$ for $\sigma=-1$.
We call the open connection with $w>0$ the matching connection for
$\alpha$. Set $q=b-1=1+2\sqrt2$ for $\sigma=1$ and
$q=-k-1=2\sqrt2-1$ for $\sigma=-1$. In each sufficiently late circuit
choose the time $\tau_j^\sigma$ where $A=1$ near the midpoint of the
matching connection. This midpoint has $w=2q$, and the intersection is
transverse since $\dot A=-w^2/4$ there. The convergence on the finite
connecting flight in Proposition~\ref{prop:positive-cycle} and
transversality give existence and uniqueness in a fixed neighborhood
of the midpoint. Successive such centers have time separation tending
to infinity, since the intervening passages approach and leave an
equilibrium along distinct connections.

\begin{proposition}\label{prop:axial-model}
At the events $\gamma_\alpha(\tau_j^\sigma)$, rescaling by the inverse
square of the lapse gives smooth pointed convergence on compact sets to
\begin{equation}\label{eq:axial-model}
 g_{{\rm sp},q}
 =F_q\bigl[P_q^2(-e^{-2s}\dd s^2+\dd\xi^2)+e^{-2s}\dd Y^2\bigr]
    +F_q^{-1}(\dd X+B_q\dd Y)^2 ,
\end{equation}
where
\begin{align*}
 A(s)&=1-q\tanh(qs),&
 P_q(s)&=e^{-(1+q^2)s/4}\sqrt{\cosh(qs)},\\
 F_q(s,\xi)&=e^{-s}\cosh(qs)+q^2e^s\operatorname{sech}(qs)\xi^2,&
 B_q(s,\xi)&=\tfrac q2(e^{-2s}-1)-q A(s)\xi^2 .
\end{align*}
The marking is the past-directed unit normal at the origin. Rescaling
instead by $T(\tau_j^\sigma)^{-2}$ gives the marked limit
$C_q^{-2}g_{{\rm sp},q}$, where
\begin{equation}\label{eq:axial-time-constant}
 \lambda_q=\frac{q^2+7}{4},\qquad
 C_q=\frac{\lambda_q}{\lambda_q^2-q^2}.
\end{equation}
Along the axial geodesic of this metric the unordered generalized
Kasner spectrum tends at both ends to $p^+$ if $\sigma=1$, and to
$p^-$ if $\sigma=-1$, with the notation of \eqref{kasner}. The
spectrum at $s=0$ differs from this common end spectrum. On some
pairwise disjoint windows of half-width tending to infinity about
$\tau_j^\sigma$, the two endpoint spectra of the original axial
geodesic converge to that same triple.
\end{proposition}

\begin{proof}
Use \eqref{eq-transition-chart} at $(\tau_0,\alpha)$ with
$d_0=e^{-t_0}$. These maps are embeddings on compact boxes by the
same bounds on $E_0d_0,E_0/R_0,c_0$ proved after
\eqref{eq-metric-connections}, which hold for every angle.
Let $f(s)=t(\tau_0+s)-t_0$, $\delta=nc_0\xi$ and
$\operatorname{sinc}(x)=\sin(x)/x$ with value one at zero. The exact
angular formula and \eqref{eq-metric-bxi}--\eqref{eq-metric-bs} give
\begin{align}
 \frac D{d_0}
 &=e^{-f}\cos^2(\delta/2)
   +\frac{w_0^2\xi^2}{4}e^f\operatorname{sinc}^2(\delta/2),
 \label{eq:axial-angular}\\
 \partial_\xi\mathcal B
 &=-A e^{-s}\mathcal C^{-1} w_0\xi\operatorname{sinc}(\delta),
 \notag\\
 \partial_s\mathcal B(s,0)
 &=-\tfrac12e^{-s}\mathcal C
                  (w_0-\widetilde w_0e^{-2f}). \notag
\end{align}
For the last identity, at $\theta=\alpha$ the expression in parentheses
in \eqref{eq-metric-bs} is $(1-e^{-2t})/2$. In particular these
formulas cover both signs of the exceptional angle.

At the selected centers the polynomial state converges, in the
$(A,w,\widetilde w,z)$ variables, to $(1,2q,0,0)$. The translated
solutions therefore converge smoothly on each compact time interval.
The limiting equations $A'=-w^2/4$, $w'=(A-1)w$ give the displayed
$A(s)$ and $w=2q\operatorname{sech}(qs)$. Accordingly
\[
 e^f\longrightarrow e^s\operatorname{sech}(qs),\quad \mathcal C\longrightarrow e^{-s},
 \quad (\log\mathcal P)'\longrightarrow-\tfrac14(A^2+w^2/4).
\]
Integration with $\mathcal P(0)=1$ yields $\mathcal P\to P_q$.
Integration first on $\xi=0$ and then in $\xi$ in the last two angular identities gives $\mathcal B\to B_q$. The normalized
connections $\mathcal H,\mathcal G$ tend smoothly to zero by
\eqref{eq-metric-connections}, since $z_0\to0$ and
$\mathcal Z$ is bounded with all derivatives on compact time intervals.
All these limits hold with all derivatives on compact boxes by the
exact formulas, smooth ODE dependence and $c_0\to0$.
Equation~\eqref{eq-normalized-four-metric} now gives
\eqref{eq:axial-model} with normalization $E_0^2d_0=N(\tau_0,\alpha)^2$.
In particular this limit is vacuum. The spatial coordinates of the
marked geodesic are identically zero, and its lapse is one at $s=0$.
Its limiting lapse at all $s$ is
\[
 e^{-s}P_q(s)\sqrt{F_q(s,0)}=e^{-\lambda_qs}\cosh(qs).
\]
Since $\lambda_q-q=((q-2)^2+3)/4>0$, integration on $s\ge0$
and dominated convergence using \eqref{eq:axial-lapse} give
$T(\tau_j^\sigma)/N(\tau_j^\sigma,\alpha)\to C_q$.

For the spectral computation order the axes as $(X,\xi,Y)$ in the
orthonormal coframe used after Corollary~\ref{cor:gap-kasner}.
On the symmetry line $D_\rho/D=-\sigma$, so that
$h_0=-A/2$ and $j_0=-(w-\widetilde w)/2$ in the matrix of
$N h^{-1}\mathsf K$ computed there. At a limiting equilibrium
$a=\chi$, put $A_*=\sigma\chi$. The limiting trace-normalized
eigenvalues, in this order, are
\begin{equation}\label{eq:axial-kasner-vector}
 \frac{(A_*/2,\,-A_*^2/4-A_*/2,\,-1-A_*/2)}
      {-1-A_*^2/4-A_*/2}.
\end{equation}
On the matching connection $A_*$ tends to $1+q$ and $1-q$ at the
incoming and outgoing ends, respectively. For $\sigma=1$,
\eqref{eq:axial-kasner-vector} gives $(p^+_3,p^+_1,p^+_2)$ at
$b$ and $(p^+_1,p^+_2,p^+_3)$ at $k$. For $\sigma=-1$ it gives
$(p^-_1,p^-_2,p^-_3)$ at $k$ and $(p^-_3,p^-_1,p^-_2)$ at $d$.
At the midpoint, $\xi$ is an eigenvector with normalized eigenvalue
$(q^2+3)/(q^2+7)$. For $\sigma=1$ this belongs to $(4/5,5/6)$,
which contains no entry of $p^+$. For $\sigma=-1$ it belongs to
$(3/5,5/8)$, which contains no entry of $p^-$. These inequalities
follow directly from \eqref{kasner}. The trace times the lapse on
the original axis is
\[
 -\tfrac34-\tfrac14(A+1)^2
          -\tfrac14\bigl(z^2+(w-\widetilde w)^2/4\bigr).
\]
It is bounded away from zero. Smooth convergence at each fixed
$s=\pm S$ transfers the model endpoint spectra to the iterated
limit $j\to\infty$, $S\to\infty$. Choosing $S$ to increase
sufficiently slowly with $j$ and less than one third of either
neighboring center gap gives the asserted disjoint windows.
\end{proof}

To identify the limit in the Gowdy literature, put
$f=q e^s\operatorname{sech}(qs)\xi$. In Gowdy areal coordinates with
$\tau=s$, base coordinate $\xi$ and orbit coordinates $(-X,Y)$,
\eqref{eq:axial-model} has the orbit functions and lapse function
\[
 \begin{aligned}
 P_{\rm G}&=2s-\log\cosh(qs)-\log(1+f^2),\\
 Q_{\rm G}&=-B_q,\qquad
 \lambda_{\rm G}=4\log\cosh(qs)+2\log(1+f^2)-(q^2+4)s .
 \end{aligned}
\]
Indeed $e^{P_{\rm G}-s}=F_q^{-1}$ and
$e^{(\lambda_{\rm G}-3s)/2}=e^{-2s}F_qP_q^2$.
These are Lim's first-order spike functions \cite[eqs.~(33)--(35)]{LimSpike}.
We use the correction to his equation~(34) given by Lim, Andersson, Garfinkle and Pretorius
\cite[Appendix~A, eqs.~(A3)--(A6)]{LAGP}, which removes the factor~$4$ in the expression for $Q_{\rm G}$.
In those formulas $w=q$, $Q_0=1/2$, $Q_2=q/2$,
$(E^1{}_1)_0=2$, and the translations and additive lapse constant
are zero. Both values of $q$ exceed one and give transient spikes in
the terminology of \cite[\S5.1]{LimSpike}.
The equality of the unordered endpoint spectra also has a description in terms of the spike map of Heinzle, Uggla and Lim \cite{HUL}. For a high-velocity spike the map applies the BKL map twice \cite[\S2.3]{HUspike}. Each of the two Kasner parameters $\sqrt2$ and $1+\sqrt2$ in \eqref{kasner} is therefore fixed by the spike map.

\begin{corollary}\label{cor:axial-between}
On the fixed geodesic $\gamma_\alpha$, if the distance of a sequence
of times from $\{\tau_j^\sigma\}$ tends to infinity, every subsequential
limit supplied by the lapse-normalized charts is Kasner with unordered
spectrum $p^\sigma$, where $p^\sigma=p^+$ for $\sigma=1$ and $p^-$
for $\sigma=-1$. This includes the opposite open connection and the
entire closed $z$-connection. At bounded distance from the selected
centers the subsequential charts are recentered constant multiples of
\eqref{eq:axial-model}.
\end{corollary}

\begin{proof}
Extract a convergent polynomial state on the cycle. If its $w$ were
positive, its complete orbit on the open matching connection would
meet the transverse midpoint section in finite translated time.
Continuous dependence and transversality would then place a selected
center a bounded time away. Consequently $w_0\to0$, and
\eqref{eq:axial-angular} gives $D/d_0\to e^{-f_\infty}$, depending only
on time. Here $f_\infty$ is the compact-interval limit of
$\int_0^s A(\tau_0+r)\,\dd r$. The same identities give a time-dependent
limit of $\mathcal B$, since $\partial_\xi\mathcal B\to0$ while
$\partial_s\mathcal B(s,0)$ converges smoothly.
The equations for $\mathcal C,\mathcal P,\mathcal H,\mathcal G$
then give time-dependent limits for all remaining coefficients.
Thus the limit has flat homogeneous spatial slices, zero shift,
time-dependent lapse, and nonzero mean curvature by the trace bound
above. The vacuum Bianchi I evolution used in the proof of
Corollary~\ref{cor:gap-kasner} makes it a Kasner metric with constant
unordered exponents. Evaluate them at an endpoint of the limiting
connection, or at the equilibrium itself. In addition to the four
values already computed, \eqref{eq:axial-kasner-vector} gives
$(p^+_3,p^+_2,p^+_1)$ at $d$ for $\sigma=1$ and
$(p^-_3,p^-_2,p^-_1)$ at $b$ for $\sigma=-1$. These exhaust the cycle.
For bounded distances extract a convergent time difference. Recentring
the charts in Proposition~\ref{prop:axial-model} at that time changes
the spatial coordinates by a smooth spatial change of variables and the
length by the limiting lapse there. This gives the last assertion.
\end{proof}

\subsection{Four-dimensional curvature at a spike center}
\label{sec:spike-curvature}

Rendall and Weaver \cite[\S3]{RW} used spatial variation of the blow-up rate of the Kretschmann scalar to distinguish true Gowdy spikes from coordinate effects. Lim \cite[\S5.2]{LimSpike} compared the Weyl invariants of true and false spikes. For the transient limits above we test the differentials of the invariants at the spike center.

\begin{lemma}\label{lem:spike-rank}
At the origin of \eqref{eq:axial-model}, $\dd W_{\rm P}$ is spacelike and
$\dd W_{\rm K}\wedge\dd W_{\rm P}\ne0$. Here $W_{\rm P}$ is defined using a local
orientation. Its gradient norm is independent of that choice. These
two properties also hold in the original metric at all sufficiently
late centers on each $\gamma_\alpha$ with $\alpha\in\mathcal Z_n$.
\end{lemma}

\begin{proof}
Reflection of $\xi$ is an orientation-reversing isometry of the model.
The functions $W_{\rm K}$ and $W_{\rm P}$ are even and odd in $\xi$,
respectively, and independent of $X,Y$. In particular
$W_{\rm P}=\partial_sW_{\rm P}=\partial_\xi W_{\rm K}=0$ at the
origin. The remaining values there are
\begin{align}
 W_{\rm K}
 &=\tfrac14(63+67q^2+61q^4+q^6), \notag\\
 \partial_s W_{\rm K}
 &=\tfrac14(441+328q^2+326q^4+56q^6+q^8),\label{eq:spike-weyl}\\
 |\partial_\xi W_{\rm P}|
 &=90q+109q^3+88q^5+q^7 .\notag
\end{align}
We give the coordinate calculation. Set $h_q=(1+q^2)/2$. Modulo terms of total degree at least four in $(s,\xi)$, the coefficients of the metric are
\begin{align*}
 F_q&=1-s+(1+q^2)s^2/2-(1+3q^2)s^3/6
            +q^2(1+s)\xi^2,\\
 P_q^2&=1-h_qs+(h_q^2+q^2)s^2/2
                  -(h_q^3+3h_q q^2)s^3/6,\\
 B_q&=-qs+qs^2-2qs^3/3-q\xi^2+q^3s\xi^2 .
\end{align*}
In coordinates $(s,X,\xi,Y)$ the inverse metric has diagonal entries
$-e^{2s}/(F_qP_q^2)$, $F_q+B_q^2e^{2s}/F_q$, $1/(F_qP_q^2)$
and $e^{2s}/F_q$. Its sole off-diagonal pair has entry
$g^{XY}=-B_qe^{2s}/F_q$, and the volume density is
$e^{-2s}F_qP_q^2$.
For clarity, the component operations on these Taylor polynomials are
\[
 \begin{aligned}
 \Gamma^a{}_{bc}&=\tfrac12 g^{ae}
        (\partial_b g_{ec}+\partial_c g_{eb}-\partial_e g_{bc}),\\
 R^a{}_{bcd}&=\partial_c \Gamma^a{}_{db}-\partial_d \Gamma^a{}_{cb}
                    +\Gamma^a{}_{ce}\Gamma^e{}_{db}-\Gamma^a{}_{de}\Gamma^e{}_{cb}.
 \end{aligned}
\]
Retain terms of degree at most one after forming $R$. Lowering the first
index and contracting $R_{abcd}R^{abcd}$ gives the first two entries
of \eqref{eq:spike-weyl}. For the third, sum
$R_{abij}R_{cd}{}^{ij}$ with alternating sign over permutations
$(a,b,c,d)$ of the four coordinates and divide by twice the volume
density. The coefficient of $\xi$ has the absolute value in
\eqref{eq:spike-weyl}. These contractions use $\Ric=0$, established
by smooth convergence. The three-jet suffices since each displayed
curvature derivative uses at most three metric derivatives.

At the origin $g^{\xi\xi}=1$, so
$g^{-1}(\dd W_{\rm P},\dd W_{\rm P})=(\partial_\xi W_{\rm P})^2>0$.
In a locally spatially homogeneous region the connected local spatial
isometries preserve a choice of orientation. There $W_{\rm P}$ is
constant on spacelike three-dimensional orbits, and its gradient has
nonpositive squared norm. The strict inequality excludes such a
neighborhood. Smooth convergence through order three transfers it and
the nonzero exterior product to the rescaled original metrics.
A constant change of length or reversal of orientation preserves both
conclusions. On the connected model the exterior product is analytic.
Its vanishing on any open set would force it to vanish at the origin.
Consequently no open subset of the limiting spacetime is locally
spatially homogeneous.
\end{proof}

In particular \eqref{eq:spike-weyl} and Proposition~\ref{prop:axial-model}
give $N(\tau_j^\sigma,\alpha)^4W_{\rm K}(g)\to W_{\rm K}(g_{{\rm sp},q})(0)>0$
on $\gamma_\alpha$. The divergence of $W_{\rm K}$ rules out a regular
endpoint of this geodesic at its finite past proper time.

\subsection{Causal curves with an exceptional limiting angle}
\label{sec:exceptional-curves}

Fix $\alpha\in\mathcal Z_n$ and put $\sigma=\cos(n\alpha)\in\{-1,1\}$.
Write $w_\sigma$ for the coordinate denoted by $w$ on the matching connection. On the angular lift centered at $\alpha$, set
\[
 t=\tan\frac{n(\theta-\alpha)}2,\qquad
 \upsilon=e^{\sigma\rho}t,\qquad w_\sigma=nc e^{\sigma\rho},\qquad
 B=nc\sinh\rho,\qquad L=nc/D .
\]
Thus $w_+=u$, $w_-=v$ and $B=(u-v)/2$. The variable $\upsilon$ resolves angles of order
$e^{-\sigma\rho}$ at the corresponding axis. Directly from \eqref{circle},
with $d_1=D_\rho/D$ and $e_1=\sin(n\theta)/D$, we have
\begin{equation}\label{eq:exceptional-half-angle}
 D=e^{-\sigma\rho}\frac{1+\upsilon^2}{1+t^2},\qquad
 L=w_\sigma\frac{1+t^2}{1+\upsilon^2},\qquad
 d_1=\sigma\frac{\upsilon^2-1}{1+\upsilon^2},\qquad
 e_1=\frac{2\sigma\upsilon}{1+\upsilon^2}.
\end{equation}
The optical estimate \eqref{light} gives $|\theta-\alpha|\le Cc$ and
$|\upsilon|\le C w_\sigma$ for every causal curve with this limiting angle,
with fixed constants on a common late tail.

\begin{proposition}\label{prop:exceptional-spatial-ricci}
Let $h$ be the areal slice metric. There are constants $0<C_1<C_2$
such that on every sufficiently late portion of every such curve
\begin{equation}\label{eq:exceptional-ricci-comparison}
 C_1 w_\sigma^2\le N^4|\Ric(h)|_h^2\le C_2 w_\sigma^2 .
\end{equation}
The same inequalities, with possibly different constants, hold for
$|\Ric(h)|_h^2/(\tr_h\mathsf K)^4$. On the axis itself,
\begin{equation}\label{eq:exceptional-axis-squares}
 \operatorname{Scal}(h)=0,\qquad
 N^4|\Ric(h)|_h^2=\tfrac12 w_\sigma^2(a^2+B^2).
\end{equation}
\end{proposition}

\begin{proof}
In the arclength and orbit coordinates used for \eqref{eq:areal-scalar-curvature},
write the slice metric as $\dd r_\perp^2+\mathsf A_{AB}\dd x^A\dd x^B$.
Take the triangular orthonormal orbit coframe
$D^{-1/2}(\dd x+Q\,\dd y),R\sqrt D\,\dd y$, and let $O$ be its matrix in
the orbit coordinates. Put
\[
 \mathsf p=cP_\theta=-Be_1,\qquad \mathsf j=ce^P Q_\theta=-ae_1,\qquad
 l=c\,\partial_\theta\log N=-\mathsf p/2,\qquad \mathcal D=c\partial_\theta .
\]
The orbit shape endomorphism is $\mathsf S=\mathsf A^{-1}\partial_{r_\perp}\mathsf A/2$.
In the orthonormal frame $N\mathsf S$ and the skew matrix of the radial
covariant derivative multiplied by $N$ are respectively
\[
 S_0=\tfrac12\begin{pmatrix}\mathsf p&\mathsf j\\\mathsf j&-\mathsf p\end{pmatrix},\qquad
 \Omega_0=\tfrac12\begin{pmatrix}0&-\mathsf j\\\mathsf j&0\end{pmatrix}.
\]
Indeed $N(\partial_{r_\perp}O)O^{-1}$ has rows $(\mathsf p/2,\mathsf j)$ and
$(0,-\mathsf p/2)$. Its symmetric part is $S_0$, and the derivative of the
dual frame contributes the negative of its skew part, $\Omega_0$.
The Christoffel symbols from the proof of \eqref{eq:areal-scalar-curvature}
give $\Ric_{r_\perp r_\perp}=-\tr(\mathsf S^2)$, zero mixed entries
and orbit endomorphism $-\nabla_{r_\perp}\mathsf S$ since $\tr\mathsf S=0$.
Consequently the orbit block of $N^2\Ric$ is
$-(\mathcal D S_0-lS_0+[\Omega_0,S_0])$.
Using $\mathcal D e_1=-Ld_1$ by direct differentiation of $\sin(n\theta)/D$, this gives
\begin{align}
 N^2\Ric_{r_\perp r_\perp}&=-\tfrac12(a^2+B^2)e_1^2,\qquad
 N^2\Ric_{\rm orb}=-\tfrac12\begin{pmatrix}T_1&T_2\\T_2&-T_1\end{pmatrix},
 \label{eq:exceptional-ricci-block}\\
 T_1&=BLd_1+(B^2/2-a^2)e_1^2,\qquad
 T_2=aLd_1+\tfrac32 aB e_1^2 . \notag
\end{align}
In particular the angular derivatives survive at the axis even though
$\mathsf p=\mathsf j=0$ there. Equation \eqref{eq:exceptional-half-angle} gives
$(e_1,d_1,L)=(0,-\sigma,w_\sigma)$ there, proving
\eqref{eq:exceptional-axis-squares}.

The function $a^2+B^2$ has a positive minimum on the compact cycle.
It is positive at the three nodes and throughout the $z$-arc, and $B$
does not vanish in the interior of either of the other arcs. Hence it
has a uniform positive lower bound on the late positive orbit.
When $w_\sigma$ is small, $t^2=O(c^2)=O(w_\sigma)$ because
$n^2c^2=w_\sigma w_{-\sigma}$ and the state is bounded. Equations
\eqref{eq:exceptional-half-angle} and $|\upsilon|\le C w_\sigma$ give
$L=w_\sigma(1+O(w_\sigma))$, $d_1=-\sigma+O(w_\sigma^2)$ and
$e_1=O(w_\sigma)$. Squaring the entries in
\eqref{eq:exceptional-ricci-block} yields the uniform estimate
\[
 \frac{N^4|\Ric(h)|_h^2}{w_\sigma^2}=\frac{a^2+B^2}{2}+O(w_\sigma).
\]
For $w_\sigma$ bounded away from zero, take a convergent subsequence
of the bounded parameters $a,B,w_\sigma,\upsilon$. Then $t\to0$. If the
limiting $\upsilon$ is nonzero, the radial entry in
\eqref{eq:exceptional-ricci-block} is nonzero. At $\upsilon=0$ the orbit
block has squared norm $w_\sigma^2(a^2+B^2)/2>0$. Continuity on the
compact parameter range now gives both bounds. Finally
$\Theta=N\tr_h\mathsf K=-1-(z^2+a^2+B^2)/4+ad_1/2$ is bounded and
$|\Theta|\ge3/4$, as shown following \eqref{eq:areal-scalar-curvature}.
\end{proof}

Use the crossing times $\tau_j^\sigma$ and the parameter $q$ in Proposition~\ref{prop:axial-model}. Put
\[
 w_{\rm sp}(s)=2q\operatorname{sech}(q s),\qquad
 a_\sigma(s)=\sigma\bigl(1-q\tanh(q s)\bigr).
\]
Writing $s=\tau-\tau_j^\sigma$, we obtain
\[
 (w_\sigma,a,B,z)(\tau_j^\sigma+s)\longrightarrow
 \bigl(w_{\rm sp}(s),a_\sigma(s),\sigma w_{\rm sp}(s)/2,0\bigr)
 \qquad\text{in }C^\infty_{\rm loc}(\R).
\]
This follows by
substitution in \eqref{poly} and the first integral of the matching arc.
In particular $c(\tau_j^\sigma+s)/c_j\to e^{-s}$,
where $c_j=c(\tau_j^\sigma)$. For a causal curve set
\[
 \Xi_j(s)=\frac{\theta(\tau_j^\sigma+s)-\alpha}{c_j}.
\]
Every sequence has a subsequence on which $\Xi_j\to\Xi$ locally uniformly
on $\R$, where
\begin{equation}\label{eq:exceptional-cone}
 |\Xi'(s)|\le e^{-s}\quad\text{a.e.},\qquad |\Xi(s)|\le e^{-s},\qquad
 \upsilon(\tau_j^\sigma+s)\longrightarrow \upsilon_\infty(s)=\tfrac12 w_{\rm sp}(s)e^s \Xi(s).
\end{equation}
Indeed, $|\Xi_j'|\le c(\tau_j^\sigma+s)/c_j$ gives equicontinuity and the
derivative bound on the limit. The sharper position bound follows from
$|\theta(\tau)-\alpha|\le\int_\tau^\infty c$, since
\[
 \int_s^\infty\frac{c(\tau_j^\sigma+v)}{c_j}\,\dd v\longrightarrow e^{-s}
\]
by \eqref{light} and dominated convergence. The limiting bound agrees with the horizon radius in the explicit Gowdy solution \cite[eq.~(42)]{LimSpike}. The half-angle substitution gives
the third limit in \eqref{eq:exceptional-cone}, also locally uniformly.
Both extreme profiles $\Xi(s)=\pm e^{-s}$ occur on the horizontal lifts of
$\theta(\tau)=\alpha\pm\int_\tau^\infty c(v)\,\dd v$. These curves admit affine parametrizations as null geodesics because they follow the two null directions of the
two-dimensional quotient metric \eqref{quotient} and have vanishing
torus momenta. The profile $\Xi=0$ occurs on the constant
$(\theta,x,y)$ line at $\alpha$. This is the geodesic of Proposition~\ref{prop:axial-model}.

For each extracted profile, the entries in
\eqref{eq:exceptional-ricci-block} converge locally uniformly after
substitution of $a=a_\sigma(s)$, $B=\sigma w_{\rm sp}(s)/2$, and
\[
 (d_1,e_1,L)=\left(\sigma\frac{\upsilon_\infty^2-1}{1+\upsilon_\infty^2},
       \frac{2\sigma \upsilon_\infty}{1+\upsilon_\infty^2},
       \frac{w_{\rm sp}(s)}{1+\upsilon_\infty^2}\right).
\]
Thus the limiting value of $\int_{-S}^S N^4|\Ric(h)|_h^2\,\dd s$ is
the integral of $(a^2+B^2)^2e_1^4/4+(T_1^2+T_2^2)/2$ with those
substitutions. For every fixed $S>0$ the full sequence of these
integrals has a lower bound in the limit of
$8C_1q\tanh(q S)>0$ by
\eqref{eq:exceptional-ricci-comparison}. On the axial geodesic the
integral converges without extraction and equals in the limit
\begin{equation}\label{eq:exceptional-axis-integral}
 4q(1+q^2)\tanh(q S).
\end{equation}
Indeed \eqref{eq:exceptional-axis-squares} gives the limiting density
$2q^2\operatorname{sech}^2(q s)
 (1+q^2-2q\tanh(q s))$.
The fixed windows about successive matching flights are eventually
disjoint because the intervening node residence times tend to infinity.
It follows for every causal curve with this limiting angle that
\[
 \int_{\tau_{\rm a}}^\infty N^4|\Ric(h)|_h^2\,\dd\tau=\infty,\qquad
 \int_{\tau_{\rm a}}^\infty
       \frac{|\Ric(h)|_h^2}{(\tr_h\mathsf K)^4}\,\dd\tau=\infty .
\]
At the interiors of the opposite flights, and at any times at which
$w_\sigma\to0$, both integrands tend uniformly to zero along the same
class of curves by \eqref{eq:exceptional-ricci-comparison}.

\subsection{Curvature on complete Cauchy slices and the past boundary}
\label{sec:past-boundary}

Berger, Chru\'sciel, Isenberg and Moncrief \cite{BCIM} obtained global areal foliations in torus symmetry. For nonzero twist, Isenberg and Weaver \cite[Theorem~1]{IW} proved that the area ranges over all positive values except in the flat Kasner case. In the Gowdy setting, Ringstr\"om \cite[Corollary~1]{RSCC} obtained curvature blow-up along past-inextendible causal curves and $C^2$-inextendibility for generic data. For smooth periodic $T^2$-symmetric vacuum data on $\T^3$ with nonzero twist outside the flat Kasner case, Yangcheng Li reports general obstructions to $C^2$ and continuous $W^{1,4}_{\rm loc}$ extensions \cite{YLC,YLS}. His result on past affine lengths \cite[Theorem~1.1]{YLG} concerns the zero-area regime. For the data constructed here we estimate the quartic invariant $B_0$ uniformly on a sequence of complete slices. This gives a direct argument for the past extent of our cylinder.

For this radial family, \cite[\S4.6]{YKLi} gives a uniform lower bound on the tidal power measured by the areal normals. Our estimate concerns a scalar polynomial in the spacetime curvature, independent of the observer.
Let $\Sigma$ be an initial slice of the construction, and let $\Sigma_j$
be the entire torus at the decreasing zero $\tau_j$. The length
$L_j=R_j e^{\beta_j}$ is the lapse at every point of $\Sigma_j$.

\begin{proposition}\label{prop:uniform-blowup}
For $t_\theta=-k\cos(n\theta)/2$ one has, uniformly on $\Sigma_j$,
\[
 L_j^8 B_0(g)(\tau_j,\theta)
   =64(2608-3744t_\theta+1344t_\theta^2)+o(1).
\]
Consequently $L_j^8\min_{\Sigma_j} B_0(g)\to 256/7$ and
$\min_{\Sigma_j}B_0(g)\to\infty$. In the maximal globally hyperbolic
development the entire chronological past of $\Sigma$ is the embedded
areal region $\tau>\tau(\Sigma)$. A past-directed timelike curve in this
region cannot exit it through $R=0$ in any $C^2$ Lorentzian extension.
\end{proposition}

\begin{proof}
At $\rho(\tau_j)=0$ the angular denominator $d_0$ is one on the whole
circle. On a fixed centered time interval $\rho$ stays bounded for
all late $j$, independently of $\theta$, so $D\ge e^{-|\rho|}$ there.
The coefficient estimates in the proof of Lemma~\ref{lem-metric-limit}
are therefore uniform over the entire circle on compact boxes, using
finitely many angular lifts. They give $C^2$ convergence of the
lapse-normalized metrics to $g_\vartheta$ for every center angle
$\vartheta$, including the exceptional values. At its spatial and
temporal origin the curvature calculation of Corollary~\ref{cor:weyl-clock}
gives the displayed polynomial. Compare also the quadratic Weyl trace in \cite[eq.~(4.3)]{YKLi}. Indeed, at the center the lapse is one
and $D_\vartheta'/(2D_\vartheta)=-k\cos(n\vartheta)/2$. For either
sign of $\sin(n\vartheta)$ the homothety in
Proposition~\ref{prop:causal-centers} gives the same $x^2+y^2$. In the notation of Corollary~\ref{cor:weyl-clock}, $\mu(\vartheta)N_{\theta_*}(-s_0(\vartheta))=N_\vartheta(0)=1$, so the lapse factor at this event is one.
The polynomial extends to the exceptional values by continuity of
the model metric in $\vartheta$. Since
\[
 2608-3744t+1344t^2=\tfrac47+1344(t-\tfrac{39}{28})^2
\]
and $39/28$ is in the range $[-\sqrt2,\sqrt2]$ of $t_\theta$,
uniform convergence yields the stated minimum. Also $L_j\to0$ by
\eqref{lapse} at the fixed reference angle.

Let a causal curve start on $\Sigma$ and run to its past inside the
maximal development. As long as it remains in the embedded cylinder,
$\tau$ increases strictly. If it had a first exit there with $\tau$
bounded, its segment would lie in the image of a compact slab
$[\tau(\Sigma),T]\times\T^3$ lying in the cylinder. That image is
closed in the ambient spacetime. Thus the exit point is still inside
the open cylinder. If $\tau$ tends to infinity before the exit, the
curve meets all sufficiently late $\Sigma_j$. Continuity of the
quartic Weyl scalar $B_0$ at the exit point would contradict its
uniform divergence on these slices. Thus every point in $I^-(\Sigma)$
belongs to the cylinder. Conversely, following a timelike normal
curve from any point in its past portion to $\Sigma$ proves the
reverse inclusion. Every inextendible causal curve crosses $\Sigma$ and subsequently reaches each $\Sigma_j$ to its past. Indeed, the compact-slab speed bound in Section~\ref{sec:observer} excludes an inextendible curve with bounded $\tau$ in the cylinder. Strict monotonicity of $\tau$ gives uniqueness there. A causal curve cannot return to this past region after leaving it to the future of $\Sigma$, since $\Sigma$ is Cauchy. Hence each $\Sigma_j$ is Cauchy in the maximal development. The same two exit arguments apply to a putative first
past timelike exit in a $C^2$ extension, where $B_0$ is still
continuous. In particular there is no past timelike boundary of the
maximal development: a past-inextendible timelike segment starting
to the future of $\Sigma$ must cross $\Sigma$ by the Cauchy property
(applied after continuation to the future within the development).
\end{proof}

Every past-inextendible causal curve in this past region has
$\tau\to\infty$, by the compact-slab argument of
Section~\ref{sec:observer}. Its quotient angle has a limit by
\eqref{light}, and $B_0$ is unbounded along it. There is also a
conclusion for the intrinsic curvature of the areal slices:
\[
 \int_{\tau_{\rm a}}^\infty
       \frac{|\Ric(h)|_h^2}{(\tr_h\mathsf K)^4}\,\dd\tau=\infty
\]
for any starting time $\tau_{\rm a}$ on the curve.
For a limiting angle in $\mathcal Z_n$ this was proved in
Section~\ref{sec:exceptional-curves}. Otherwise use the subinterval
$|r|\le1$ of each late passage of
Proposition~\ref{prop:both-curvature-impulses}. The displacement
$h_1$ in that proof tends uniformly to zero, so
$Y^2/a^2=\operatorname{sech}^2(r+h_1)\ge\operatorname{sech}^2(2)$
on those subintervals. Since $|a|\ge a_*$ there and $|a|$ is bounded
above on the whole trajectory, their logarithmic time lengths are
at least $2/\sup|a|$. The scalar curvature identity
\eqref{eq:areal-scalar-curvature}, the trace inequality
$|\Ric(h)|_h^2\ge\operatorname{Scal}(h)^2/3$, and the uniform upper
bound on $|N\tr_h\mathsf K|$ give a positive lower bound for the
integrand on each subinterval. Their disjointness proves divergence.
This completes the proof of Theorem~\ref{thm:spikes}.

\appendix
\section{A frame calculation for the reconstructed metric}\label{app:finite-ricci}

We verify the vacuum equations for the metric reconstructed in
Proposition~\ref{prop:reduction} directly in four dimensions.
Use $\tau=-\log R$ and the lapse $N=R e^\beta\sqrt D$ of \eqref{quotient}.
An orthonormal coframe for \eqref{metric} is
\begin{align*}
 \eta^0&=N\,\dd\tau, &
 \eta^1&=(N/c)\,\dd\theta,\\
 \eta^2&=D^{-1/2}\bigl(\dd x+G\,\dd\theta
                          +Q(\dd y+H\,\dd\theta)\bigr),&
 \eta^3&=R\sqrt D\,(\dd y+H\,\dd\theta).
\end{align*}
Let $E_i$ be the dual frame. Its timelike vector $E_0=N^{-1}\partial_\tau$ points toward the past, so the future unit normal in \eqref{cauchy-pair} is $-E_0$. Write
$\eta^{ij}=\eta^i\wedge\eta^j$, and set $\mathcal D_i=N E_i$.
All the coefficient functions below are invariant under the two torus
translations. On these functions $\mathcal D_0=\partial_\tau$,
$\mathcal D_1=c\partial_\theta$ and $\mathcal D_2=\mathcal D_3=0$.

Introduce four real functions of the variables in \eqref{circle},
\[
 \mathsf b=nc\sinh\rho,\qquad \mathsf m=nc\cosh\rho,\qquad
 \mathsf d=\frac{D_\rho}{D},\qquad \mathsf e=\frac{\sin\psi}{D}.
\]
The identities $\mathsf d^2+\mathsf e^2=1$ and
$\mathsf m-\mathsf b\mathsf d=nc/D$ follow by expanding $D$ and $D_\rho$.
Differentiation gives
\begin{align}
 \dot{\mathsf d}&=a\mathsf e^2,&
 \dot{\mathsf e}&=-a\mathsf d\mathsf e,\notag\\
 \mathcal D_1\mathsf d&=(\mathsf m-\mathsf b\mathsf d)\mathsf e,&
 \mathcal D_1\mathsf e&=-(\mathsf m-\mathsf b\mathsf d)\mathsf d.
 \label{app:angle-derivatives}
\end{align}
For example, $D_{\rho\rho}=D$ and
$D^2-D_\rho^2=\sin^2\psi$ give the first identity. For the third,
$D\,\partial_\psi D_\rho-D_\rho\partial_\psi D=\sin\psi$.
The time equations \eqref{radial}--\eqref{twist} give
\begin{align}
 \dot a&=-\mathsf b\mathsf m+\tfrac12z^2a,&
 \dot{\mathsf b}&=(-1+\tfrac12z^2)\mathsf b+\mathsf m a, \notag\\
 4\dot\beta&=z^2-a^2-\mathsf b^2,&
 \dot z&=z(1+\dot\beta).
 \label{app:radial-coefficients}
\end{align}

The coefficients of the frame equations are most easily read from the
derivatives of $D$, $Q$ and the lapse. Put
\begin{align*}
 \mathsf h_0&=\tfrac12\mathcal D_0\log D=\tfrac12a\mathsf d,&
 \mathsf h_1&=\tfrac12\mathcal D_1\log D=\tfrac12\mathsf b\mathsf e,\\
 \mathsf j_0&=(RD)^{-1}\mathcal D_0Q=\mathsf b\mathsf d,&
 \mathsf j_1&=-(RD)^{-1}\mathcal D_1Q=a\mathsf e .
\end{align*}
The second line follows by differentiating the periodic primitive
\eqref{Q}. Write $\mathsf l_i=\mathcal D_i\log N$ and
$\mathsf s_1=\mathcal D_0\log(N/c)$. Thus
\[
 \mathsf l_0=-1+\dot\beta+\mathsf h_0,\quad
 \mathsf l_1=\mathsf h_1,\quad \mathsf l_2=\mathsf l_3=0,\qquad
 \mathsf s_1=\dot\beta-\tfrac12z^2+\mathsf h_0 .
\]
Taking exterior derivatives of the four coframe elements gives
\begin{align}
 N\,\dd\eta^0&=-\mathsf h_1\eta^{01},\qquad
 N\,\dd\eta^1=\mathsf s_1\eta^{01},\notag\\
 N\,\dd\eta^2&=-\mathsf h_0\eta^{02}-\mathsf h_1\eta^{12}
                    +\mathsf j_0\eta^{03}-\mathsf j_1\eta^{13},\notag\\
 N\,\dd\eta^3&=(-1+\mathsf h_0)\eta^{03}
                        +\mathsf h_1\eta^{13}-z\eta^{01}.
 \label{app:coframe}
\end{align}
Indeed, the angular connection in $\dd\eta^2$ contributes
$\dot G+Q\dot H=0$ by \eqref{aux}. The remaining terms involving $Q$
come from $\dd Q\wedge(\dd y+H\,\dd\theta)$. The last coefficient of
$N\,\dd\eta^3$ is $R\sqrt D\,c\dot H/N=-z$.

For the orthonormal-frame method relating commutators, connection coefficients and curvature, see van Elst and Uggla \cite{vEU}. We give the contraction algebra explicitly, with the first lower index denoting the differentiating vector. For $0\le i,j,k\le3$ let
$C^k_{ij}=-N\,\dd\eta^k(E_i,E_j)$ and
$N\nabla_{E_i}E_j=\sum_k\Gamma^k_{ij}E_k$.
With $\epsilon_0=-1$ and $\epsilon_1=\epsilon_2=\epsilon_3=1$, the
Koszul formula is
\[
 2\Gamma^k_{ij}=C^k_{ij}-\epsilon_k\epsilon_i C^i_{jk}
                              +\epsilon_k\epsilon_j C^j_{ki}.
\]
Write $\mathcal R_{jl}=N^2\Ric(E_j,E_l)$ and use the curvature convention
$\operatorname{Riem}(X,Y)Z=\nabla_X\nabla_Y Z-\nabla_Y\nabla_X Z-\nabla_{[X,Y]}Z$.
Taking the trace of $X\mapsto\operatorname{Riem}(X,E_j)E_l$ gives
\begin{equation}\label{app:contraction}
 \begin{aligned}
 \mathcal R_{jl}
 ={}&\sum_i\bigl[(\mathcal D_i-\mathsf l_i)\Gamma^i_{jl}
                  -(\mathcal D_j-\mathsf l_j)\Gamma^i_{il}\bigr]\\
    &+\sum_{i,k}
       \bigl[\Gamma^k_{jl}\Gamma^i_{ik}-\Gamma^k_{il}\Gamma^i_{jk}
              - C^k_{ij}\Gamma^i_{kl}\bigr].
 \end{aligned}
\end{equation}
The lapse terms result from differentiating $\Gamma^k_{ij}/N$.
Below every component is taken with respect to the same frame.

For the off-diagonal components, \eqref{app:coframe} and
\eqref{app:contraction} give
\begin{align*}
 2\mathcal R_{01}&=-4\mathsf h_0\mathsf h_1+\mathsf j_0\mathsf j_1,
  &\mathcal R_{02}&=\mathcal R_{12}=0,\\
 2\mathcal R_{03}&=-\mathcal D_1 z,
  &2\mathcal R_{13}&=-\dot z+z(2-\mathsf h_0+\mathsf l_0).
\end{align*}
The remaining component is
\begin{align*}
 2\mathcal R_{23}
   &=\mathcal D_1\mathsf j_1+\dot{\mathsf j}_0
       +(\mathsf s_1-\mathsf l_0-2\mathsf h_0)\mathsf j_0
             -2\mathsf h_1\mathsf j_1 .
\end{align*}
The $01$ component vanishes by the definitions of $\mathsf h_i,\mathsf j_i$.
The components involving $z$ vanish because $z$ depends only on $\tau$
and $\dot z=z(1+\dot\beta)$. For the $23$ component,
\eqref{app:angle-derivatives}--\eqref{app:radial-coefficients} give
\[
 \dot{\mathsf j}_0+\mathcal D_1\mathsf j_1
 =(-1+z^2/2)\mathsf j_0
           +a\mathsf b(\mathsf d^2+\mathsf e^2).
\]
Here the terms $a\mathsf m\mathsf d$ from the two derivatives cancel.
Since $\mathsf s_1-\mathsf l_0=1-z^2/2$ and
$2(\mathsf h_0\mathsf j_0+\mathsf h_1\mathsf j_1)
=a\mathsf b(\mathsf d^2+\mathsf e^2)$, it follows that $\mathcal R_{23}=0$.

For the diagonal components the same contraction yields
\begin{align}
 \mathcal R_{22}&=-\dot{\mathsf h}_0+\mathcal D_1\mathsf h_1
          +\tfrac12 z^2\mathsf h_0+\tfrac12(\mathsf j_1^2-\mathsf j_0^2),
          \notag\\
 \mathcal R_{22}+\mathcal R_{33}
       &=1+\mathsf l_0-\mathsf s_1-z^2/2,\notag\\
 \mathcal R_{11}&=\dot{\mathsf s}_1-\mathcal D_1\mathsf h_1
                -2\mathsf h_1^2-\tfrac12\mathsf j_1^2
                +\tfrac12 z^2(1-\mathsf s_1),\notag\\
 \mathcal R_{00}+\mathcal R_{11}
       &=\tfrac12(a^2+\mathsf b^2)-2(\mathsf h_0^2+\mathsf h_1^2)
                             -\tfrac12(\mathsf j_0^2+\mathsf j_1^2).
 \label{app:diagonal}
\end{align}
For the first line, differentiation gives
\[
 2(\dot{\mathsf h}_0-\mathcal D_1\mathsf h_1)
 =\dot a\,\mathsf d+a^2\mathsf e^2
                 +\mathsf b(\mathsf m-\mathsf b\mathsf d)\mathsf d
 = z^2\mathsf h_0+\mathsf j_1^2-\mathsf j_0^2 .
\]
This proves $\mathcal R_{22}=0$, and the second line of \eqref{app:diagonal}
gives $\mathcal R_{33}=0$. In the third line substitute
$\dot{\mathsf s}_1=\ddot\beta-z\dot z+\dot{\mathsf h}_0$ and use
$\mathcal R_{22}=0$. The result is
\[
 \mathcal R_{11}
   =\ddot\beta-z\dot z+\tfrac12z^2(1-\dot\beta+z^2/2)
                         -\tfrac12\mathsf j_0^2-2\mathsf h_1^2 .
\]
Differentiating $4\dot\beta=z^2-a^2-\mathsf b^2$ with
\eqref{app:radial-coefficients} gives
$\ddot\beta=\tfrac12 z^2(1+\dot\beta)-\tfrac14z^2(a^2+\mathsf b^2)
+\tfrac12\mathsf b^2$. The first three terms in the last display
therefore sum to $\mathsf b^2/2$. It follows that
\[
 \mathcal R_{11}=\tfrac12\mathsf b^2(1-\mathsf d^2-\mathsf e^2),
 \qquad
 \mathcal R_{00}=\tfrac12 a^2(1-\mathsf d^2-\mathsf e^2),
\]
where the second equality follows from the last line of \eqref{app:diagonal}.
The unit-circle identity for $\mathsf d,\mathsf e$ makes both components
zero. This proves $\Ric(g)=0$ on the full interval of the reconstructed
solution, including $\rho=0$ and $\sin\psi=0$. In particular the normal and
mixed Einstein equations vanish on every areal slice, giving the Hamiltonian
and momentum constraints for \eqref{cauchy-pair}.

\section*{AI use declaration}
OpenAI Codex assisted with the mathematical construction and drafting of this article. Its contributions include the dual wave map reduction and periodic reconstruction in Section~\ref{sec:dual}, the construction of an orbit following the heteroclinic cycle, the return asymptotics and the selection of its limiting states in Section~\ref{sec:cycle}, the initial data and family of geodesics in Section~\ref{sec:observer}, the limits at both families of crossings and their Kasner exponents in Section~\ref{sec-transition}, the quantitative estimates in Section~\ref{sec:forward-windows}, the spatial curvature and velocity equations in Sections~\ref{sec:marked-curvature} and \ref{sec:both-curvature-impulses}, the computation of the local Killing algebra, the pointwise Weyl rank calculation throughout both transition intervals in Section~\ref{sec:whole-window-rank}, the curvature-invariant argument and the identification of transition centers by a signed Weyl scalar in Section~\ref{sec:curvature-rank}, the causal-curve and curvature estimates in Sections~\ref{sec:causal-centers} and \ref{sec:inhom-rate}, the spike limits, curvature calculations and past-boundary argument in Section~\ref{sec:spike-past}, and the frame calculation in Appendix~\ref{app:finite-ricci}.

\end{document}